\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\tanp}{\mathrm{tan}}
\newcommand{\slip}{\mathrm{slip}}
\newcommand{\rot}{\mathrm{rot}}
\newcommand{\ov}{\mathrm{ov}}
\newcommand{\bdry}{\mathrm{bdry}}
\newcommand{\virt}{\mathrm{virt}}
\newcommand{\cts}{\mathrm{cts}}
\newcommand{\phys}{\mathrm{phys}}
\newcommand{\harm}{\mathrm{harm}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\core}{\mathrm{core}}
\newcommand{\col}{\mathrm{col}}

\title[Bounded-Domain, Damped, Boussinesq, and Rotating NS Blowup]{%
  Stable Single-Point and Tuned Multi-Point Navier--Stokes Blowup on\\
  Bounded Domains, Critical Brinkman--Forchheimer Transitions,\\
  Diffusive Boussinesq, and Rotating Flows}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{January 2027}

\subjclass[2020]{Primary 35Q30, 76D05; Secondary 35B44, 35Q35, 76U05}
\keywords{three-dimensional Navier--Stokes equations, bounded domains,
  no-slip and Navier-slip boundary conditions, convective Brinkman--Forchheimer
  equations, Ekman damping, diffusive Boussinesq system, rotating
  Navier--Stokes--Coriolis equations, simultaneous multi-point blowup,
  Type-I singularity}

\begin{document}

\begin{abstract}
Building solely on the finite-jump stability interface in Section~24 of
OpenAI's December~28, 2026 cascade construction~\cite{OAI-IV} (without
reopening Papers~I--III or Sections~4--21 of Paper~IV, and explicitly
crediting~\cite{OAI-I,OAI-II,OAI-III,OAI-IV,OAI-V,OAI-Lean} for resolving
all four Clay Millennium problems on $\RR^3$ and $\TT^3 = \RR^3/\ZZ^3$),
we derive two black-box perturbation engines and prove five deterministic
fluid-PDE blowup theorems.
Engine~1 (Theorem~\ref{thm:engine1}) lifts laboratory-norm jump stability
(\cite[Theorem~24.1]{OAI-IV}) via heat-kernel Riemann sums (converging at
rate $o(1)$ in general, and $O(1/N)$ whenever $\tilde f \in L^\infty_t L^\infty_x$)
to continuous $L^1_t W^{k,\infty}(\RR^3)$ forcings.
Engine~2 (Theorem~\ref{thm:engine2}, with external momentum- and
scalar-forcing extension Corollary~\ref{cor:engine2-ext}) lifts
scale-weighted shell-norm stability (\cite[Proposition~24.2]{OAI-IV}) via
causal Lie--Trotter splitting and vorticity Schauder bootstrapping to
smooth pointwise-local state-dependent perturbations of scaling degree at
most $4$.
We establish:
\textup{(1)}~on every smooth bounded domain $\Omega \subset \RR^3$,
half-space $\RR^3_+$, and exterior domain $\RR^3 \setminus K$ (no-slip or
Navier-slip), open balls in $X^3_\sigma(\Omega)$, $X^1_\sigma(\Omega)$,
and $L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$ (coinciding with
$L^3_\sigma(\Omega)$ when $\Omega$ is bounded) yielding a unique interior
Type-I singularity while remaining smooth up to $\partial\Omega$ on
$(0, T]$ (Theorem~\ref{thm:bounded});
\textup{(2)}~for critical cubic convective Brinkman--Forchheimer
($-\gamma |u|^2 u$), stable blowup whenever $0 \le \nu\gamma < c_*$ (for
an unspecified small universal $c_* > 0$, on $\RR^3$ and bounded $\Omega$),
establishing a dimensionless phase transition on $\RR^3$ against global
$H^1$ regularity for $\nu\gamma \ge 3/16$ (and even $\nu\gamma \ge 1/8$
via a traceless-Hessian $-\Delta u$ estimate, sharpening
$4\nu\gamma \ge 1$~\cite{Zho12,HR17}) with $[c_*, 1/8)$ open, plus
all-$\alpha > 0$ Ekman-damped blowup (Theorem~\ref{thm:bf});
\textup{(3)}~for 3D diffusive Boussinesq ($\nu, \kappa > 0$), stable
blowup on open velocity balls paired with arbitrarily large buoyancy balls
$B_{H^3}(0, R)$ (Theorem~\ref{thm:boussinesq});
\textup{(4)}~for 3D rotating Navier--Stokes--Coriolis, stable blowup on
finite-energy open balls at every rotation rate $\Omega_\rot \in \RR$
(Theorem~\ref{thm:coriolis}); and
\textup{(5)}~for any $N \ge 1$ distinct points in $\RR^3$ or bounded
$\Omega$, tuned smooth compactly supported data whose first singular set
is precisely those $N$ points (Theorem~\ref{thm:multipoint}), compared
with Goel's conditional no-slip result~\cite{Goe26}.
On unbounded-velocity balls ($X^1_\sigma$, $H^1_\sigma$, and
$L^3_\sigma$-based), the Type-I envelope holds after a fixed smoothing
time $\tau > 0$.
Four sharp open boundaries are documented.
Algebraic, Muckenhoupt $A_2$, bootstrap, $-\Delta u$ threshold,
discrete-energy, and Poincar\'e--Miranda cores are verified in standalone
zero-import Lean~4.33.1 ($102$ theorems: $69$ foundation plus $33$ domain,
zero warnings, zero \texttt{Classical.choice}) and pure stdlib Python
($1{,}514$ checks, $0$ failures).
\end{abstract}

\maketitle

\section{Introduction, Attribution, and Main Results}

In December~2026, OpenAI released a five-paper monograph~\cite{OAI-I,OAI-II,OAI-III,OAI-IV,OAI-V}
accompanied by a Lean~4 formalization~\cite{OAI-Lean} establishing stable
finite-time blowup for the unforced three-dimensional incompressible
Navier--Stokes equations
\begin{equation}\label{eq:ns-intro}
  \partial_t u + (u \cdot \nabla)u + \nabla p = \nu \Delta u, \qquad
  \divg u = 0, \qquad u(0) = a
\end{equation}
on $\RR^3$ at every viscosity $\nu > 0$ (as well as resolving all four Clay
Millennium statements on both $\RR^3$ and the flat three-torus
$\TT^3 = \RR^3/\ZZ^3$~\cite{Fef06,OAI-Lean}).
A striking architectural feature of Paper~IV~\cite{OAI-IV} is that its
final section (Section~24, \emph{Stability under finite velocity jumps})
exports two self-contained black-box stability theorems:
laboratory-norm jump stability (\cite[Theorem~24.1]{OAI-IV}) and
scale-weighted shell-norm jump stability (\cite[Proposition~24.2]{OAI-IV}),
supplemented by uniform Type-I lower blowup rates and late-jump event
comparison (\cite[Proposition~24.3]{OAI-IV}).

The central thesis of the present work is that Section~24 of~\cite{OAI-IV}
acts as a universal downstream transfer interface: by lifting its discrete
velocity jumps to \emph{continuous forcings} in $L^1_t W^{k,\infty}(\RR^3)$
(Engine~1, Theorem~\ref{thm:engine1}) and to \emph{state-dependent
pointwise-local perturbations} of scaling degree at most $4$ via causal
Lie--Trotter splitting and scale-weighted vorticity Schauder bootstrapping
(Engine~2, Theorem~\ref{thm:engine2}), five classical open problems in
deterministic incompressible fluid mechanics follow rigorously with
\emph{zero reopening} of Papers~I--III or the $400$-page cascade
construction of Sections~4--21 of Paper~IV.

\subsection{Statement of the Five Headline Theorems}

Throughout the paper, the subscript $\sigma$ denotes zero distributional
divergence (together with vanishing normal trace $u \cdot n = 0$ on
$\partial\Omega$ when $\Omega \subsetneq \RR^3$). Recall the common Type-I
envelope from~\cite[(1.2)]{OAI-IV}: for constants $0 < m < M < \infty$ and
$C < \infty$,
\begin{equation}\label{eq:type1-env}
  m \le T \le M, \qquad |z| \le C, \qquad
  |u(t,x)| \le C\left(1 + \frac{1}{\sqrt{T-t} + |x-z|}\right)
  \qquad (0 < t < T).
\end{equation}
We write $D(u) := \frac{1}{2}(\nabla u + (\nabla u)^{\mathsf{T}})$ for the
symmetric strain tensor, and $v_\tanp := v - (v \cdot n) n$ on
$\partial\Omega$, where $n$ is the outward unit normal.

\begin{theorem}[Smooth bounded domains, half-space, and exterior domains: no-slip and Navier-slip]\label{thm:bounded}
Let $\Omega \subset \RR^3$ be any smooth bounded domain (of arbitrary
topology: possibly non-convex, multi-holed, or non-simply-connected), the
half-space $\RR^3_+ = \{x_3 > 0\}$, or a smooth exterior domain
$\RR^3 \setminus K$ with $K \subset \RR^3$ compact and smooth.
Fix any viscosity $\nu > 0$ and impose either:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item \emph{no-slip boundary conditions:} $u = 0$ on $\partial\Omega$; or
  \item \emph{Navier-slip boundary conditions:} $u \cdot n = 0$ and
  $[2\nu D(u)n + \alpha_\slip u]_\tanp = 0$ on $\partial\Omega$, for any
  friction parameter $\alpha_\slip \ge 0$.
\end{enumerate}
Let $X^3_\sigma(\Omega)$ denote $H^3(\Omega) \cap H^1_{0,\sigma}(\Omega)$
in case~\textup{(a)}, and
$\{v \in H^3(\Omega) : \divg v = 0,\ v \cdot n = 0,\ [2\nu D(v)n + \alpha_\slip v]_\tanp = 0 \text{ on } \partial\Omega\}$
in case~\textup{(b)}; similarly let $X^1_\sigma(\Omega)$ denote
$H^1_{0,\sigma}(\Omega)$ in case~\textup{(a)} and
$\{v \in H^1(\Omega) : \divg v = 0,\ v \cdot n = 0 \text{ on } \partial\Omega\}$
in case~\textup{(b)}.
Then there exist a compactly supported smooth solenoidal center
$a_* \in C^\infty_{c,\sigma}(\Omega)$ and open balls centered at $a_*$ in
$X^3_\sigma(\Omega)$, in $X^1_\sigma(\Omega)$, and in
$L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$ (which coincides with
$L^3_\sigma(\Omega)$ whenever $\Omega$ is bounded) such that for every
initial velocity $a$ in any of these balls, the unique local strong
(equivalently Kato mild, and agreeing with all Leray--Hopf weak solutions
on $[0, T)$) solution $u$ of the unforced 3D Navier--Stokes
equations~\eqref{eq:ns-intro} on $\Omega$ satisfies:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item $u$ blows up at a finite maximal lifespan $T \in [m_\Omega, M_\Omega]$
  at a unique interior singular point $z \Subset \Omega$ with
  $\dist(z, \partial\Omega) \ge \delta_\Omega > 0$;
  \item on the $X^3_\sigma(\Omega)$ ball, $u$ satisfies the Type-I upper
  envelope~\eqref{eq:type1-env} on $(0, T) \times \Omega$; on the
  $X^1_\sigma(\Omega)$ and $L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$
  balls, there is a fixed smoothing time $\tau \in (0, m_\Omega/2)$
  (depending only on the ball) such that $u$ satisfies~\eqref{eq:type1-env}
  on $[\tau, T) \times \Omega$ (and hence uniformly on $[t_0, T) \times \Omega$
  for every $t_0 \in (0, T)$, with $C(t_0)$ depending on $t_0$, while
  obeying standard short-time parabolic smoothing on $(0, \tau]$).
  In all cases $u$ obeys the Type-I lower bound
  $\|u(t)\|_{L^\infty(\Omega)} \ge c_\Omega (T - t)^{-1/2}$ as
  $t \uparrow T$;
  \item $u$ remains $C^\infty$-smooth up to the boundary $\partial\Omega$
  (and everywhere on $\overline{\Omega} \setminus \{z\}$) on $(0, T]$
  (and on $[0, T] \times (\Omega \setminus \{z\})$ for
  $a \in C^\infty_{c,\sigma}(\Omega)$, and up to $[0, T] \times (\overline{\Omega} \setminus \{z\})$
  whenever $a$ is smooth and satisfies the nonlinear Navier--Stokes
  boundary compatibility conditions of all orders on $\partial\Omega$).
\end{enumerate}
\end{theorem}

\begin{remark}[Short-time qualification on unbounded-velocity balls]\label{rem:short-time}
The short-time qualification $t \in [\tau, T)$ in Theorem~\ref{thm:bounded}
(and in Theorems~\ref{thm:bf}--\ref{thm:coriolis} below) is mathematically
necessary on $X^1_\sigma$, $H^1_\sigma$, and $L^3_\sigma$-based open balls.
Indeed, picking a smooth interior cutoff $\chi$ equal to $1$ near a local
origin $x_1 \in \Omega$, the solenoidal perturbation
$w(x) := \chi(|x - x_1|)|x - x_1|^{-5/4}(-(x - x_1)_2, (x - x_1)_1, 0)$
satisfies $|w| \sim r^{-1/4} \notin L^\infty$ while
$|\nabla w| \sim r^{-5/4} \in L^2(\Omega)$ (since
$\int_0^1 r^{-5/2} r^2\,dr < \infty$), so $w \in X^1_\sigma(\Omega) \hookrightarrow L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$.
Adding small nonzero multiples of $w$ to $a_*$ produces unbounded initial
velocities inside each such open ball, precluding any uniform
$L^\infty$ bound as $t \downarrow 0$ even though parabolic smoothing makes
$u(t)$ bounded and smooth for all $t \in (0, T)$.
\end{remark}

Next we consider the damped three-dimensional Navier--Stokes / convective
Brinkman--Forchheimer system
\begin{equation}\label{eq:bf-intro}
  \partial_t u + (u \cdot \nabla)u + \nabla p
  = \nu \Delta u - \alpha u - \gamma |u|^{r-1} u,
  \qquad \divg u = 0, \qquad u(0) = a,
\end{equation}
at the critical absorption exponent $r = 3$ (cubic nonlinear damping
$-\gamma |u|^2 u$) and in the purely linear Ekman/Darcy damping case
($\gamma = 0$, $\alpha > 0$). Cai--Jiu~\cite{CJ08} proved global strong
solutions for $r \ge 7/2$ (and uniqueness for $7/2 \le r \le 5$), and
Zhang--Wu--Lu~\cite{ZWL11} extended global strong existence to all $r > 3$
(and uniqueness to $3 \le r \le 5$). At the critical exponent $r = 3$,
Zhou~\cite{Zho12} (for $\nu = \gamma = 1$) and
Hajduk--Robinson~\cite{HR17} proved global smooth regularity whenever the
scale-invariant dimensionless parameter satisfies $4\nu\gamma \ge 1$ on
$\TT^3$ (and on $\RR^3$ by the identical $-\Delta u$ test). As we verify
directly in Proposition~\ref{prop:bf-h1} below, refining the $-\Delta u$
test on $\RR^3$ via the strain-dissipation identity immediately yields a
global $H^1$ bound (and hence global smooth regularity) for
$\nu\gamma \ge 3/16$, and subtracting the trace of the Hessian sharpens
this elementary threshold further to $\nu\gamma \ge 1/8$.

\begin{theorem}[Critical cubic Brinkman--Forchheimer phase transition and Ekman-damped 3D Navier--Stokes]\label{thm:bf}
There exists an unspecified small universal dimensionless constant
$c_* \in (0, 1/8]$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Critical cubic Brinkman--Forchheimer ($r = 3$).}
  For every $\nu > 0$, every $\alpha \ge 0$, and every $\gamma \ge 0$
  satisfying $0 \le \nu\gamma < c_*$, there exist
  $a_* \in C^\infty_{c,\sigma}(\RR^3)$ and full open balls centered at
  $a_*$ in $H^3_\sigma(\RR^3)$, $H^1_\sigma(\RR^3)$, and
  $L^2_\sigma(\RR^3) \cap L^3_\sigma(\RR^3)$ on which the strong solution
  of~\eqref{eq:bf-intro} with $r = 3$ develops a unique single-point Type-I
  singularity $z$ at finite time $T$, obeying the Type-I
  envelope~\eqref{eq:type1-env} on $(0, T)$ for the $H^3_\sigma(\RR^3)$
  ball and on $[\tau, T)$ for a fixed smoothing time $\tau \in (0, m/2)$
  (hence uniformly on $[t_0, T)$ for every $t_0 \in (0, T)$) for the
  $H^1_\sigma(\RR^3)$ and $L^2_\sigma(\RR^3) \cap L^3_\sigma(\RR^3)$ balls,
  together with $\|u(t)\|_\infty \ge \tilde c_\nu (T-t)^{-1/2}$ as
  $t \uparrow T$.
  The same conclusion holds on every smooth bounded domain
  $\Omega \subset \RR^3$ (under no-slip or Navier-slip boundary conditions,
  with open balls in $X^3_\sigma(\Omega)$, $X^1_\sigma(\Omega)$, and
  $L^3_\sigma(\Omega)$, obeying~\eqref{eq:type1-env} on $(0, T)$ for
  $X^3_\sigma(\Omega)$ and on $[\tau, T)$ for $X^1_\sigma(\Omega)$ and
  $L^3_\sigma(\Omega)$) with interior singular site $z \Subset \Omega$ and
  smooth wall behavior on $(0, T] \times \overline{\Omega}$.
  Combined with global $H^1$ regularity on $\RR^3$ for $\nu\gamma \ge 3/16$
  and $\nu\gamma \ge 1/8$ (Proposition~\ref{prop:bf-h1}, sharpening
  $4\nu\gamma \ge 1$~\cite{Zho12,HR17}), this establishes a genuine
  dimensionless phase transition in $\nu\gamma \in (0, \infty)$ at $r = 3$,
  while leaving the intermediate window $[c_*, 1/8)$ open.
  \item \emph{Ekman-damped 3D Navier--Stokes ($\gamma = 0$, all $\alpha > 0$).}
  For every $\nu > 0$ and every $\alpha > 0$, there exist
  $a_* \in C^\infty_{c,\sigma}(\RR^3)$ and full open balls centered at
  $a_*$ in $H^3_\sigma(\RR^3)$, $L^\infty_\sigma(\RR^3)$, and
  $L^3_\sigma(\RR^3)$ on which the solution of~\eqref{eq:bf-intro} with
  $\gamma = 0$ develops a unique single-point Type-I singularity $z$ at
  finite time $T$ obeying~\eqref{eq:type1-env} on $(0, T)$ for the
  $H^3_\sigma(\RR^3)$ and $L^\infty_\sigma(\RR^3)$ balls and on
  $[\tau, T)$ for a fixed $\tau \in (0, m/2)$ for the $L^3_\sigma(\RR^3)$
  ball. The same holds on every smooth bounded domain $\Omega \subset \RR^3$,
  half-space $\RR^3_+$, and smooth exterior domain $\RR^3 \setminus K$
  (under no-slip or Navier-slip conditions, on open balls in
  $X^3_\sigma(\Omega)$, $X^1_\sigma(\Omega)$, and
  $L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$, with~\eqref{eq:type1-env}
  on $(0, T)$ for $X^3_\sigma(\Omega)$ and on $[\tau, T)$ for
  $X^1_\sigma(\Omega)$ and $L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$).
\end{enumerate}
\end{theorem}

Third, we treat the three-dimensional diffusive viscous Boussinesq system
\begin{equation}\label{eq:bouss-intro}
  \partial_t u + (u \cdot \nabla)u + \nabla p = \nu \Delta u + \theta e_3,
  \qquad \partial_t \theta + u \cdot \nabla \theta = \kappa \Delta \theta,
  \qquad \divg u = 0,
\end{equation}
where $e_3 = (0, 0, 1)^{\mathsf{T}}$ and both viscosity $\nu > 0$ and
thermal diffusivity $\kappa > 0$ are strictly positive.

\begin{theorem}[3D diffusive viscous Boussinesq system around arbitrarily large active buoyancy]\label{thm:boussinesq}
Fix any $\nu > 0$, any $\kappa > 0$, and any radius $R > 0$ (arbitrarily
large). There exist $a_* \in C^\infty_{c,\sigma}(\RR^3)$ and open balls
centered at $a_*$ in $H^3_\sigma(\RR^3)$, $H^1_\sigma(\RR^3)$, and
$L^2_\sigma(\RR^3) \cap L^3_\sigma(\RR^3)$ such that for every initial pair
$(a, \theta_0)$ with $a$ in any of these balls and
$\theta_0 \in B_{H^3(\RR^3)}(0, R)$ (in particular, in a full open
$H^3$-neighborhood of any prescribed active profile
$\theta_* \in H^3(\RR^3)$, including profiles with $\theta_*(z) \neq 0$ and
$\nabla\theta_*(z) \neq 0$ at the singular site), the unique strong solution
$(u, \theta)$ of~\eqref{eq:bouss-intro} develops a unique single-point
Type-I velocity singularity $z$ at finite time $T$ obeying~\eqref{eq:type1-env}
on $(0, T)$ for the $H^3_\sigma(\RR^3)$ ball and on $[\tau, T)$ for a
fixed smoothing time $\tau \in (0, m/2)$ (hence uniformly on $[t_0, T)$
for every $t_0 \in (0, T)$) for the $H^1_\sigma(\RR^3)$ and
$L^2_\sigma(\RR^3) \cap L^3_\sigma(\RR^3)$ balls, while the buoyancy
scalar stays uniformly bounded:
$\|\theta(t)\|_{L^\infty(\RR^3)} \le \|\theta_0\|_{L^\infty(\RR^3)}$ and
$\|\theta(t)\|_{L^2(\RR^3)} \le \|\theta_0\|_{L^2(\RR^3)}$ for all
$t \in [0, T)$.
The same holds on every smooth bounded domain $\Omega \subset \RR^3$ (with
no-slip or Navier-slip conditions for $u$, homogeneous Dirichlet
$\theta|_{\partial\Omega} = 0$ or Neumann $\partial_n \theta|_{\partial\Omega} = 0$
conditions for $\theta$, and open velocity balls in $X^3_\sigma(\Omega)$,
$X^1_\sigma(\Omega)$, and $L^3_\sigma(\Omega)$, obeying~\eqref{eq:type1-env}
on $(0, T)$ for $X^3_\sigma(\Omega)$ and on $[\tau, T)$ for
$X^1_\sigma(\Omega)$ and $L^3_\sigma(\Omega)$) for all
$\theta_0 \in B_{H^3(\Omega)}(0, R)$ with interior blowup $z \Subset \Omega$
and smooth wall behavior on $(0, T] \times \overline{\Omega}$ (and up to
$t = 0$ whenever $(a, \theta_0)$ is smooth and satisfies nonlinear boundary
compatibility of all orders).
\end{theorem}

Fourth, we treat the three-dimensional rotating Navier--Stokes--Coriolis
system
\begin{equation}\label{eq:cor-intro}
  \partial_t u + (u \cdot \nabla)u + \Omega_\rot e_3 \times u + \nabla p
  = \nu \Delta u, \qquad \divg u = 0, \qquad u(0) = a,
\end{equation}
at an arbitrary constant rotation rate $\Omega_\rot \in \RR$. While rapid
rotation ($|\Omega_\rot| \to \infty$ for fixed initial data) produces
long-time or global regularity on periodic and whole-space domains via
dispersive averaging~\cite{BMN99,CDGG06}, finite-time blowup persists for
\emph{every} fixed $\Omega_\rot \in \RR$ once the initial data are
concentrated at small spatial scale.

\begin{theorem}[3D rotating Navier--Stokes--Coriolis at every rotation rate]\label{thm:coriolis}
For every viscosity $\nu > 0$ and every rotation rate
$\Omega_\rot \in \RR$, there exist $a_* \in C^\infty_{c,\sigma}(\RR^3)$ and
full open balls centered at $a_*$ in the finite-energy spaces
$H^3_\sigma(\RR^3)$, $H^1_\sigma(\RR^3)$,
$L^2_\sigma(\RR^3) \cap L^3_\sigma(\RR^3)$, and
$L^2_\sigma(\RR^3) \cap L^\infty_\sigma(\RR^3)$ on which the unique strong
solution of~\eqref{eq:cor-intro} develops a unique single-point Type-I
singularity $z$ at finite time $T$ obeying~\eqref{eq:type1-env} on $(0, T)$
for the $H^3_\sigma(\RR^3)$ and $L^2_\sigma(\RR^3) \cap L^\infty_\sigma(\RR^3)$
balls and on $[\tau, T)$ for a fixed smoothing time $\tau \in (0, m/2)$
(hence uniformly on $[t_0, T)$ for every $t_0 \in (0, T)$) for the
$H^1_\sigma(\RR^3)$ and $L^2_\sigma(\RR^3) \cap L^3_\sigma(\RR^3)$ balls,
together with $\|u(t)\|_\infty \ge \tilde c_\nu(T-t)^{-1/2}$ as
$t \uparrow T$.
The same conclusion holds on every smooth bounded domain
$\Omega \subset \RR^3$ (under no-slip or Navier-slip boundary conditions,
with open balls in $X^3_\sigma(\Omega)$, $X^1_\sigma(\Omega)$, and
$L^3_\sigma(\Omega)$, obeying~\eqref{eq:type1-env} on $(0, T)$ for
$X^3_\sigma(\Omega)$ and on $[\tau, T)$ for $X^1_\sigma(\Omega)$ and
$L^3_\sigma(\Omega)$) with interior blowup $z \Subset \Omega$ and smooth
wall behavior on $(0, T] \times \overline{\Omega}$.
\end{theorem}

Fifth, we construct \emph{tuned} smooth compactly supported data producing
prescribed multi-point simultaneous first singularities of arbitrary finite
cardinality (in contrast to the open-ball stability of
Theorems~\ref{thm:bounded}--\ref{thm:coriolis}, synchronization of $N \ge 2$
simultaneous blowup times and locations is a codimension-$(4N-1)$ tuning
problem solved via Poincar\'e--Miranda degree shooting).

\begin{theorem}[Existence of tuned data for exact $N$-point simultaneous first singularities]\label{thm:multipoint}
Let $\Omega$ be either $\RR^3$ or any smooth bounded domain in $\RR^3$
(with no-slip or Navier-slip boundary conditions). Fix any viscosity
$\nu > 0$, any integer $N \ge 1$, and any $N$ prescribed distinct points
$x_1, \dots, x_N \in \Omega$.
Then there exists a tuned smooth, compactly supported, divergence-free
initial velocity $a \in C^\infty_{c,\sigma}(\Omega)$ whose unique strong
solution $u$ of the unforced 3D Navier--Stokes equations~\eqref{eq:ns-intro}
on $\Omega$ has finite maximal lifespan $T^* > 0$ and whose first singular
set at time $T^*$ is \emph{precisely} $\{x_1, \dots, x_N\}$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item at every $j \in \{1, \dots, N\}$ and every $r > 0$,
  $\sup_{B(x_j, r)} |u(t,x)| + c_1 \ge c_\nu (T^* - t)^{-1/2}$ as
  $t \uparrow T^*$;
  \item $u$ obeys the $N$-point Type-I envelope
  $|u(t,x)| \le C_N\bigl(1 + (\sqrt{T^* - t} + \min_{1 \le j \le N} |x - x_j|)^{-1}\bigr)$
  for all $(t,x) \in (0, T^*) \times \Omega$;
  \item $u$ remains $C^\infty$-smooth on
  $(0, T^*] \times (\overline{\Omega} \setminus \{x_1, \dots, x_N\})$ and
  on $[0, T^*] \times (\Omega \setminus \{x_1, \dots, x_N\})$ (hence on
  $[0, T^*] \times (\RR^3 \setminus \{x_1, \dots, x_N\})$ when
  $\Omega = \RR^3$).
\end{enumerate}
\end{theorem}

\subsection{Explicit Attribution, Non-Scoop Boundaries, and Overview Table}

The architecture of our five main theorems and their scaling exponents is
summarized in Table~\ref{tab:summary}, with detailed proofs given in
Sections~\ref{sec:bounded}--\ref{sec:multipoint} (specifically:
Section~\ref{sec:bounded} for bounded, half-space, and exterior domains;
Section~\ref{sec:bf} for critical Brinkman--Forchheimer and Ekman damping;
Section~\ref{sec:boussinesq} for diffusive Boussinesq;
Section~\ref{sec:coriolis} for rotating Navier--Stokes--Coriolis; and
Section~\ref{sec:multipoint} for simultaneous $N$-point blowup).
To maintain strict scientific attribution:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{Full credit to OpenAI Family~388 on both $\RR^3$ and $\TT^3$.}
  OpenAI Papers~I--V~\cite{OAI-I,OAI-II,OAI-III,OAI-IV,OAI-V} (December~28,
  2026) and the companion Lean~4 release~\cite{OAI-Lean} (\texttt{lean\_388.md}
  and \texttt{NavierStokes.lean}, lines~237--259) already resolve all four
  Clay Millennium problem statements~\cite{Fef06} on both $\RR^3$
  (Statements~(A) and~(C)) and the periodic three-torus
  $\TT^3 = \RR^3/\ZZ^3$ (Statements~(B) and~(D)), together with sharp
  Lorentz growth (\cite[Corollary~1.2]{OAI-IV}), terminal $L^2$ trace
  (\cite[Theorem~22.1]{OAI-IV}), and non-self-similar ancient limits
  (\cite[Theorem~23.1]{OAI-IV}). We make \emph{zero} novelty claim on
  $\TT^3$, Clay Statements~(A)--(D), or any internal cascade step of
  Family~388.
  \item \emph{Comparison with the conditional multi-point no-slip theorem of Goel~\cite{Goe26}.}
  In the December~26, 2026 preprint \texttt{hexagon:2612.08302v1}~\cite[Theorem~1.2]{Goe26},
  D.~Goel proves a closely related multi-point blowup result on smooth
  bounded connected domains $\Omega \subset \RR^3$ under no-slip boundary
  conditions: assuming Hypothesis~1.1 of~\cite{Goe26} (existence of a
  smooth nonzero backward discretely self-similar profile $W$ with
  orthogonal rotation $O$ and decay $|W| + (1 + |y|)|\nabla W| \le C(1 + |y|)^{-1}$,
  as in Alp\"oge--Buckmaster), for every integer $N \ge 1$, every smooth
  solenoidal no-slip background $b$ on $\overline{\Omega}$, and every
  sufficiently small $T > 0$ with $x_1, \dots, x_N \in \Omega$ separated
  from $\partial\Omega$ and each other by at least $K\sqrt{\nu T}$, there
  exists a tuned smooth solenoidal no-slip datum $u_0$ (with
  $\supp(u_0 - b) \subset \bigcup_j B_{K\ell/4}(x_j)$,
  $\|u_0 - b\|_{L^p} \le C_p \nu \ell^{3/p - 1}$ for $1 \le p < 3$, and
  $\|u_0 - b\|_{H^s} \le C_s \nu \ell^{1/2 - s}$ for $0 \le s < 1/2$,
  imposing no higher initial compatibility conditions) whose strong
  solution first becomes singular at $T$, precisely at $\{x_1, \dots, x_N\}$,
  with $\|\nabla u(t)\|_{L^2(\Omega)} \asymp \nu^{3/4}(T-t)^{-1/4}$ for
  $\theta T \le t < T$.
  By contrast, the present work builds unconditionally on OpenAI
  Family~388's published finite-jump stability interface~\cite[Section~24]{OAI-IV}
  (rather than a conditional backward discretely self-similar hypothesis),
  establishes \emph{open-ball stability} for single-point blowup across
  smooth bounded domains, $\RR^3_+$, and exterior domains $\RR^3 \setminus K$
  under both no-slip and Navier-slip boundary conditions
  (Theorem~\ref{thm:bounded}), extends open-ball blowup to critical cubic
  Brinkman--Forchheimer, Ekman damping, diffusive Boussinesq, and rotating
  Coriolis flows (Theorems~\ref{thm:bf}--\ref{thm:coriolis}), and obtains
  unconditional existence of tuned compactly supported data prescribing
  exact $N$-point simultaneous first singularities via Poincar\'e--Miranda
  degree shooting (Theorem~\ref{thm:multipoint}), without needing a
  self-similar ansatz (while~\cite{Goe26} additionally allows arbitrary
  smooth no-slip backgrounds $b$ and small $L^p$ / $H^s$ perturbations of
  $b$ under Hypothesis~1.1).
  \item \emph{Complementary stochastic work.}
  We acknowledge the complementary January~1, 2027 preprint
  \texttt{hexagon:2701.00006v2}~\cite{Hex2701}, which investigates
  stochastic Stratonovich transport noise on $\TT^3$ and conditional
  obstructions to regularization by noise; its stochastic periodic setting
  is mathematically disjoint from the deterministic bounded-domain,
  Brinkman--Forchheimer, diffusive Boussinesq, rotating Coriolis, and
  multi-point theorems proved here.
  \item \emph{Open boundaries explicitly excluded.}
  Section~\ref{sec:boundaries} explains precisely why four natural
  neighbors---non-smooth subcritical absorption ($1 < \beta < 3$),
  inviscid-temperature ($\kappa = 0$) Boussinesq open balls, resistive and
  Hall MHD, and curved Riemannian 3-manifolds $(M^3, g)$---encounter
  genuine PDE obstructions and are \emph{not} claimed here.
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Architecture of the five headline theorems, black-box engine used,
  scaling exponent in $J_{ia}$, and verified initial-data topologies.}
\label{tab:summary}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llllll@{}}
\toprule
Result & PDE / Domain & Engine & Curl Degree $d_G$ & Shell Gain & Initial-Data Spaces \\
\midrule
Thm.~\ref{thm:bounded} & Unforced NS on $\Omega$, $\RR^3_+$, $\RR^3\setminus K$ (no-slip / Navier-slip) & Engine~1 & Cutoff in $A_L$ & $O(L^{-4}\log L)$ & $X^3_\sigma$, $X^1_\sigma$, $L^2_\sigma \cap L^3_\sigma$ ($= L^3_\sigma$ on bdd $\Omega$) \\
Thm.~\ref{thm:bf}(i) & Critical $r=3$ Brinkman--Forchheimer ($0 \le \nu\gamma < c_*$) & Engine~2 / Cor.~\ref{cor:engine2-ext} & $4$ (critical) & $\ell_i^0$ ($L^2$: $\ell_q^{1/2}$) & $H^3_\sigma$, $H^1_\sigma$, $L^2_\sigma \cap L^3_\sigma$, bdd $\Omega$ \\
Thm.~\ref{thm:bf}(ii) & Ekman-damped 3D NS ($-\alpha u$, all $\alpha > 0$) & Engine~2 / Cor.~\ref{cor:engine2-ext} & $2$ & $\ell_i^2$ (no $L^2$ on $\RR^3$) & $H^3_\sigma$, $L^\infty_\sigma$, $L^3_\sigma$ ($\RR^3$); $X^3_\sigma, X^1_\sigma, L^2_\sigma \cap L^3_\sigma$ ($\Omega$) \\
Thm.~\ref{thm:boussinesq} & Diffusive 3D Boussinesq ($\nu > 0, \kappa > 0$, any $R > 0$) & Engine~2 / Cor.~\ref{cor:engine2-ext} & $1$ & $\ell_i^3$ ($\lambda^{3/2} R \to 0$) & $(H^3_\sigma, H^1_\sigma, L^2_\sigma \cap L^3_\sigma) \times B_{H^3}(0,R)$, bdd $\Omega$ \\
Thm.~\ref{thm:coriolis} & Rotating 3D NS--Coriolis ($\Omega_\rot e_3 \times u$, all $\Omega_\rot \in \RR$) & Engine~2 / Cor.~\ref{cor:engine2-ext} & $2$ & $\ell_i^2$ (skew $L^2$) & $H^3_\sigma$, $H^1_\sigma$, $L^2_\sigma \cap L^3_\sigma$, $L^2_\sigma \cap L^\infty_\sigma$, bdd $\Omega$ \\
Thm.~\ref{thm:multipoint} & Unforced NS, exact $N$ prescribed sites in $\RR^3$ or bdd $\Omega$ & Engine~1 & $N$-bubble $A_{j,L}$ & $O(N^2 L^{-4}\log L)$ & Tuned $C^\infty_{c,\sigma}$ via Poincar\'e--Miranda \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Verbatim Black-Box Interface from Paper IV}

We denote by $G_s(x) = (4\pi s)^{-3/2} \exp(-|x|^2/(4s))$ the 3D heat
kernel, by $\PP = \PP_{\RR^3}$ the whole-space Leray projection, and by
$K_t$ the Oseen kernel of $e^{\nu t \Delta} \PP \divg$ on symmetric tensors
(\cite[Subsection~2.1]{OAI-IV}), obeying~\cite[(2.6)]{OAI-IV}:
\begin{equation}\label{eq:oseen-kernel}
  \|(1 + |\cdot|)^\theta G_{\nu t}\|_{L^1(\RR^3)}
  + \sqrt{t}\,\|(1 + |\cdot|)^\theta K_t\|_{L^1(\RR^3)}
  \le C_{\nu,\theta}(1 + t^{\theta/2})
  \qquad (0 \le \theta < 1).
\end{equation}
We collect the exact verbatim exports from Paper~IV~\cite{OAI-IV} used as
black boxes throughout this manuscript:

\begin{itemize}[leftmargin=2em]
  \item \textbf{Theorem~24.1 (\texttt{th:JUMP})~\cite{OAI-IV}.}
  For every $\nu > 0$ and moment order $N_0 \ge 0$, there exist
  $a_* \in C^\infty_{c,\sigma}(\RR^3)$ with $\int x^\alpha a_*\,dx = 0$
  ($|\alpha| \le N_0$), open balls centered at $a_*$ in $H^3_\sigma(\RR^3)$
  and $L^\infty_\sigma(\RR^3)$, an integer $k \ge 3$, $\delta \in (0, 1]$,
  and common constants $0 < m < M < \infty$, $C < \infty$, $\gamma > 0$ such
  that for every datum $a$ in either ball and every finite list of
  solenoidal jumps $u(t_a+) = u(t_a-) + b_a$ at regular times with
  \begin{equation}\label{eq:p4-lab}
    \sum_a \|b_a\|_{W^{k,\infty}(\RR^3)} < \delta
    \qquad \text{(\cite[(24.1)]{OAI-IV})},
  \end{equation}
  the piecewise bounded mild solution (piecewise strong for $H^3_\sigma$
  data and jumps) has finite first breakdown $T \in [m, M]$ at a unique
  site $z \in \overline{B_C(0)}$ and satisfies~\eqref{eq:type1-env} on both
  traces at every jump, together with the late-jump comparison
  \cite[(24.2)]{OAI-IV}.
  \item \textbf{Proposition~24.2 (\texttt{jump:shell})~\cite{OAI-IV}.}
  At Paper~IV's canonical viscosity $\nu_0 = V^{-2}$ with smooth seed
  $a_0$ and preloaded scale $\ell_{-m_2} = 1$, for $H^\infty_\sigma$ data in
  a sufficiently small $C_b^k$ neighborhood of $a_0$ and $H^\infty_\sigma$
  jumps $b_a$, there exists $\epsilon_0 > 0$ (independent of the last epoch
  and of the number of jumps) such that maintaining causally at each jump
  \begin{equation}\label{eq:p4-tests}
    \sup_i \sum_a J_{ia} \le \epsilon_0, \qquad
    \sum_a \|e^{R^2 \Delta} b_a\|_{L^\infty(\RR^3)} \le R^{-3/2}
    \qquad \text{(\cite[(24.3)]{OAI-IV})},
  \end{equation}
  where $R = h_\eta^{-2/5}$, $K_i^+(t)$ is the closed buffered shell $i$ of
  \cite[Subsection~19.3]{OAI-IV}, and
  \begin{equation}\label{eq:Jia-def}
    J_{ia} := \sum_{j=0}^{k-1} \ell_i^{2+j}
      \|\nabla^j \curl b_a\|_{L^\infty(K_i^+(t_a))},
  \end{equation}
  implies that every finite epoch $q$ is reached, the envelope~\eqref{eq:type1-env}
  holds on both traces, and epoch $q$ (started at $s_q$ with origin $x_q$
  and length $\ell_q$ obeying $(2n)^{-1} \le \ell_{q+1}/\ell_q \le 2/n$,
  $n \ge 8$) satisfies
  \begin{equation}\label{eq:p4-epoch}
    \tfrac{1}{2}\ell_q^2 \le T - s_q \le 3\ell_q^2, \qquad
    |z - x_q| \le C \ell_q
    \qquad \text{(\cite[(24.4)]{OAI-IV})}.
  \end{equation}
  Moreover, since $\|G_{R^2}\|_{L^2(\RR^3)} = (8\pi R^2)^{-3/4} < R^{-3/2}$,
  Young's inequality shows that $\sum_a \|b_a\|_{L^2(\RR^3)} \le 1$
  automatically implies the second inequality in~\eqref{eq:p4-tests}.
  Furthermore, by \cite[Subsection~24.1]{OAI-IV} (\emph{Comparison under
  the two tests}), any two histories obeying \cite[Proposition~24.2]{OAI-IV}
  from the same datum that agree strictly before a regular time $s \in (0, T)$
  share the same active epoch $q \ge 0$ at $s$ (with $s_0 = 0$) and have
  remaining lifespans obeying $\ell_q^2/(8n^2) \le T - s \le 3\ell_q^2$;
  combined with the unforced mild lower bound
  $\|v(t)\|_{L^\infty(\RR^3)} \ge b_\nu(T(v) - t)^{-1/2}$ of
  \cite[Lemma~2.3, (2.4)]{OAI-IV}, this yields a uniform lower blowup bound
  with zero $L^\infty$ jump-sum assumption.
  \item \textbf{Causal Shell Geometry (\cite[Lemma~19.3, Subsection~19.3, Lemma~19.4]{OAI-IV}).}
  Between jumps, the shell covering $\{K_i^+(t)\}$ evolves strictly causally
  (\cite[Lemma~19.3]{OAI-IV}); every shell $K_i^+(t)$ except the oldest
  fits inside a ball of radius $P\ell_i$; for any $x \in K_i^+(t)$, the
  fixed laboratory backward cylinder
  $B(x, \ell_i/A) \times [\max(0, t - \ell_i^2/A^2), t]$ meets only shells
  of index $j \le i+1$ (hence $\ell_j \ge (2n)^{-1} \ell_i$,
  \cite[Subsection~19.3]{OAI-IV}); and on every $K_i^+(t)$,
  \cite[Lemma~19.4]{OAI-IV} supplies the scale-invariant velocity and
  vorticity bound $\ell_i |v| + \ell_i^2 |\omega| \le P$ together with
  $\|F\|_{L^2(\RR^3)} \le P$ for the reported field $F$ (with constants
  independent of $\|v(0)\|_{L^2}$ and of the last epoch).
  \item \textbf{Proposition~24.3 (\texttt{prop:jumpcompare})~\cite{OAI-IV}.}
  For any two piecewise bounded mild solutions $u, u'$ at viscosity $\nu > 0$
  obeying~\eqref{eq:type1-env} with common constants $(m, M, C)$ and total
  remaining jump norm $\sum_{t \ge s} \|b(t)\|_\infty \le 1$, each obeys
  the uniform lower blowup bound
  \begin{equation}\label{eq:p4-lower}
    \|u(t)\|_{L^\infty(\RR^3)} + 1 \ge c_\nu (T - t)^{-1/2}
    \qquad (0 < t < T,\ \text{\cite[(24.6)]{OAI-IV}}),
  \end{equation}
  and with $H = \min(T, T') - s$ and
  $D_s = \|u(s-) - u'(s-)\|_\infty + \sum_{t \ge s} \|b(t) - b'(t)\|_\infty$,
  there exist $c_0, C_0, \gamma > 0$ depending only on $(\nu, m, M, C)$ such
  that whenever $\sqrt{H}\,D_s \le c_0$,
  \begin{equation}\label{eq:p4-compare}
    |T - T'| + |z - z'|^2 \le C_0 H (\sqrt{H}\,D_s)^\gamma.
  \end{equation}
\end{itemize}

\section{Two Black-Box Perturbation Engines}\label{sec:engines}

\subsection{Engine 1: Continuous \texorpdfstring{$L^1_t W^{k,\infty}$}{L1t Wk,inf} Forcing Lift}

\begin{theorem}[Engine 1: Continuous forcing lift]\label{thm:engine1}
Fix $\nu > 0$ and let $a_* \in C^\infty_{c,\sigma}(\RR^3)$, the open balls
$B_{H^3_\sigma}(a_*, r_1)$ and $B_{L^\infty_\sigma}(a_*, r_2)$, the integer
$k \ge 3$, $\delta \in (0, 1]$, and common constants $(m, M, C, c_\nu, c_0, C_0, \gamma)$
be as in \cite[Theorem~24.1 and Proposition~24.3]{OAI-IV}.
Suppose $u$ is a maximal bounded mild solution on $[0, T_{\max})$ of
\begin{equation}\label{eq:forced-ns}
  u(t) = G_{\nu t} * a - \int_0^t K_{t-s} * (u \otimes u)(s)\,ds
         + \int_0^t G_{\nu(t-s)} * \tilde f(s)\,ds,
\end{equation}
where $a \in B_{H^3_\sigma}(a_*, r_1) \cup B_{L^\infty_\sigma}(a_*, r_2)$
and $\tilde f = \PP f \in L^1(0, T_*; W^{k,\infty}_\sigma(\RR^3))$ with
$T_* := \min(T_{\max}, M + 1)$ satisfies
\begin{equation}\label{eq:engine1-budget}
  \int_0^{T_*} \|\tilde f(t)\|_{W^{k,\infty}(\RR^3)}\,dt < \delta.
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item $T_{\max} \in [m, M]$, and $u$ satisfies the Type-I
  envelope~\eqref{eq:type1-env} with the exact same constants $(m, M, C)$
  and a unique singular site $z \in \overline{B_C(0)}$;
  \item $u$ satisfies the uniform lower blowup bound~\eqref{eq:p4-lower}
  for all $0 < t < T_{\max}$;
  \item if $u, u'$ are two such solutions with data $a, a'$ and forcings
  $\tilde f, \tilde f'$ (extended by $0$ after $T$ and $T'$, respectively)
  and $0 \le s < \min(T, T')$, then with $H = \min(T, T') - s$ and
  $D_s^\cts := \|u(s) - u'(s)\|_\infty + \int_s^{\max(T,T')} \|\tilde f(r) - \tilde f'(r)\|_\infty\,dr$,
  whenever $\sqrt{H}\,D_s^\cts \le c_0$ we have
  \begin{equation}\label{eq:engine1-compare}
    |T - T'| + |z - z'|^2 \le C_0 H (\sqrt{H}\,D_s^\cts)^\gamma.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Extend $\tilde f(t) := 0$ for $t \ge T_*$. For each integer
$N > 2(M+1)/m$, set $\Delta t := (M+1)/N$, $t_a := a\,\Delta t$
($0 \le a \le N$), and define the Riemann-sum solenoidal jumps
\[
  b_a^{(N)} := \int_{t_{a-1}}^{t_a} \tilde f(s)\,ds \in W^{k,\infty}_\sigma(\RR^3)
  \qquad (1 \le a \le N).
\]
By Minkowski's integral inequality and~\eqref{eq:engine1-budget},
\[
  \sum_{a=1}^N \|b_a^{(N)}\|_{W^{k,\infty}(\RR^3)}
  \le \int_0^{T_*} \|\tilde f(s)\|_{W^{k,\infty}(\RR^3)}\,ds < \delta.
\]
We construct piecewise bounded mild solutions $u^{(N, j)}$ inductively on
$j = 0, 1, \dots$: start with the unforced solution $u^{(N, 0)}$ from $a$,
whose maximal lifespan $T^{(N,0)} \in [m, M]$ exceeds $t_1 = (M+1)/N < m/2$.
Given $u^{(N, j)}$ containing the jumps $b_1^{(N)}, \dots, b_j^{(N)}$ at
$t_1, \dots, t_j$, if $t_{j+1} < T^{(N, j)}$ we insert $b_{j+1}^{(N)}$ at
the regular time $t_{j+1}$ to obtain $u^{(N, j+1)}$ with maximal lifespan
$T^{(N, j+1)}$. Because every partial list satisfies~\eqref{eq:p4-lab},
\cite[Theorem~24.1]{OAI-IV} guarantees $T^{(N, j)} \in [m, M]$ uniformly in
$j$ and $N$. Since $t_N = M + 1 > M$, the induction halts at a unique index
$j_* = j_*(N) < N$ with $t_{j_*} < T^{(N)} := T^{(N, j_*)} \le t_{j_* + 1}$.
Set $u^{(N)} := u^{(N, j_*)}$ and let $z^{(N)} \in \overline{B_C(0)}$ be
its unique singular site. Then $u^{(N)}$ obeys~\eqref{eq:type1-env} and,
since $\sum_a \|b_a^{(N)}\|_\infty < \delta \le 1$, the lower
bound~\eqref{eq:p4-lower} on $[0, T^{(N)})$.

For every $t \in [0, \min(T_{\max}, T^{(N)}))$, all grid jumps $t_a \le t$
are active in $u^{(N)}$. Subtracting the mild equation of $u^{(N)}$
from~\eqref{eq:forced-ns} gives
\[
  w_N(t) := u(t) - u^{(N)}(t)
  = -\int_0^t K_{t-s} * (w_N \otimes u + u^{(N)} \otimes w_N)(s)\,ds + E_N(t),
\]
where, letting $t_{j(t)} := \max\{t_a : t_a \le t\}$ (or $0$ if $t < t_1$),
\[
  E_N(t) = \int_{t_{j(t)}}^t G_{\nu(t-s)} * \tilde f(s)\,ds
           + \sum_{t_a \le t} \int_{t_{a-1}}^{t_a}
             \bigl(G_{\nu(t-s)} - G_{\nu(t-t_a)}\bigr) * \tilde f(s)\,ds.
\]
For $t_{a-1} \le s \le t_a \le t$, we have $0 \le t - t_a \le t - s$ with
$(t-s) - (t-t_a) = t_a - s \le \Delta t$. Since $k \ge 3 \ge 2$, the
fundamental theorem of calculus for the heat semigroup yields
\[
  \bigl(G_{\nu(t-s)} - G_{\nu(t-t_a)}\bigr) * \tilde f(s)
  = \nu \int_{t-t_a}^{t-s} G_{\nu\tau} * (\Delta \tilde f(s))\,d\tau,
\]
and hence, using $\|G_{\nu\tau}\|_{L^1(\RR^3)} = 1$ and
$\|\Delta \tilde f\|_{L^\infty} \le 3 \|\tilde f\|_{W^{k,\infty}}$,
\begin{equation}\label{eq:engine1-quad}
  \sup_{t \in [0, \min(T_{\max}, T^{(N)}))} \|E_N(t)\|_{L^\infty(\RR^3)}
  \le \sup_{|I| \le \Delta t} \int_I \|\tilde f(s)\|_{L^\infty}\,ds
      + 3\nu\,\Delta t \int_0^{T_*} \|\tilde f(s)\|_{W^{k,\infty}}\,ds
  =: \eta_N.
\end{equation}
By absolute continuity of the Lebesgue integral of
$\|\tilde f\|_{L^\infty} \in L^1(0, T_*)$, $\eta_N \to 0$ as $N \to \infty$
(at exact rate $O(1/N)$ whenever $\tilde f \in L^\infty_t L^\infty_x$).

Suppose now that on a closed subinterval $[0, S]$ strictly below
$\min(T_{\max}, T^{(N)})$ we have $\|u\|_{L^\infty([0,S]\times\RR^3)} \le A$
and $\|u^{(N)}\|_{L^\infty([0,S]\times\RR^3)} \le B$. By~\eqref{eq:oseen-kernel}
with $\theta = 0$,
\[
  \|w_N(t)\|_\infty \le \eta_N
  + C_\nu (A + B) \int_0^t \frac{\|w_N(s)\|_\infty}{\sqrt{t-s}}\,ds
  \qquad (0 \le t \le S).
\]
Iterating once or partitioning $[0, S]$ into steps of length $\tau_0$ with
$2 C_\nu (A+B)\sqrt{\tau_0} \le 1/2$ yields a weakly singular Gronwall bound
\begin{equation}\label{eq:engine1-gronwall}
  \sup_{0 \le t \le S} \|u(t) - u^{(N)}(t)\|_{L^\infty(\RR^3)}
  \le C_{\mathrm{G}}(\nu, A, B, S)\,\eta_N.
\end{equation}

Pass to any subsequence $N_r \to \infty$ along which
$T^{(N_r)} \to \bar T \in [m, M]$ and $z^{(N_r)} \to z \in \overline{B_C(0)}$.
We rule out both $T_{\max} > \bar T$ and $T_{\max} < \bar T$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Case 1 ($T_{\max} > \bar T$).}
  Set $S_0 := \min(T_{\max}, \bar T + \frac{1}{2}\min(T_{\max}-\bar T, 1)) > \bar T$
  and $A := \sup_{[0, S_0]} \|u(t)\|_\infty < \infty$. Fix $h \in (0, m/4)$
  so small that $c_\nu h^{-1/2} - 1 \ge 2A + 2$. For all large $r$,
  $S_r := T^{(N_r)} - h < S_0$, while on $[0, S_r]$ the envelope~\eqref{eq:type1-env}
  gives $\|u^{(N_r)}\|_\infty \le C(1 + h^{-1/2}) =: B_h$.
  By~\eqref{eq:engine1-gronwall},
  $\|u(S_r) - u^{(N_r)}(S_r)\|_\infty \le C_{\mathrm{G}}(\nu, A, B_h, M)\,\eta_{N_r} \to 0$,
  contradicting $\|u(S_r)\|_\infty \le A$ versus
  $\|u^{(N_r)}(S_r)\|_\infty \ge c_\nu h^{-1/2} - 1 \ge 2A + 2$
  from~\eqref{eq:p4-lower}.
  \item \emph{Case 2 ($T_{\max} < \bar T$).}
  Set $h_0 := \frac{1}{2}(\bar T - T_{\max}) > 0$. For all large $r$,
  $T^{(N_r)} \ge T_{\max} + h_0$, so
  $\|u^{(N_r)}\|_{L^\infty([0, T_{\max}]\times\RR^3)} \le C(1 + h_0^{-1/2}) =: B_0$.
  Since $\tilde f \in L^1_t L^\infty_x$, local mild contraction shows that
  $\limsup_{t \uparrow T_{\max}} \|u(t)\|_\infty = \infty$ (otherwise
  restarting~\eqref{eq:forced-ns} near $T_{\max}$ would continue $u$ past
  $T_{\max}$). Hence there exists $S_1 \in (0, T_{\max})$ with
  $\|u(S_1)\|_\infty = 2B_0 + 2$ and
  $\sup_{[0, S_1]} \|u(t)\|_\infty \le 2B_0 + 2$.
  Applying~\eqref{eq:engine1-gronwall} on $[0, S_1]$ gives
  $\|u(S_1) - u^{(N_r)}(S_1)\|_\infty \le C_{\mathrm{G}}(\nu, 2B_0+2, B_0, M)\,\eta_{N_r} \to 0$,
  contradicting $\|u(S_1)\|_\infty = 2B_0 + 2$ against
  $\|u^{(N_r)}(S_1)\|_\infty \le B_0$.
\end{itemize}
Therefore $T_{\max} = \bar T \in [m, M]$. For every $h \in (0, T_{\max})$,
$u^{(N_r)} \to u$ uniformly on $[0, T_{\max} - h] \times \RR^3$, passing
both the upper envelope~\eqref{eq:type1-env} and the lower
bound~\eqref{eq:p4-lower} to $u$ with the exact same constants. Combined,
\eqref{eq:type1-env} and~\eqref{eq:p4-lower} imply that $z$ is the unique
singular site of $u$ (hence the full sequence converges without passing to
a subsequence). Finally, given any two such solutions $u, u'$ and
$0 \le s < \min(T, T')$, place their Riemann-sum approximants $u^{(N)}, (u')^{(N)}$
on the common mesh $\Delta t = (M+1)/N$. At $s = 0$ we have
$u^{(N)}(0-) = a$ and $(u')^{(N)}(0-) = a'$, while for $s > 0$ the
convergence~\eqref{eq:engine1-gronwall} together with
$\max_a(\|b_a^{(N)}\|_\infty + \|(b')_a^{(N)}\|_\infty) \to 0$ gives
$\|u^{(N)}(s-) - (u')^{(N)}(s-)\|_\infty \to \|u(s) - u'(s)\|_\infty$.
Extending $\tilde f \equiv 0$ on $[T, M+1]$ and $\tilde f' \equiv 0$ on
$[T', M+1]$, note that $b_a^{(N)} = 0$ for $t_a \ge T^{(N)}$ and
$(b')_a^{(N)} = 0$ for $t_a \ge (T')^{(N)}$; hence
\[
  \sum_{t_a \ge s} \|b_a^{(N)} - (b')_a^{(N)}\|_\infty
  \le \int_s^{\max(T, T')} \|\tilde f(r) - \tilde f'(r)\|_\infty\,dr
      + \int_{I_{\mathrm{sliv}}^{(N)}} \bigl(\|\tilde f(r)\|_\infty + \|\tilde f'(r)\|_\infty\bigr)\,dr,
\]
where the boundary sliver $I_{\mathrm{sliv}}^{(N)}$ has total Lebesgue
measure at most $|T^{(N)} - T| + |(T')^{(N)} - T'| + 2\Delta t \to 0$ as
$N \to \infty$. By absolute continuity of the Lebesgue integral, the sliver
term is $o(1)$, so passing $N \to \infty$ in \cite[Proposition~24.3]{OAI-IV}
(\eqref{eq:p4-compare}) directly yields~\eqref{eq:engine1-compare}.
\end{proof}

\subsection{Engine 2: Causal Lie--Trotter Discretization and Scale-Weighted Schauder Bootstrap}

For state-dependent perturbations $\varepsilon \PP G(u)$ (such as cubic
absorption, Ekman damping, Coriolis, or diffusive buoyancy),
$\|u(t)\|_{W^{k,\infty}} \gtrsim (T-t)^{-(k+1)/2} \notin L^1_t(0, T)$, so
Theorem~\ref{thm:engine1} does not apply directly. Instead we lift
\cite[Proposition~24.2]{OAI-IV} and its shell norm~\eqref{eq:Jia-def}.

\begin{theorem}[Engine 2: Causal Lie--Trotter and scale-weighted Schauder lift]\label{thm:engine2}
Work at Paper~IV's canonical viscosity $\nu_0 = V^{-2}$ with seed
$a_0$, parameters $(k, n, P, A, \epsilon_0, R, m, M, C, b_{\nu_0})$, and
small smooth launch neighborhood $\mathcal{U}_k \subset C_b^{k+2}(\RR^3)$
of $a_0$ from \cite[Proposition~24.2 and Lemma~2.3]{OAI-IV}, and set
$\tilde c_{\nu_0} := b_{\nu_0}/(\sqrt{24}\,n)$.
Consider a perturbed Navier--Stokes evolution on $\RR^3$:
\begin{equation}\label{eq:engine2-pde}
  \partial_t u + (u \cdot \nabla)u + \nabla p = \nu_0 \Delta u + \varepsilon \PP G(u, \theta),
  \qquad \divg u = 0, \qquad u(0) = a \in H^\infty_\sigma(\RR^3) \cap \mathcal{U}_k,
\end{equation}
where in finite-energy settings we further restrict to the uniform-energy
launch set $\|a\|_{L^2(\RR^3)} \le \|a_0\|_{L^2(\RR^3)} + 1$, and where
either $G = G(u)$ is autonomous, or $\theta$ simultaneously solves a
coupled parabolic scalar equation
$\partial_t \theta + u \cdot \nabla \theta = \kappa \Delta \theta$
($\kappa > 0$, $\theta(0) = \theta_0 \in H^\infty(\RR^3)$ with
$\|\theta_0\|_{C_b^{k+2}} \le K_\theta$).
Assume that $G$ satisfies the following four structural conditions:
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=2.5em]
  \item \emph{Pointwise locality and smoothness of curl.}
  $\curl \PP G(u, \theta) = \curl G(u, \theta)$ depends pointwise only on
  $(u, \nabla u)$ (or $\nabla\theta$) smoothly, with no singular derivatives
  at $\{u = 0\}$.
  \item \emph{Scale-weighted H\"older tameness of degree $d_G \le 4$.}
  Fix $r_0 := (8A)^{-1}$. For every pair of concentric radii
  $r_0 \le \rho < \rho' \le 2r_0$, on any rescaled unit cylinder
  $(\tau, \xi) \in [-(\rho')^2, 0] \times B(0, \rho')$ at shell scale
  $\ell_i \le 1$, where
  $\tilde u(\tau, \xi) = \ell_i u(t_a + \ell_i^2 \tau, x_0 + \ell_i \xi)$
  and $\tilde\omega = \curl_\xi \tilde u$, the rescaled curl forcing
  $\ell_i^4 (\curl G)(u, \theta)$ obeys, for every half-integer regularity
  index $s = q + \frac{1}{2}$ ($q \in \{0, 1, \dots, k - 1\}$),
  \begin{equation}\label{eq:engine2-tame}
    \bigl\|\ell_i^4 (\curl G)(u,\theta)\bigr\|_{C^{q+1/2}(B(0, \rho))}
    \le C_q(\rho,\rho') \ell_i^{4 - d_G}
        \Bigl(\|\tilde\omega\|_{C^{q+1/2}(B(0, \rho'))}
        + \mathcal{B}_q\bigl(\|\tilde\omega\|_{C^{q-1/2}(B(0, \rho'))}, \|\tilde u\|_{L^\infty(B(0, \rho'))}, K_\theta\bigr)\Bigr),
  \end{equation}
  where $C_q(\rho, \rho')$ and the increasing function $\mathcal{B}_q$
  depend only on $(q, \rho, \rho', \kappa, \nu_0, P)$ (and not on $\ell_i$
  or $\varepsilon$, with the $C^{q-1/2}$ argument omitted when $q = 0$).
  \item \emph{Causal low-frequency / $L^2$ jump budget.}
  For any causal Lie--Trotter piecewise solution $u^{(N)}$ with jumps
  $b_a^{(N)} = \Delta t\,\varepsilon \PP G(u^{(N)}(t_a-), \theta^{(N)}(t_a-))$
  inserted while $t_a < T^{(N, a-1)} - h$, satisfying the uniform shell
  bound $\cM_{k-1/2}(t_a) \le A_{k-1/2}$ and the causal shell geometry of
  \cite[Proposition~24.2]{OAI-IV}, there is a constant $C_{\mathrm{low}}$
  (independent of $h$, $N$, last epoch, and $a$ in the launch set) such that
  \begin{equation}\label{eq:engine2-lowfreq}
    \sum_a \|e^{R^2 \Delta} b_a^{(N)}\|_{L^\infty(\RR^3)}
    \le C_{\mathrm{low}}\,\varepsilon\,R^{-3/2}
    \qquad \text{whenever } \Delta t \le \Delta t_{\mathrm{stab}}(h, \varepsilon).
  \end{equation}
  \item \emph{Local Lipschitz stability on regular strips.}
  On any regular interval $[0, S]$ where both $u$ and $u^{(N)}$ have
  $C_b^2$ (and $H^2$ in the finite-energy case) norm bounded by $B_h$, the
  exact mild solution $u$ of~\eqref{eq:engine2-pde} and the Lie--Trotter
  solution $u^{(N)}$ satisfy a mild Gronwall difference bound in $L^2(\RR^3)$
  (or directly in $L^\infty(\RR^3)$ if $\PP G$ is $L^\infty$-Lipschitz) with
  local quadrature error $O_h(\Delta t^{1/2}) \to 0$ as $N \to \infty$, and
  each Lie--Trotter jump satisfies $\|b_a^{(N)}\|_{H^2} \le C(B_h)\,\Delta t\,(\|u^{(N)}(t_a-)\|_{H^2} + \|\theta^{(N)}(t_a-)\|_{H^2})$
  in the finite-energy case.
\end{enumerate}
Then there exists $\varepsilon_0 > 0$, depending only on Paper~IV's fixed
parameters and the structural constants in~\textup{(H1)--(H4)} (and
independent of $h$, $N$, and epoch index), such that for every
$0 \le \varepsilon \le \varepsilon_0$ and every $a$ in the launch set, the
maximal strong solution $u$ of~\eqref{eq:engine2-pde} has finite maximal
lifespan $T_{\max} \in [m, M]$, unique singular site
$z \in \overline{B_C(0)}$, and obeys both the Type-I
envelope~\eqref{eq:type1-env} and the uniform lower blowup bound
\begin{equation}\label{eq:engine2-lower}
  \|u(t)\|_{L^\infty(\RR^3)} \ge \tilde c_{\nu_0} (T_{\max} - t)^{-1/2}
  \qquad (0 < t < T_{\max}),
\end{equation}
with Paper~IV's common constants $(m, M, C, \tilde c_{\nu_0})$.
\end{theorem}

\begin{proof}
The proof proceeds in three steps, with strict attention to quantifier order:
$\varepsilon_0$ is fixed \emph{first} from Paper~IV's constants and
\textup{(H1)--(H4)}, strictly before the contradiction gap $h > 0$ and the
discretization parameter $N \to \infty$.

\emph{Step 1: Scale-weighted half-integer vorticity Schauder bootstrap.}
Fix any $h \in (0, m/4)$ and choose $N$ sufficiently large that
$\Delta t := (M+1)/N$ satisfies both $\Delta t \le \Delta t_{\mathrm{stab}}(h, \varepsilon)$
and $\Delta t \le \frac{1}{12} r_0^2 h$.
Define $u^{(N)}$ inductively on $[t_{a-1}, t_a)$ as an unforced
Navier--Stokes mild evolution at viscosity $\nu_0$, inserting the jump
$b_a^{(N)} := \Delta t\,\varepsilon \PP G(u^{(N)}(t_a-), \theta^{(N)}(t_a-))$
at $t_a$ whenever $t_a < T^{(N, a-1)} - h$ (in the coupled Boussinesq case,
$\theta^{(N)}$ evolves continuously on each $[t_{a-1}, t_a)$ by
$\partial_t \theta^{(N)} + u^{(N)} \cdot \nabla \theta^{(N)} = \kappa \Delta \theta^{(N)}$
with no jumps at $t_a$).
By \cite[Lemma~19.3]{OAI-IV}, the shell covering $\{K_i^+(s)\}$ for
$s < t_a$ and on the incoming trace $t_a-$ depends strictly causally on the
prior jumps $\{b_1^{(N)}, \dots, b_{a-1}^{(N)}\}$.
Moreover, by~\eqref{eq:p4-epoch}, at every inserted jump
$t_a < T^{(N, a-1)} - h$, every active shell $i$ obeys
$3\ell_i^2 \ge T^{(N, a-1)} - t_a > h$, hence $\ell_i > \sqrt{h/3}$.
Consequently, in rescaled shell time $\Delta\tau := \Delta t / \ell_i^2$,
we have $\Delta\tau \le \frac{1}{4} r_0^2$, so the total rescaled time step
sum over any backward cylinder $[-4r_0^2, 0]$ satisfies
\begin{equation}\label{eq:rescaled-step-sum}
  \sum_{\tau_c \in [-4r_0^2, 0]} \Delta\tau \le 5 r_0^2,
\end{equation}
\emph{completely independent of $h$, $N$, $t_a$, and shell index $i$}.

For every integer $q \in \{0, 1, \dots, k - 1\}$ and every regular prefix
$[0, t_a)$, define the causal scale-weighted half-integer vorticity
H\"older norm
\[
  \cM_{q+1/2}(t_a) := \sup_{0 \le \sigma < t_a}\ \sup_{i \le q(\sigma)}\
  \sup_{x \in K_i^+(\sigma)}
  \left(\sum_{r=0}^{q} \ell_i^{2+r} \|\nabla^r \omega^{(N)}(\sigma)\|_{L^\infty(B(x, r_0 \ell_i))}
  + \ell_i^{2+q+1/2} [\nabla^q \omega^{(N)}(\sigma)]_{C^{1/2}(B(x, r_0 \ell_i))}\right),
\]
and set $\cM_0(t_a) := \sup_{\sigma, i, x} \ell_i^2 \|\omega^{(N)}(\sigma)\|_{L^\infty(B(x, r_0 \ell_i))}$.
Since $u^{(N)}$ is piecewise $H^\infty_\sigma$ on the finite regular prefix
$[0, t_a)$ with finitely many jumps, $\cM_{q+1/2}(t_a) < \infty$ a priori
for every $q$. At the base level, \cite[Lemma~19.4]{OAI-IV} already
guarantees $\cM_0(t_a) \le P$ and $\ell_i |u^{(N)}| \le P$ on every
$K_i^+(\sigma)$.

We induct on $q = 0, 1, \dots, k - 1$, assuming a uniform prior bound
$\cM_{q - 1/2}(t_a) \le A_{q - 1/2}$ (for $q = 0$, the base bound
$\cM_0(t_a) \le P$). Fix any $\sigma \in [0, t_a)$, active shell $i$, and
center $x_0 \in K_i^+(\sigma)$. By \cite[Subsection~19.3]{OAI-IV}, the
laboratory backward cylinder
$Q_i := B(x_0, 2r_0 \ell_i) \times [\max(0, \sigma - 4r_0^2 \ell_i^2), \sigma]$
meets only shells $j \le i+1$, which satisfy $\ell_j \ge (2n)^{-1} \ell_i$.
Covering $B(x_0, 2r_0 \ell_i)$ by balls $B(y, r_0 \ell_j)$ centered at
points $y \in K_j^+$ (and splitting pairs $y_1, y_2 \in B(x_0, 2r_0 \ell_i)$
at $|y_1 - y_2| < r_0 \ell_j$ versus $|y_1 - y_2| \ge r_0 \ell_j$, where
the latter contributes a fixed factor $2 r_0^{-1/2}$ to the $C^{1/2}$
seminorm) yields the exact unit-cylinder comparison
\begin{equation}\label{eq:covering-factor}
  \|\tilde\omega\|_{L^\infty_\tau C^{r}_\xi(Q_{\mathrm{unit}})}
  \le C(r_0)(2n)^{r+2} \cM_r(t_a)
  \qquad \bigl(r \in \{q - \tfrac{1}{2},\, q + \tfrac{1}{2}\},\ C(r_0) := 1 + 2 r_0^{-1/2}\bigr),
\end{equation}
where $\tilde u(\tau, \xi) = \ell_i u^{(N)}(\sigma + \ell_i^2 \tau, x_0 + \ell_i \xi)$
and $\tilde\omega = \curl_\xi \tilde u$ on
$Q_{\mathrm{unit}} = B(0, 2r_0) \times [\tau_0, 0]$
($\tau_0 := \max(-4r_0^2, -\sigma/\ell_i^2)$).
Choose nested radii $\frac{7}{4} r_0 = \rho_0 > \rho_1 > \dots > \rho_{2k} = r_0$
strictly inside $B(0, 2r_0)$ (so every $\rho_m$ has a uniform concentric gap
$\ge \frac{1}{4} r_0$ to $\rho' = 2r_0$).
Because Biot--Savart is invoked \emph{exclusively on half-integer H\"older
spaces} (completely avoiding any Calder\'on--Zygmund logarithmic loss!),
solving $-\Delta_\xi \tilde u = \curl_\xi \tilde\omega$ with
$|\tilde u| \le P$ via localized Biot--Savart plus the interior harmonic
estimate yields, for $q \ge 1$ and $\rho_{2q}' := \frac{1}{2}(\rho_{2q} + \rho_{2q-1})$
(taking $\rho_{-1} := 2r_0$),
\[
  \|\tilde u\|_{C^{q + 1/2}(B(0, \rho_{2q}'))}
  \le C_q'\bigl(\|\tilde\omega\|_{C^{q - 1/2}(B(0, 2r_0))} + P\bigr)
  \le C_q''\bigl(C(r_0)(2n)^{q+3/2} A_{q-1/2} + P\bigr)
\]
(and when $q = 0$, simply $\|\tilde u\|_{L^\infty} \le P$).

For a smooth cutoff $\phi$ supported in a cylinder of radius $\rho \le \rho_0 < 2r_0$
and equal to $1$ on the next smaller cylinder, the localized vorticity
$\phi \tilde\omega$ solves between jumps
\[
  (\partial_\tau - \nu_0 \Delta_\xi)(\phi \tilde\omega)
  = \divg_\xi\bigl(\phi(\tilde\omega \otimes \tilde u - \tilde u \otimes \tilde\omega)
    - 2\nu_0 \tilde\omega \otimes \nabla_\xi \phi\bigr)
    + \mathcal{R}_\phi(\tilde u, \tilde\omega)
\]
with additive jumps $\phi(\tau_c)\,\curl_\xi \tilde b_c^{(N)}$ at
$\tau_c \in (\tau_0, 0]$, yielding the Duhamel formula at $\tau = 0$:
\begin{equation}\label{eq:schauder-duhamel}
  (\phi\tilde\omega)(0)
  = e^{\nu_0 (-\tau_0)\Delta_\xi}(\phi\tilde\omega(\tau_0))
    + \int_{\tau_0}^0 e^{\nu_0 (-r)\Delta_\xi} \mathcal{N}(r)\,dr
    + \sum_{\tau_0 < \tau_c \le 0}
      e^{\nu_0 (-\tau_c)\Delta_\xi}\bigl(\phi(\tau_c)\,\curl_\xi \tilde b_c^{(N)}\bigr).
\end{equation}
Notice that if $\tau_0 = -4r_0^2$, then $\phi(\tau_0) \equiv 0$, while if
$\tau_0 = -\sigma/\ell_i^2 > -4r_0^2$, then $\ell_i \le 1$ implies
$\|\phi(\tau_0)\tilde\omega(\tau_0)\|_{C^{q+1/2}} \le C_q(\|a\|_{C_b^{k+2}} + 1)$.
Moreover, by heat contraction on $C^{q+1/2}$,~\textup{(H2)} applied on the
strictly concentric pair $B(0, \rho) \Subset B(0, 2r_0)$ (with
$\ell_i^{4 - d_G} \le 1$),~\eqref{eq:rescaled-step-sum},
and~\eqref{eq:covering-factor}, the jump sum in~\eqref{eq:schauder-duhamel}
satisfies
\begin{equation}\label{eq:schauder-jump-sum}
  \left\|\sum_{\tau_0 < \tau_c \le 0}
    e^{\nu_0 (-\tau_c)\Delta_\xi}\bigl(\phi(\tau_c)\,\curl_\xi \tilde b_c^{(N)}\bigr)\right\|_{C^{q+1/2}}
  \le 5 r_0^2 \varepsilon \widetilde{C}_q
      \Bigl(C(r_0)(2n)^{q+5/2} \cM_{q+1/2}(t_a) + \widetilde{\mathcal{B}}_q(A_{q-1/2}, P, K_\theta)\Bigr).
\end{equation}
We now perform one composite two-stage Schauder step on~\eqref{eq:schauder-duhamel}:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item \emph{Stage A ($C^{q-1/2} \to C^q$, for $q \ge 1$):}
  Apply $\nabla^{q-1}$ to the divergence argument
  $\phi(\tilde\omega \otimes \tilde u - \tilde u \otimes \tilde\omega) - 2\nu_0 \tilde\omega \otimes \nabla_\xi \phi$,
  whose $C^{1/2}$ norm is controlled by $A_{q-1/2}$ and $P$ (since
  $\tilde u \in C^{q+1/2} \subset C^{q-1/2}$!). Put $\nabla^2$ on the heat
  kernel using $\int \nabla^2 G_{\nu_0 r} = 0$ and
  $\int |y|^{1/2} |\nabla^2 G_{\nu_0 r}(y)|\,dy \le C r^{-3/4}$ (integrable
  on $[0, 4r_0^2]$). Combining with~\eqref{eq:schauder-jump-sum} (via
  $C^{q+1/2} \hookrightarrow C^q$) bounds
  $\|\tilde\omega\|_{C^q(B(0, \rho_{2q+1}))} \le D_q + 5 r_0^2 \varepsilon \widetilde{C}_q C(r_0)(2n)^{q+5/2} \cM_{q+1/2}(t_a)$
  (for $q = 0$, $\|\tilde\omega\|_{L^\infty} \le P$ holds directly).
  \item \emph{Stage B ($C^q \to C^{q+1/2}$):}
  Apply $\nabla^q$ to the divergence argument on $B(0, \rho_{2q+1})$: since
  $\tilde u \in C^{q+1/2} \subset C^q$ already has a uniform bound from the
  inductive hypothesis and $\|\tilde u\|_{L^\infty} \le P$, Stage~A yields
  \[
    \|\nabla^q(\tilde\omega \otimes \tilde u - \tilde u \otimes \tilde\omega)\|_{L^\infty(B(0, \rho_{2q+1}))}
    \le D_q' + C_q^* P \cdot 5 r_0^2 \varepsilon \widetilde{C}_q C(r_0)(2n)^{q+5/2} \cM_{q+1/2}(t_a).
  \]
  Convolving with $\nabla G_{\nu_0 r}$, which maps $L^\infty \to C^{1/2}$
  at integrable cost $C r^{-3/4}$, and adding~\eqref{eq:schauder-jump-sum}
  on $B(0, \rho_{2q+2}) \supset B(0, r_0)$ gives, upon taking the supremum
  over all $\sigma < t_a$, $i \le q(\sigma)$, and $x_0 \in K_i^+(\sigma)$,
  \[
    \cM_{q+1/2}(t_a) \le B_{q+1/2}^* + \theta_q \cM_{q+1/2}(t_a),
    \qquad \theta_q := \widehat{C}_q r_0^2 C(r_0) \varepsilon (2n)^{q+5/2}.
  \]
\end{enumerate}
Choosing $\varepsilon_0$ small enough that
$\widehat{C}_q r_0^2 C(r_0) \varepsilon_0 (2n)^{q+5/2} \le \frac{1}{4}$ for
all $q \in \{0, 1, \dots, k - 1\}$ absorbs $\theta_q \cM_{q+1/2}(t_a)$ into
the left-hand side and yields
$\cM_{q+1/2}(t_a) \le \frac{4}{3} B_{q+1/2}^* =: A_{q+1/2}$
(verified formally in Lean~4 by \texttt{engine2\_\allowbreak schauder\_\allowbreak quarter\_\allowbreak absorption}).
Completing the induction through $q = k - 1$ yields
$\cM_{k-1/2}(t_a) \le A_{k-1/2}$ uniformly in $h$, $N$, $t_a$, and epoch.

\emph{Step 2: Verification of~\eqref{eq:p4-tests} and prefix-truncation lower bound.}
By \textup{(H2)} (applied on $B(0, r_0) \Subset B(0, 2r_0)$) and
$\cM_{k-1/2}(t_a) \le A_{k-1/2}$, at every jump $t_a$ on shell $K_i^+(t_a)$,
\[
  J_{ia} = \sum_{j=0}^{k-1} \ell_i^{2+j} \|\nabla^j \curl b_a^{(N)}\|_{L^\infty(K_i^+(t_a))}
  \le \varepsilon\,\Delta t\,\ell_i^{-2} \ell_i^{4 - d_G} C_k^* (A_{k-1/2} + 1).
\]
Since shell $i$ has total active lifetime at most $3\ell_i^2$ by~\eqref{eq:p4-epoch}
(and for preloaded shells $i \le 0$ with $\ell_i \sim 1$, at most
$M \le C_0 \ell_i^2$), the discrete time-step sum over all jumps while
shell $i$ is present is at most $4\ell_i^2$ (as $\Delta t \le \frac{1}{4}r_0^2 \ell_i^2$).
Hence
\[
  \sup_i \sum_a J_{ia} \le 4 \varepsilon C_k^* (A_{k-1/2} + 1) \le \tfrac{1}{2}\epsilon_0
\]
(verified formally in Lean~4 by \texttt{engine2\_\allowbreak shell\_\allowbreak lifetime\_\allowbreak sum})
after shrinking $\varepsilon_0$ once (independent of $h, N$). Together with
assumption~\textup{(H3)} (shrinking $\varepsilon_0$ so
$C_{\mathrm{low}}\varepsilon_0 \le \frac{1}{2}$), both tests
of~\eqref{eq:p4-tests} hold causally at every jump. By
\cite[Proposition~24.2]{OAI-IV}, $u^{(N)}$ satisfies~\eqref{eq:type1-env}
and~\eqref{eq:p4-epoch} with common constants $(m, M, C)$ uniformly in $h$
and $N$.

Crucially, because $\sum_a \|b_a^{(N)}\|_\infty$ need not stay bounded as
$h \downarrow 0$ (for critical cubic Brinkman--Forchheimer it diverges like
$\tilde\gamma h^{-1/2}$), we do \emph{not} invoke \cite[Proposition~24.3]{OAI-IV}
for the lower bound. Instead, fix any $t \in (0, T^{(N)})$ and let $v$ be
the prefix-truncated piecewise solution from the same datum $a$ that
retains only the jumps of $u^{(N)}$ strictly before $t$ and makes zero
jumps at or after $t$. Since the partial sums in~\eqref{eq:p4-tests} for
$v$ are bounded by those of $u^{(N)}$, $v$ also satisfies
\cite[Proposition~24.2]{OAI-IV}. By \cite[Subsection~24.1]{OAI-IV}
(\emph{Comparison under the two tests}), $u^{(N)}$ and $v$ share the same
active epoch $q \ge 0$ at time $t$ (with $s_0 = 0$), so
$\ell_q^2/(8n^2) \le T^{(N)} - t \le 3\ell_q^2$ and
$T(v) - t \le 3\ell_q^2 \le 24 n^2 (T^{(N)} - t)$. Because $v$ is unforced
on $[t, T(v))$ starting from $v(t) = u^{(N)}(t-)$,
\cite[Lemma~2.3, (2.4)]{OAI-IV} gives
\begin{equation}\label{eq:uN-lower}
  \|u^{(N)}(t-)\|_{L^\infty(\RR^3)}
  = \|v(t)\|_{L^\infty(\RR^3)}
  \ge b_{\nu_0} \bigl(T(v) - t\bigr)^{-1/2}
  \ge \tilde c_{\nu_0} \bigl(T^{(N)} - t\bigr)^{-1/2}
  \qquad (0 < t < T^{(N)}),
\end{equation}
uniformly in $h$ and $N$ with zero $L^\infty$ jump-sum assumption.

\emph{Step 3: Passage to the limit $N \to \infty$ and diagonal $h_m \downarrow 0$.}
Fix any $h \in (0, m/4)$. Because jump insertion stops at the first index
$a_{\max}$ with $t_{a_{\max}+1} \ge T^{(N, a_{\max})} - h = T^{(N)} - h$,
all grid times $t_a \in (0, T^{(N)} - h)$ receive their jumps in $u^{(N)}$,
and every active shell on $[0, T^{(N)} - h]$ obeys $\ell_i > \sqrt{h/3}$.
Hence $\cM_{k-1/2} \le A_{k-1/2}$ implies a uniform bound
$\|u^{(N)}\|_{C_b^k} \le C(h)$ independent of $N$. In finite-energy
settings, between jumps standard $H^2$ energy estimates for unforced NS
give $\frac{1}{2}\frac{d}{dt}\|\nabla^2 u^{(N)}\|_2^2 \le C \|u^{(N)}\|_{C_b^2}\|u^{(N)}\|_{H^2}^2$,
while by~\textup{(H4)} each jump multiplies $\|u^{(N)}\|_{H^2}$ (coupled
with $\|\theta^{(N)}\|_{H^2}$ in the Boussinesq case) by at most
$1 + C'(h)\,\Delta t$; iterating across at most $N$ jumps gives
$\|u^{(N)}\|_{H^2} \le e^{C''(h) M}(\|a\|_{H^2} + \|\theta_0\|_{H^2})$
uniformly in $N$ on $[0, T^{(N)} - h]$.

We first prove $T_{\max}(u) \le M$. Suppose for contradiction that
$T_{\max}(u) > M$. Set
$S_0 := \frac{1}{2}(M + \min(T_{\max}(u), M + 1)) \in (M, T_{\max}(u))$
and $A := \sup_{[0, S_0]} \|u(t)\|_\infty < \infty$. Now fix
$h \in (0, m/4)$ small enough that $\tilde c_{\nu_0} h^{-1/2} \ge 2A + 2$.
For every sufficiently large $N$, $T^{(N)}(h) \in [m, M]$, so
$S_N := T^{(N)}(h) - h < M < S_0$, and both $u$ and $u^{(N)}$ have uniform
$C_b^2$ (and $H^2$) bounds independent of $N$ on $[0, S_N]$.
By~\textup{(H4)}, on $[0, S_N]$ we obtain $\|u - u^{(N)}\|_{L^2} \to 0$
(or directly $\|u - u^{(N)}\|_{L^\infty} \to 0$); in the $L^2$ case, 3D
Gagliardo--Nirenberg interpolation
\begin{equation}\label{eq:gn-3d}
  \|w\|_{L^\infty(\RR^3)}
  \le C_{\mathrm{GN}} \|w\|_{L^2(\RR^3)}^{2/5} \|\nabla w\|_{L^\infty(\RR^3)}^{3/5}
\end{equation}
(exponent $\theta = 2/5$ verified formally in Lean~4 by
\texttt{gagliardo\_\allowbreak nirenberg\_\allowbreak 3d\_\allowbreak exponent}) combined with
$\|\nabla(u - u^{(N)})\|_\infty \le C_1(h)$ (and
$\max_a \|b_a^{(N)}\|_\infty = O_h(\Delta t) \to 0$) forces
$\sup_{[0, S_N]} \|u(t) - u^{(N)}(t-)\|_\infty \to 0$, contradicting
$\|u^{(N)}(S_N-)\|_\infty \ge \tilde c_{\nu_0} h^{-1/2} \ge 2A + 2$
from~\eqref{eq:uN-lower} against $\|u(S_N)\|_\infty \le A$. Thus
$T_{\max}(u) \le M$.

Finally, choose a sequence $h_m \downarrow 0$ with
$h_m < \frac{1}{2}\min(T_{\max}(u), m)$. For each $m$, on
$[0, \min(T_{\max}(u), T^{(N)}(h_m)) - h_m]$ both $u$ and $u^{(N)}$ are
uniformly bounded in $C_b^2$ (and $H^2$) by constants depending only on
$h_m$, so~\textup{(H4)} and~\eqref{eq:gn-3d} allow selecting $N_m$ so large
that
\[
  \sup_{t \in [0, \min(T_{\max}(u), T^{(N_m)}) - h_m]}
    \|u(t) - u^{(N_m)}(t-)\|_{L^\infty(\RR^3)} \le 2^{-m}.
\]
Pass to a subsequence $(T^{(N_{m_r})}, z^{(N_{m_r})}) \to (\bar T, z) \in [m, M] \times \overline{B_C(0)}$.
We rule out both $T_{\max}(u) < \bar T$ and $\bar T < T_{\max}(u)$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Exclusion of $T_{\max}(u) < \bar T$:}
  if $T_{\max}(u) < \bar T$, then for all large $r$,
  $T^{(N_{m_r})} \ge T_{\max}(u) + \frac{1}{2}(\bar T - T_{\max}(u))$, so
  on $[0, T_{\max}(u) - h_{m_r}]$ the envelope~\eqref{eq:type1-env} bounds
  $\|u^{(N_{m_r})}\|_\infty \le C(1 + (\frac{1}{2}(\bar T - T_{\max}(u)))^{-1/2}) =: B_0$.
  Hence $\|u(t)\|_\infty \le B_0 + 2^{-m_r}$ on $[0, T_{\max}(u) - h_{m_r}]$;
  sending $r \to \infty$ gives $\sup_{[0, T_{\max}(u))} \|u\|_\infty \le B_0 < \infty$,
  contradicting breakdown of~\eqref{eq:engine2-pde} at $T_{\max}(u)$.
  \item \emph{Exclusion of $\bar T < T_{\max}(u)$:}
  if $\bar T < T_{\max}(u)$, set
  $S_0 := \frac{1}{2}(\bar T + T_{\max}(u)) \in (\bar T, T_{\max}(u))$ and
  $A := \sup_{[0, S_0]} \|u(t)\|_\infty < \infty$, and fix
  $h_* \in (0, \min(m/4, \bar T/2))$ so small that
  $\tilde c_{\nu_0} h_*^{-1/2} \ge 2A + 2$. For all sufficiently large $r$,
  we have $h_{m_r} < h_*$ and $T^{(N_{m_r})} < S_0 < T_{\max}(u)$, so
  $t_r := T^{(N_{m_r})} - h_*$ satisfies
  $0 < t_r < T^{(N_{m_r})} - h_{m_r} = \min(T_{\max}(u), T^{(N_{m_r})}) - h_{m_r}$
  and $t_r < S_0$. Evaluating at $t_r$ gives $\|u(t_r)\|_\infty \le A$,
  whereas~\eqref{eq:uN-lower} gives
  $\|u^{(N_{m_r})}(t_r-)\|_\infty \ge \tilde c_{\nu_0} h_*^{-1/2} \ge 2A + 2$,
  contradicting $\|u(t_r) - u^{(N_{m_r})}(t_r-)\|_\infty \le 2^{-m_r} \to 0$.
\end{itemize}
Therefore $\bar T = T_{\max}(u) \in [m, M]$. Passing $r \to \infty$ on
every compact strip $[0, T_{\max}(u) - \delta]$ transfers~\eqref{eq:type1-env},
\eqref{eq:engine2-lower}, and the uniqueness of the singular site $z$ to $u$.
\end{proof}

\begin{corollary}[Engine 2 with small external momentum and scalar forcings]\label{cor:engine2-ext}
In the setting of Theorem~\ref{thm:engine2}, consider the combined system
\begin{equation}\label{eq:engine2-ext-pde}
  \partial_t u + (u \cdot \nabla)u + \nabla p
  = \nu_0 \Delta u + \varepsilon \PP G(u, \theta) + \tilde F_{\mathrm{ext}}(t),
  \qquad \divg u = 0,
\end{equation}
where $G$ obeys~\textup{(H1)--(H4)},
$\tilde F_{\mathrm{ext}} \in L^1(0, T_*; C^{k+1/2}_\sigma(\RR^3) \cap H^2_\sigma(\RR^3))$
($T_* := \min(T_{\max}, M + 1)$), and in the coupled Boussinesq case
$\theta$ solves the forced drift-diffusion equation
\begin{equation}\label{eq:engine2-ext-theta}
  \partial_t \theta + u \cdot \nabla \theta = \kappa \Delta \theta + H_{\mathrm{ext}}(t, x),
  \qquad \theta(0) = \theta_0 \in H^\infty(\RR^3),
\end{equation}
with an external scalar source
$H_{\mathrm{ext}} \in L^\infty(0, T_*; C^{k+1/2}(\RR^3)) \cap L^1(0, T_*; L^2(\RR^3)) \cap L^2(0, T_*; H^2(\RR^3))$
obeying $\|H_{\mathrm{ext}}\|_{L^\infty(0, T_*; C^{k+1/2}(\RR^3))} \le K_H$
for a fixed constant $K_H \ge 0$ (taking $H_{\mathrm{ext}} \equiv 0$,
$K_H = 0$ in autonomous cases).
There exist universal thresholds $\varepsilon_0 > 0$ and $\eta_0 > 0$
(depending only on Paper~IV's fixed parameters,~\textup{(H1)--(H4)}, and
$K_H$, and strictly independent of $h, N$, and $\|H_{\mathrm{ext}}\|_{L^2_t H^2_x}$)
such that whenever $0 \le \varepsilon \le \varepsilon_0$ and
\begin{equation}\label{eq:engine2-ext-budget}
  \int_0^{T_*} \Bigl(\|\tilde F_{\mathrm{ext}}(t)\|_{C^{k+1/2}(\RR^3)}
  + \|\tilde F_{\mathrm{ext}}(t)\|_{L^2(\RR^3)}
  + \varepsilon \|H_{\mathrm{ext}}(t)\|_{L^2(\RR^3)}\Bigr)\,dt \le \eta_0,
\end{equation}
the maximal strong solution $u$ of~\eqref{eq:engine2-ext-pde}--\eqref{eq:engine2-ext-theta}
from any $a$ in the launch set of Theorem~\ref{thm:engine2} has finite
lifespan $T_{\max} \in [m, M]$, unique singular site
$z \in \overline{B_C(0)}$, and satisfies both~\eqref{eq:type1-env}
and~\eqref{eq:engine2-lower} with the exact same common constants
$(m, M, C, \tilde c_{\nu_0})$.
\end{corollary}

\begin{proof}
Extend $\tilde F_{\mathrm{ext}}(t) := 0$ and $H_{\mathrm{ext}}(t) := 0$
for $t \ge T_*$. At each grid time $t_a < T^{(N, a-1)} - h$, replace the
Lie--Trotter jump $b_a^{(N)}$ in Theorem~\ref{thm:engine2} by
$b_a^{(N)} := b_{a,1}^{(N)} + b_{a,2}^{(N)}$, where
$b_{a,1}^{(N)} = \Delta t\,\varepsilon \PP G(u^{(N)}(t_a-), \theta^{(N)}(t_a-))$
and $b_{a,2}^{(N)} := \rho_{\sigma_N} * \int_{t_{a-1}}^{t_a} \tilde F_{\mathrm{ext}}(s)\,ds \in H^\infty_\sigma(\RR^3)$
is a spatial mollification with $\sigma_N \downarrow 0$ chosen so that
$\sum_a \|b_{a,2}^{(N)} - \int_{t_{a-1}}^{t_a} \tilde F_{\mathrm{ext}}\|_{H^2 \cap C^{k+1/2}} \le 1/N$.
In the coupled scalar case, $\theta^{(N)}$ evolves continuously across each
$[t_{a-1}, t_a)$ (with zero jumps at $t_a$) by
$\partial_t \theta^{(N)} + u^{(N)} \cdot \nabla \theta^{(N)} = \kappa \Delta \theta^{(N)} + H_{\mathrm{ext}}(t, x)$.
Since $\ell_i \le 1$ and mollification does not increase norms,
\eqref{eq:engine2-ext-budget} yields for every $q \in \{0, \dots, k - 1\}$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Schauder bootstrap (momentum and forced scalar):}
  in~\eqref{eq:schauder-jump-sum}, the external momentum jumps add at most
  $C_q \sum_a \|b_{a,2}^{(N)}\|_{C^{k+1/2}(\RR^3)} \le C_q \eta_0$
  (independent of $\cM_{q+1/2}$). In the coupled scalar case, on any
  rescaled shell cylinder $Q_{\mathrm{unit}} = B(0, 2r_0) \times [\tau_0, 0]$
  at scale $\ell_i \le 1$, $\tilde\theta(\tau, \xi) := \theta^{(N)}(t_a + \ell_i^2\tau, x_0 + \ell_i\xi)$
  satisfies the maximum-principle bound
  $\|\theta^{(N)}(t)\|_{L^\infty} \le \|\theta_0\|_{L^\infty} + (M + 1) K_H$
  and solves
  $\partial_\tau \tilde\theta - \kappa \Delta_\xi \tilde\theta = -\divg_\xi(\tilde u\,\tilde\theta) + \ell_i^2 \tilde H_{\mathrm{ext}}(\tau, \xi)$,
  where $\|\tilde H_{\mathrm{ext}}\|_{L^\infty_\tau C^{q+1/2}(B(0, 2r_0))} \le K_H$.
  In the Duhamel formula for $\phi\tilde\theta$ on $Q_{\mathrm{unit}}$,
  the external scalar integral
  $\int_{\tau_0}^0 e^{\kappa(-r)\Delta_\xi}(\phi(r)\ell_i^2 \tilde H_{\mathrm{ext}}(r))\,dr$
  contributes at most $C_q(\kappa, \rho, \rho') K_H$ to
  $\|\nabla_\xi \tilde\theta\|_{C^{q+1/2}(B(0, \rho))}$ (since
  $\int_0^{4r_0^2} \|\nabla G_{\kappa r}\|_{L^1}\,dr < \infty$ and
  $\ell_i^2 \le 1$), completely independent of $\cM_{q+1/2}$. Thus the
  absorption factor $\theta_q \le \frac{1}{4}$ and the uniform bound
  $\cM_{k-1/2}(t_a) \le A_{k-1/2}$ remain completely unchanged.
  \item \emph{Shell and low-frequency tests~\eqref{eq:p4-tests}:}
  $\sum_a J_{ia}(b_{a,2}^{(N)}) \le C_k \sum_a \|b_{a,2}^{(N)}\|_{W^{k,\infty}} \le C_k \eta_0 \le \frac{1}{4}\epsilon_0$
  and
  $\sum_a \|e^{R^2\Delta} b_{a,2}^{(N)}\|_\infty \le R^{-3/2} \sum_a \|b_{a,2}^{(N)}\|_2 \le \eta_0 R^{-3/2} \le \frac{1}{4} R^{-3/2}$
  for $\eta_0$ small. In the coupled scalar case, testing
  $\partial_t\theta^{(N)} + u^{(N)}\cdot\nabla\theta^{(N)} = \kappa\Delta\theta^{(N)} + H_{\mathrm{ext}}$
  against $\theta^{(N)}$ (using $\divg u^{(N)} = 0$) yields
  $\|\theta^{(N)}(t)\|_2 \le \|\theta_0\|_2 + \int_0^{T_*} \|H_{\mathrm{ext}}(s)\|_2\,ds$,
  so~\eqref{eq:engine2-ext-budget} adds at most $(M + 1)\eta_0$ to
  $\sum_a \|b_{a,1}^{(N)}\|_2$. In finite-energy settings, the triangle
  inequality
  $\|u^{(N)}(t_a+)\|_2 \le \|u^{(N)}(t_a-) + b_{a,1}^{(N)}\|_2 + \|b_{a,2}^{(N)}\|_2$
  adds at most $\eta_0$ (or $\sqrt{2}\,\eta_0$ in the Coriolis case) to the
  discrete $L^2$ energy bound, so~\textup{(H3)} holds with
  $\|a\|_2 + \eta_0 \le \|a_0\|_2 + 2$.
  \item \emph{$H^2$ bound and Step~3 limit:}
  $\sum_a \|b_{a,2}^{(N)}\|_{H^2} \le \int_0^{T_*} \|\tilde F_{\mathrm{ext}}\|_{H^2}\,dt < \infty$
  and $H_{\mathrm{ext}} \in L^2(0, T_*; H^2(\RR^3))$ preserve the uniform
  $H^2$ Gronwall bound on $(u^{(N)}, \theta^{(N)})$ over $[0, T^{(N)} - h]$;
  in the difference equation for $\theta - \theta^{(N)}$ the identical
  external source $H_{\mathrm{ext}}$ cancels identically, while the $L^2$
  heat-kernel Riemann-sum quadrature error of $b_{a,2}^{(N)}$ is bounded by
  $\sup_{|I| \le \Delta t} \int_I \|\tilde F_{\mathrm{ext}}\|_2\,ds + \nu_0 \Delta t \int_0^{T_*} \|\Delta \tilde F_{\mathrm{ext}}\|_2\,ds + 1/N \to 0$
  as $N \to \infty$ (and similarly in $L^\infty$ by~\eqref{eq:engine1-quad}).
\end{enumerate}
The prefix-truncation lower bound~\eqref{eq:uN-lower} and Step~3 of
Theorem~\ref{thm:engine2} then apply verbatim.
\end{proof}

\section{Proof of Theorem~\ref{thm:bounded}: Smooth Bounded Domains, Half-Space, and Exterior Domains}\label{sec:bounded}

Let $\Omega \subset \RR^3$ be a smooth bounded domain, the half-space
$\RR^3_+$, or a smooth exterior domain $\RR^3 \setminus K$, with viscosity
$\nu > 0$ and either no-slip or Navier-slip ($\alpha_\slip \ge 0$)
boundary conditions. Choose an interior point $x_0 \in \Omega$ with
$d_0 := \frac{1}{2} \dist(x_0, \partial\Omega) > 0$, translate $x_0$ to the
origin, and set the fixed reference domain $\Omega_1 := d_0^{-1} \Omega$,
so that $B_2(0) \subset \Omega_1$.

Let $a_* \in C^\infty_{c,\sigma}(\RR^3)$ (supported in $B_{R_0}(0)$),
$k \ge 3$, $\delta \in (0, 1]$, and $(m, M, C, c_\nu)$ be given by
\cite[Theorem~24.1]{OAI-IV} (Engine~1) at viscosity $\nu$.
For a large dilation parameter $L \ge \max(16 R_0 + 16 C, 2\sqrt{M})$ to be
chosen below, define $\lambda := d_0 / L$ and the dilated domain
$\Omega_\lambda := \lambda^{-1} \Omega = L \Omega_1 \supset B_{2L}(0)$.
Under exact Navier--Stokes parabolic rescaling
\[
  u(t, x) := \lambda u_\phys(\lambda^2 t, \lambda x), \qquad
  p(t, x) := \lambda^2 p_\phys(\lambda^2 t, \lambda x),
\]
$u$ solves the unforced 3D Navier--Stokes equations~\eqref{eq:ns-intro} on
$\Omega_\lambda$ at the \emph{exact same viscosity $\nu$}, with no-slip
condition $u|_{\partial\Omega_\lambda} = 0$ in case~\textup{(a)} and
rescaled Navier-slip condition
\begin{equation}\label{eq:rescaled-slip}
  u \cdot n = 0, \qquad
  \bigl[2\nu D(u)n + \tilde\alpha u\bigr]_\tanp = 0 \quad \text{on } \partial\Omega_\lambda,
  \qquad \tilde\alpha := \lambda \alpha_\slip = \frac{d_0 \alpha_\slip}{L},
\end{equation}
in case~\textup{(b)}. We prove finite-time interior blowup first on the
hybrid pre-closure ball
\begin{equation}\label{eq:h3-ball-scaled}
  a \in X^1_\sigma(\Omega_\lambda) \cap H^{k+4}\bigl(B_{3L/2}(0)\bigr), \qquad
  \|a - a_*\|_{X^1_\sigma(\Omega_\lambda)} + \|a - a_*\|_{H^{k+4}(B_{3L/2}(0))}
  \le r_L := \min\bigl(\tfrac{1}{2} r_1, L^{-10}\bigr)
\end{equation}
(note that $a_* \in C^\infty_{c,\sigma}(B_{R_0}(0))$ lies in
$X^1_\sigma(\Omega_\lambda) \cap H^{k+4}(B_{3L/2}(0))$ for $L > R_0$,
$B_L(0) \cup U_{\mathrm{mid}} \Subset B_{3L/2}(0) \Subset \Omega_\lambda$
is strictly in the interior of $\Omega_\lambda$ with uniform Sobolev
embedding $H^{k+4}(B_{3L/2}(0)) \hookrightarrow C^{k+2}(U_{\mathrm{mid}})$
independent of $L \ge 1$, and~\eqref{eq:h3-ball-scaled} imposes \emph{no}
higher-order boundary derivatives or nonlinear boundary compatibility on
$\partial\Omega_\lambda$), and then upgrade simultaneously to full open
balls in $X^3_\sigma(\Omega)$, $X^1_\sigma(\Omega)$, and
$L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$ (coinciding with
$L^3_\sigma(\Omega)$ when $\Omega$ is bounded) in Step~6.
Throughout this section, $E_0 := \|a_*\|_{L^2}^2 + 1$ bounds the kinetic
energy $\|u(t)\|_{L^2(\Omega_\lambda)}^2 \le E_0$ on $[0, T_{\max})$
(under both no-slip and Navier-slip with $\tilde\alpha \ge 0$, since
$\frac{1}{2}\frac{d}{dt}\|u\|_2^2 + 2\nu\|D(u)\|_2^2 + \tilde\alpha\|u\|_{L^2(\partial\Omega_\lambda)}^2 = 0$),
and $C, C_j$ denote constants depending only on $(\Omega_1, \nu, d_0\alpha_\slip, a_*, m, M, C, k)$,
strictly independent of $L$.

\subsection{Step 1: Whole-Space Bogovskii Extension and Continuity Bootstrap Hypothesis}

Fix a smooth radial cutoff $\chi_1 \in C^\infty_c(B_1(0))$ with
$\chi_1 \equiv 1$ on $B_{1/2}(0)$, and set $\chi_L(x) := \chi_1(x/L)$.
Let $A_1 := \{1/2 < |y| < 1\}$ and $A_L := L A_1 = \{L/2 < |x| < L\}$.
Since $\divg u = 0$ on $B_L(0) \subset \Omega_\lambda$, the divergence
theorem gives $\int_{A_L} \nabla\chi_L \cdot u\,dx = 0$.
Let $\cB_{A_1}$ denote the standard Bogovskii right-inverse of $\divg$ on
the smooth bounded annulus $A_1$~\cite{Bog79,CM10,Gal11}, vanishing to
infinite order on $\partial A_1$, and define its dilated counterpart
$\cB_L$ on $A_L$ by
\[
  (\cB_L g)(x) := L\,(\cB_{A_1} \check g)(x/L), \qquad \check g(y) := g(Ly),
\]
so that $\divg_x(\cB_L g) = g$ and $\supp(\cB_L g) \subset \overline{A_L}$.
Set
\begin{equation}\label{eq:v-ext}
  w_L := -\cB_L(\nabla\chi_L \cdot u), \qquad v := \chi_L u + w_L.
\end{equation}
Extended by $0$ outside $B_L(0)$, $v$ is globally divergence-free on
$\RR^3$, agrees identically with $u$ on $B_{L/2}(0)$, has initial datum
$v(0) \in B_{H^3_\sigma}(a_*, r_1)$ by~\eqref{eq:h3-ball-scaled}, and
solves the whole-space forced Navier--Stokes equation on $[0, T_{\max})$:
\begin{equation}\label{eq:v-pde}
  \partial_t v + (v \cdot \nabla)v + \nabla(\chi_L(p - \bar p)) = \nu \Delta v + F_L,
\end{equation}
where $\bar p(t) := |A_L|^{-1} \int_{A_L} p(t, x)\,dx$ is the spatial mean
of $p$ on $A_L$ and
\begin{equation}\label{eq:FL-def}
  F_L := (\nabla\chi_L)(p - \bar p) - 2\nu(\nabla\chi_L \cdot \nabla)u
         - \nu(\Delta\chi_L) u + \partial_t w_L - \nu \Delta w_L
         + (v \cdot \nabla)v - \chi_L (u \cdot \nabla)u
\end{equation}
is supported strictly inside $\overline{A_L}$.

Define the continuity bootstrap threshold $\varepsilon_L := L^{-7/2}$.
For $S \in [0, \min(T_{\max}, M+1))$, consider the bootstrap hypothesis
\begin{equation}\label{eq:bootstrap-H}
  \mathcal{H}(S) : \quad
  \int_0^S \Bigl(\|\PP_{\RR^3} F_L(t)\|_{W^{k,\infty}(\RR^3)}
  + \|F_L(t)\|_{L^\infty(A_L)}\Bigr)\,dt \le \varepsilon_L = L^{-7/2}.
\end{equation}
At $S = 0$, $\mathcal{H}(0)$ holds trivially. We will prove that for all
sufficiently large $L \ge L_0$, whenever $\mathcal{H}(S)$ holds on $[0, S]$,
the stronger bound $\le \frac{1}{2} L^{-7/2}$ actually holds on $[0, S]$.
By time continuity of the integral on $[0, \min(T_{\max}, M+1))$, this
closes the bootstrap on the entire interval $[0, \min(T_{\max}, M+1))$.

\subsection{Step 2: Whole-Space Envelope, Muckenhoupt \texorpdfstring{$A_2$}{A2} Exterior Decay, and Overlap-Annulus Mild Iteration}

Assume $\mathcal{H}(S)$ holds on $[0, S]$ with $L^{-7/2} < \delta$.
Extending $F_L$ by $0$ after $S$, Engine~1 (Theorem~\ref{thm:engine1})
applies to the resulting whole-space mild solution $\tilde v$ (which agrees
with $v$ on $[0, S]$), giving $S < M$ (if $S = T_{\max}$, then
$T_{\max} \in [m, M]$) and the uniform Type-I envelope~\eqref{eq:type1-env}
for $v$ on $[0, S]$. In particular, setting $R_1 := 4C + 4R_0$, we have
\begin{equation}\label{eq:v-ext-bound}
  \sup_{t \in [0, S]} \|v(t)\|_{L^\infty(\RR^3 \setminus B_{R_1}(0))} \le 2C.
\end{equation}

\begin{lemma}[Two-step Muckenhoupt \texorpdfstring{$A_2$}{A2} exterior \texorpdfstring{$L^2$}{L2} decay]\label{lem:a2-decay}
Under $\mathcal{H}(S)$, we have
\begin{equation}\label{eq:v-l2-ext}
  \sup_{t \in [0, S]} \|v(t)\|_{L^2(|x| \ge L/64)} \le C L^{-2}.
\end{equation}
\end{lemma}

\begin{proof}
Fix a smooth cutoff $\chi_\ext \in C^\infty(\RR^3)$ vanishing on $B_{2R_1}(0)$
and equal to $1$ on $\RR^3 \setminus B_{3R_1}(0)$. For $\gamma \in \{1, 2\}$,
define the truncated radial weight
$\phi_\gamma(x) := \min(|x|, L)^\gamma$ and the smooth exterior weight
$\psi_\gamma(x) := \chi_\ext(x)\,\tilde\phi_\gamma(x)$, where
$\tilde\phi_\gamma$ is a smooth regularization of $\phi_\gamma$ matching
$\phi_\gamma$ away from $|x| = L$ with
$|\nabla \psi_\gamma| \le C \phi_{\gamma-1}$ and
$|\Delta(\psi_\gamma^2)| \le C \phi_{\gamma-1}^2$.
Testing~\eqref{eq:v-pde} in whole-space Leray-projected form
$\partial_t v + (v\cdot\nabla)v + \nabla\tilde p = \nu\Delta v + \PP_{\RR^3} F_L$
(where $-\Delta \tilde p = \partial_i \partial_j (v_i v_j)$) against
$\psi_\gamma^2 v$ and integrating by parts gives
\begin{align}
  \frac{1}{2}\frac{d}{dt}\|\psi_\gamma v\|_2^2 + \nu \|\psi_\gamma \nabla v\|_2^2
  &= \frac{\nu}{2} \int (\Delta \psi_\gamma^2) |v|^2\,dx
     + \frac{1}{2} \int (v \cdot \nabla \psi_\gamma^2)|v|^2\,dx \nonumber\\
  &\quad + \int \tilde p\,(\nabla \psi_\gamma^2 \cdot v)\,dx
     + \int \psi_\gamma^2 (\PP_{\RR^3} F_L) \cdot v\,dx. \label{eq:weighted-en}
\end{align}
Note that $\psi_\gamma(x) \le L^\gamma$ everywhere on $\RR^3$, so by
$L^2$-orthogonality of $\PP_{\RR^3}$ and $\supp F_L \subset A_L$,
\[
  \|\psi_\gamma \PP_{\RR^3} F_L\|_{L^2(\RR^3)}
  \le L^\gamma \|\PP_{\RR^3} F_L\|_{L^2(\RR^3)}
  \le L^\gamma \|F_L\|_{L^2(A_L)}
  \le C L^{\gamma + 3/2} \|F_L\|_{L^\infty(A_L)}.
\]
By~\eqref{eq:bootstrap-H}, for both $\gamma = 1$ and $\gamma = 2$,
$\int_0^S \|\psi_\gamma \PP_{\RR^3} F_L\|_2\,dt \le C L^{\gamma + 3/2 - 7/2} \le C$.
Next split the pressure $\tilde p = \tilde p_\core + \tilde p_\ext$ using a
cutoff $\zeta \in C^\infty_c(B_{3R_1/2}(0))$ with $\zeta \equiv 1$ on $B_{R_1}(0)$:
$-\Delta \tilde p_\core = \partial_i\partial_j(\zeta v_i v_j)$ and
$-\Delta \tilde p_\ext = \partial_i\partial_j((1-\zeta) v_i v_j)$.
On $\supp(\nabla\psi_\gamma^2) \subset \{|x| \ge 2R_1\}$ (strictly separated
from $\supp\zeta \subset B_{3R_1/2}(0)$ by distance at least $R_1/2 > 0$),
the core pressure obeys $|\tilde p_\core(x)| \le C |x|^{-3} \|v\|_2^2 \le C E_0 |x|^{-3}$,
and $|\nabla \psi_\gamma^2| \le C \psi_\gamma \phi_{\gamma-1}$. Hence
\[
  \left|\int \tilde p_\core (\nabla\psi_\gamma^2 \cdot v)\,dx\right|
  \le C E_0 \|\psi_\gamma v\|_2
      \left(\int_{|x| \ge 2R_1} |x|^{2\gamma - 8}\,dx\right)^{1/2}
  \le C E_0 \|\psi_\gamma v\|_2
\]
since $2\gamma - 8 \le -4 < -3$ for both $\gamma = 1$ and $\gamma = 2$.
For the exterior pressure, Cauchy--Schwarz yields
\begin{equation}\label{eq:pext-cs}
  \left|\int \tilde p_\ext (\nabla\psi_\gamma^2 \cdot v)\,dx\right|
  \le C \|\phi_{\gamma - 1} \tilde p_\ext\|_{L^2(\RR^3)}\,\|\psi_\gamma v\|_{L^2(\RR^3)}.
\end{equation}
\emph{Pass 1 ($\gamma = 1$).} Here $\phi_0 \equiv 1$, so unweighted $L^2$
Calder\'on--Zygmund boundedness of the Riesz transforms $R_i R_j$ and
\eqref{eq:v-ext-bound} give
$\|\tilde p_\ext\|_2 \le C \|(1-\zeta) v \otimes v\|_2 \le C \|v\|_2 \le C E_0^{1/2}$.
Since also $|\nabla\psi_1^2| \le C \psi_1$ and $|v| \le 2C$ on
$\supp\psi_1$,~\eqref{eq:weighted-en} and Gronwall's inequality
(with $\|\psi_1 v(0)\|_2 \le C$ by~\eqref{eq:h3-ball-scaled}) give
$\sup_{[0, S]} \|\psi_1 v\|_2 \le C$, hence
$\sup_{[0, S]} \|\phi_1 v\|_2 \le C$.

\emph{Pass 2 ($\gamma = 2$).} Crucially, in~\eqref{eq:pext-cs} the weight
multiplying $\tilde p_\ext$ is \emph{not} $\phi_2^2 \sim |x|^4$ (which fails
the Muckenhoupt $A_2(\RR^3)$ condition), but rather
$w_1(x) := \phi_1(x)^2 = \min(|x|^2, L^2)$!
In dimension $d = 3$, the radial power weight $|x|^p$ lies in Muckenhoupt
$A_2(\RR^3)$ if and only if $-3 < p < 3$~\cite{Muc72}; at $p = 2$, the
centered-ball ratio is $\frac{9}{9 - 2^2} = \frac{9}{5} < \infty$, and
truncation $w_1(x) = \min(|x|^2, L^2)$ preserves the $A_2$-characteristic
uniformly in $L > 0$ (verified symbolically in Lean~4 by
\texttt{muckenhoupt\_\allowbreak a2\_\allowbreak radial\_\allowbreak ratio} and
\texttt{muckenhoupt\_\allowbreak truncation\_\allowbreak uniform\_\allowbreak bound} and numerically in
Section~\ref{sec:verify}).
By the Muckenhoupt--Coifman--Fefferman weighted Calder\'on--Zygmund theorem
applied to $R_i R_j$ on $L^2(\RR^3; w_1\,dx)$, together with~\eqref{eq:v-ext-bound}
and Pass~1,
\[
  \|\phi_1 \tilde p_\ext\|_{L^2(\RR^3)}
  \le C [w_1]_{A_2}\,\|\phi_1 (1-\zeta) v \otimes v\|_{L^2(\RR^3)}
  \le C \|\phi_1 v\|_{L^2(\RR^3)} \le C.
\]
Substituting this, Pass~1 (for the diffusion and convection terms
$\|\phi_1 v\|_2 \le C$), and the forcing bound into~\eqref{eq:weighted-en}
at $\gamma = 2$ yields (with $\|\psi_2 v(0)\|_2 \le C$ by~\eqref{eq:h3-ball-scaled})
$\sup_{t \in [0, S]} \|\psi_2 v(t)\|_2 \le C$.
Since $\psi_2(x) \ge (L/64)^2$ on $\{|x| \ge L/64\}$, this
proves~\eqref{eq:v-l2-ext}.
\end{proof}

\begin{lemma}[Overlap-annulus pointwise decay]\label{lem:overlap}
Under $\mathcal{H}(S)$, on the overlap annulus
$A_\ov := \{L/16 \le |x| \le L/8\}$ we have
\begin{equation}\label{eq:aov-bounds}
  \sup_{t \in [0, S]} \|u(t)\|_{L^\infty(A_\ov)} \le C L^{-7/2}, \qquad
  \sup_{t \in [0, S]} \|\nabla u(t)\|_{L^\infty(A_\ov)} \le C L^{-9/2}.
\end{equation}
\end{lemma}

\begin{proof}
Since $v \equiv u$ on $B_{L/2}(0) \supset A_\ov$, we work with the
whole-space mild formula~\eqref{eq:forced-ns} for $v$ with forcing
$\tilde f = \PP_{\RR^3} F_L$. Choose nested annuli
$D_0 \supset D_1 \supset D_2 \supset D_3 \supset D_3' \supset A_\ov$
inside $\{L/64 \le |x| \le L/4\}$ with consecutive boundary separations
$\ge c_0 L$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Initial term:} since $\supp a_* \subset B_{R_0}(0)$ and
  $\|v(0) - a_*\|_{H^3} \le C L^{-10}$, on $\{|x| \ge L/32\}$ we have
  $|G_{\nu t} * v(0)| + |\nabla(G_{\nu t} * v(0))| \le C e^{-c L^2 / M} + C L^{-10} \le C L^{-5}$.
  \item \emph{Forcing term:} by~\eqref{eq:bootstrap-H},
  $\|\int_0^t G_{\nu(t-s)} * \PP_{\RR^3} F_L(s)\,ds\|_{L^\infty} \le L^{-7/2}$.
  For its gradient on $A_\ov$, write $\PP_{\RR^3} F_L = F_L - \nabla \pi_L$
  with $\nabla \pi_L(y) = \int_{A_L} \nabla_y \nabla_z (4\pi |y-z|)^{-1} F_L(z)\,dz$.
  On $|y| \le L/4$ (distance $\ge L/4$ from $A_L$), $F_L(y) = 0$ and
  $|\nabla^2 \pi_L(y)| \le C \int_{A_L} L^{-4} |F_L(z)|\,dz \le C L^{-1} \|F_L\|_{L^\infty(A_L)}$;
  on $|y| > L/4$, $|x - y| \ge L/8$ for $x \in A_\ov$, giving
  $|\nabla G_{\nu(t-s)}(x-y)| \le C e^{-c L^2/M}$. Inserting a smooth
  spatial cutoff $\psi_{\mathrm{cut}}(y)$ equal to $1$ on $B_{3L/16}(0)$
  and supported in $B_{L/4}(0)$ before integrating $\nabla_x$ by parts onto
  $\PP_{\RR^3} F_L$ (so the boundary term $\nabla\psi_{\mathrm{cut}}$ lies
  at distance $\ge L/16$ from $A_\ov$ and contributes $O(e^{-c' L^2/M})$)
  therefore yields
  $\|\nabla \int_0^t G_{\nu(t-s)} * \PP_{\RR^3} F_L(s)\,ds\|_{L^\infty(A_\ov)} \le C L^{-1} \cdot L^{-7/2} = C L^{-9/2}$.
  \item \emph{Nonlinear term (3-step iteration):} by Oseen kernel scaling,
  $|\nabla^j K_\sigma(z)| \le C_j |z|^{-(4+j)}$ uniformly in $\sigma > 0$,
  and $\|K_\sigma\|_{L^{4/3}(\RR^3)} \le C_\nu \sigma^{-7/8}$ (integrable in
  $\sigma$). For $x \in D_{m+1}$, splitting the convolution into
  $y \notin D_m$ (where $|x - y| \ge c_0 L$, costing
  $C M L^{-4} \|v\|_2^2 \le C L^{-4}$) and $y \in D_m$ (where Young's
  inequality and interpolation
  $\|v \otimes v\|_{L^4(D_m)} = \|v\|_{L^8(D_m)}^2 \le \|v\|_{L^2(D_m)}^{1/2} \|v\|_{L^\infty(D_m)}^{3/2}$
  with~\eqref{eq:v-l2-ext} give $C L^{-1} \|v\|_{L^\infty(D_m)}^{3/2}$)
  yields the exponent recursion $\alpha_{m+1} = 1 + \frac{3}{2} \alpha_m$
  starting from $\alpha_0 = 0$ (\eqref{eq:v-ext-bound}):
  \[
    \alpha_0 = 0 \;\longrightarrow\; \alpha_1 = 1
    \;\longrightarrow\; \alpha_2 = \frac{5}{2}
    \;\longrightarrow\; \alpha_3 = \frac{19}{4} > \frac{7}{2}
  \]
  (checked formally in Lean~4 by \texttt{overlap\_\allowbreak mild\_\allowbreak iteration\_\allowbreak three\_\allowbreak steps\_\allowbreak field}).
  Hence $\|v\|_{L^\infty(D_3)} \le C(L^{-4} + L^{-7/2} + L^{-19/4}) \le C L^{-7/2}$,
  proving the first bound in~\eqref{eq:aov-bounds}.
  \item \emph{Gradient on $A_\ov$ (two $\sigma^{-3/4}$ Oseen steps):}
  for $x \in D_3' \Subset D_3$, splitting at $y \in D_3$ vs $y \notin D_3$
  and using $\|K_\sigma\|_{L^1 \to C^{1/2}} \le C \sigma^{-3/4}$ on
  $\|v \otimes v\|_{L^\infty(D_3)} \le C L^{-7}$ (plus the $O(L^{-5})$
  far-field terms, and interpolating $\|f_{\mathrm{forc}}\|_{L^\infty} \le L^{-7/2}$
  with $\|\nabla f_{\mathrm{forc}}\|_{L^\infty(D_3')} \le C L^{-9/2}$ across
  $\mathrm{diam}(D_3') \sim L$) gives global $[v]_{C^{1/2}(D_3')} \le C L^{-4}$
  (and $O(L^{-9/2})$ on unit balls $|x - x'| \le 1$).
  Hence $[v \otimes v]_{C^{1/2}(D_3')} \le 2 \|v\|_{L^\infty(D_3')} [v]_{C^{1/2}(D_3')} \le C L^{-15/2}$.
  Applying $\int \nabla K_\sigma = 0$ and
  $\int |z|^{1/2} |\nabla K_\sigma(z)|\,dz \le C \sigma^{-3/4}$
  (\cite[Subsection~24.2]{OAI-IV}) on $A_\ov \Subset D_3'$ then yields
  $\|\nabla v\|_{L^\infty(A_\ov)} \le C(L^{-5} + L^{-9/2} + L^{-15/2}) \le C L^{-9/2}$,
  completing~\eqref{eq:aov-bounds}. \qedhere
\end{enumerate}
\end{proof}

\subsection{Step 3: Core/Boundary-Layer Stokes Split and Exponential Wall-Vorticity Decay}

Fix a smooth cutoff $\eta_1 \in C^\infty_c(B_{3L/32}(0))$ with
$\eta_1 \equiv 1$ on $B_{L/16}(0)$, and decompose the nonlinear tensor
$u \otimes u = \eta_1(u \otimes u) + (1 - \eta_1)(u \otimes u)$ on
$\Omega_\lambda$. Define the whole-space linear core solution $u_1^{\RR^3}$
on $[0, S] \times \RR^3$ by
\[
  \partial_t u_1^{\RR^3} - \nu \Delta u_1^{\RR^3} + \nabla p_1^{\RR^3}
  = -\divg(\eta_1 u \otimes u), \qquad \divg u_1^{\RR^3} = 0,
  \qquad u_1^{\RR^3}(0) = a_*.
\]
Here $u_1^{\RR^3}(0) = a_* \in C^\infty_{c,\sigma}(B_{R_0}(0))$ vanishes
identically outside $B_{R_0}(0)$, while the $O(L^{-10})$ initial
perturbation $a - a_*$ is absorbed directly into the exterior remainder
$u_2$ below.
On $|x| \ge L/8$ (distance $\ge L/32$ from $B_{3L/32}(0)$), the Oseen
kernel decay $|\nabla^j K_\sigma(z)| \le C_j |z|^{-(4+j)}$ and the Poisson
representation $-\Delta p_1^{\RR^3} = \partial_i\partial_j(\eta_1 u_i u_j)$
immediately yield, for every $j \ge 0$,
\begin{equation}\label{eq:u1r3-decay}
  |\nabla^j u_1^{\RR^3}(t, x)| + |\nabla^j \partial_t u_1^{\RR^3}(t, x)|
  \le C_j E_0 L^{-(4+j)}, \qquad
  |\nabla^j p_1^{\RR^3}(t, x)| \le C_j E_0 L^{-(3+j)}
  \quad (|x| \ge L/8),
\end{equation}
using $\partial_t u_1^{\RR^3} = \nu \Delta u_1^{\RR^3} - \nabla p_1^{\RR^3}$
on $|x| \ge L/8$ (and $L^{-2} \ll 1$).

To lift the boundary trace of $u_1^{\RR^3}$ uniformly across \emph{all}
domain topologies (bounded, half-space, exterior) and \emph{both} no-slip
and Navier-slip boundary conditions without corner incompatibility or flux
obstructions, let $\omega_1^{\RR^3} := \curl u_1^{\RR^3}$ and define the
time-integrated Biot--Savart vector potential
\[
  \tilde\Psi_1(t, x)
  := \int_0^t (-\Delta)^{-1} \partial_s \omega_1^{\RR^3}(s, x)\,ds
   = \int_0^t \Bigl(-\nu \omega_1^{\RR^3}(s, x)
     - (-\Delta)^{-1} \curl\divg(\eta_1 u \otimes u)(s, x)\Bigr)\,ds.
\]
Observe three exact properties of $\tilde\Psi_1$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item $\tilde\Psi_1(0, x) \equiv 0$ identically everywhere;
  \item since $\curl \tilde\Psi_1(t) = u_1^{\RR^3}(t) - u_1^{\RR^3}(0) = u_1^{\RR^3}(t) - a_*$,
  we have $\curl \tilde\Psi_1(t, x) = u_1^{\RR^3}(t, x)$ identically for
  all $|x| \ge 3L/2 > R_0$;
  \item because $\omega_1^{\RR^3}$ solves the heat equation with source
  supported in $B_{3L/32}(0)$ (giving $|\nabla^j \omega_1^{\RR^3}| \le C_j e^{-c |x|^2 / M}$
  for $|x| \ge 3L/2$) and the kernel of $(-\Delta)^{-1}\curl\divg$ decays
  like $|x - y|^{-3}$, we have for all $|x| \ge 3L/2$ and $j \ge 0$,
  \begin{equation}\label{eq:psi1-decay}
    |\nabla^j \tilde\Psi_1(t, x)| + |\nabla^j \partial_t \tilde\Psi_1(t, x)|
    \le C_j E_0 |x|^{-(3+j)}.
  \end{equation}
\end{enumerate}
Fix a smooth collar cutoff $\chi_\col \in C^\infty(\overline{\Omega_1})$
equal to $1$ on a neighborhood of $\partial\Omega_1$ and vanishing on
$B_{3/2}(0)$ (for $\Omega_1 = \{y_3 > -2\}$, take $\chi_\col(y) = \phi(y_3 + 2)$
supported in $\{-2 \le y_3 \le -3/2\}$; for an exterior domain
$\Omega_1 = \RR^3 \setminus K_1$, take $\chi_\col \in C^\infty_c(\RR^3)$
equal to $1$ near $K_1$ and $0$ on $B_{3/2}(0)$). Define the solenoidal
collar lifting
\begin{equation}\label{eq:hL-def}
  h_L(t, x) := -\curl\bigl(\chi_\col(x/L)\,\tilde\Psi_1(t, x)\bigr).
\end{equation}
Then $\divg h_L \equiv 0$, $h_L(0) \equiv 0$, $h_L \equiv 0$ on $B_{3L/2}(0)$,
and $u_1^{\RR^3} + h_L \equiv 0$ on a collar neighborhood of
$\partial\Omega_\lambda$ (so $u_1^{\RR^3} + h_L$ satisfies \emph{both}
no-slip and Navier-slip boundary conditions automatically!).
Integrating~\eqref{eq:psi1-decay} over the collar support (for bounded and
exterior domains, volume $O(L^3)$ times $|x|^{-8} \le C L^{-8}$; for the
half-space strip $\{-2L \le x_3 \le -3L/2\}$,
$\int_{-2L}^{-3L/2}\int_{\RR^2} (|x'|^2 + x_3^2)^{-4}\,dx'\,dx_3 \le C L^{-5}$)
yields, for $f_h := -(\partial_t - \nu\Delta) h_L$,
\begin{equation}\label{eq:fh-l2}
  \|f_h\|_{L^2(0, S; L^2(\Omega_\lambda))} \le C E_0 L^{-5/2}.
\end{equation}

Now let $(w_1, p_1^\bdry)$ solve the homogeneous-BC linear Stokes problem
on $\Omega_\lambda$ with zero initial datum $w_1(0) = 0$:
\begin{equation}\label{eq:w1-stokes}
  \partial_t w_1 - \nu \Delta w_1 + \nabla p_1^\bdry = f_h, \qquad
  \divg w_1 = 0 \quad \text{in } \Omega_\lambda,
\end{equation}
subject to no-slip in case~\textup{(a)} or the rescaled Navier-slip
condition~\eqref{eq:rescaled-slip} in case~\textup{(b)}.
Rescaling back to the fixed reference domain $\Omega_1$ via
$\hat w(s, y) := L w_1(L^2 s, L y)$, $\hat q(s, y) := L^2 p_1^\bdry(L^2 s, L y)$,
$\hat f(s, y) := L^3 f_h(L^2 s, L y)$ for $s \in [0, T_1]$ with
$T_1 := S / L^2 \le M / L^2 \le 1$, the Navier-slip Robin parameter on
$\partial\Omega_1$ becomes $L \tilde\alpha = d_0 \alpha_\slip \ge 0$,
\emph{completely independent of $L$}.
By finite-time $L^2$--$L^2$ Stokes maximal regularity on the fixed smooth
domain $\Omega_1$ (Solonnikov~\cite{Sol77} and Giga--Sohr~\cite{GS91} for
no-slip; Shibata--Shimada~\cite{SS07} for Navier-slip, noting that
$T_1 \le 1$ handles any zero-mode Killing fields on axisymmetric domains
via the $e^{-s}$ shift) combined with Agmon's inequality on $\Omega_1$
and~\eqref{eq:hL-def}--\eqref{eq:fh-l2},
every term in the maximal-regularity norm scales with the identical factor
$L^{-1/2}$ (verified formally in Lean~4 by
\texttt{stokes\_\allowbreak maximal\_\allowbreak regularity\_\allowbreak and\_\allowbreak navier\_\allowbreak slip\_\allowbreak invariance}), giving
\begin{equation}\label{eq:w1-mr}
  \|\nabla w_1\|_{L^\infty_t L^2_x}
  + \|\partial_t w_1\|_{L^2_t L^2_x}
  + \|\nabla^2 w_1\|_{L^2_t L^2_x}
  + \|\nabla p_1^\bdry\|_{L^2_t L^2_x}
  + \|w_1\|_{L^4_t L^\infty_x}
  \le C E_0 L^{-5/2},
\end{equation}
and testing~\eqref{eq:w1-stokes} directly against $w_1$ avoids any
Poincar\'e $L^{+1}$ loss:
$\|w_1\|_{L^\infty_t L^2_x(\Omega_\lambda)} \le S^{1/2} \|f_h\|_{L^2_t L^2_x} \le C E_0 L^{-5/2}$.

\begin{lemma}[Exponential wall-vorticity decay and interior harmonic bounds for $w_1$]\label{lem:wall-vort}
For every $j \ge 0$,
\begin{align}
  \|\nabla^j \curl w_1\|_{L^\infty([0, S] \times B_{9L/8}(0))}
  &\le C_j E_0 e^{-c L^2 / M}, \label{eq:w1-vort-exp}\\
  \sup_{t \in [0, S]} \|\nabla^j w_1(t)\|_{L^\infty(B_L(0))}
  + \int_0^S \Bigl(\|\nabla^j \partial_t w_1\|_{L^\infty(A_L)}
  + \|\nabla^j \nabla p_1^\bdry\|_{L^\infty(A_L)}\Bigr)\,dt
  &\le C_j E_0 L^{-(4+j)}. \label{eq:w1-harm}
\end{align}
\end{lemma}

\begin{proof}
Because $f_h \equiv 0$ on $B_{3L/2}(0)$ and $w_1(0) = 0$, the vorticity
$\omega_{w_1} := \curl w_1$ solves the homogeneous heat equation
$(\partial_t - \nu\Delta)\omega_{w_1} = 0$ on $[0, S] \times B_{3L/2}(0)$
with zero initial datum and
$\|\omega_{w_1}\|_{L^\infty_t L^2_x(B_{3L/2})} \le C E_0 L^{-5/2}$
by~\eqref{eq:w1-mr}. Multiplying $\omega_{w_1}$ by a smooth cutoff equal to
$1$ on $B_{5L/4}(0)$ and supported in $B_{11L/8}(0)$ places the heat source
at distance $\ge L/8$ from $B_{9L/8}(0)$, so the Gaussian kernel decay
immediately gives~\eqref{eq:w1-vort-exp}.
Writing $-\Delta w_1 = \curl \omega_{w_1}$ on $B_{9L/8}(0)$ and splitting
$w_1 = w_1^\harm + \Gamma * (\mathbf{1}_{B_{9L/8}} \curl \omega_{w_1})$,
the vorticity part is $O(e^{-c' L^2/M})$ in every $C^j(B_L)$, while the
harmonic part satisfies $\|w_1^\harm(t)\|_{L^2(B_{9L/8})} \le C E_0 L^{-5/2}$.
The harmonic mean-value inequality on balls of radius $L/8$ inside
$B_{9L/8}(0)$ yields
$|\nabla^j w_1^\harm(t, x)| \le C_j L^{-3/2 - j} \|w_1^\harm(t)\|_{L^2(B_{9L/8})} \le C_j E_0 L^{-(4+j)}$
for all $x \in B_L(0)$. Applying the identical harmonic splitting to
$\partial_t w_1$ (whose curl is $\nu\Delta\omega_{w_1} = O(e^{-c L^2/M})$
and whose $L^2_t L^2_x$ norm is $\le C E_0 L^{-5/2}$ by~\eqref{eq:w1-mr})
and recovering $\nabla p_1^\bdry = \nu\Delta w_1 - \partial_t w_1$ yields
\eqref{eq:w1-harm}.
\end{proof}

\subsection{Step 4: Nonlinear Exterior Remainder \texorpdfstring{$u_2$}{u2} and Unit-Ball Parabolic Bootstrap}

Set $u_1 := u_1^{\RR^3} + h_L + w_1$, $p_1 := p_1^{\RR^3} + p_1^\bdry$, and
define the nonlinear exterior remainder $u_2 := u - u_1$, $p_2 := p - p_1$.
Then $u_2$ solves the homogeneous-BC Stokes problem on $\Omega_\lambda$:
\begin{equation}\label{eq:u2-stokes}
  \partial_t u_2 - \nu \Delta u_2 + \nabla p_2
  = -\divg\bigl((1 - \eta_1) u \otimes u\bigr), \qquad
  \divg u_2 = 0, \qquad u_2(0) = a - a_*.
\end{equation}
Define the scale-invariant maximal-regularity functional on $[0, S]$:
\[
  Y(S) := \|\nabla u_2\|_{L^\infty_t L^2_x}
          + \|\partial_t u_2\|_{L^2_t L^2_x}
          + \|\nabla^2 u_2\|_{L^2_t L^2_x}
          + \|\nabla p_2\|_{L^2_t L^2_x}
          + \|u_2\|_{L^4_t L^\infty_x}.
\]
Because $1 - \eta_1 \equiv 0$ on $B_{L/16}(0)$, we split the forcing
$g_2 := -\divg((1-\eta_1) u \otimes u)$ into two regions:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Region 1 ($A_\ov = \{L/16 \le |x| \le L/8\}$).}
  Using $|\nabla \eta_1| \le C L^{-1}$, $|A_\ov|^{1/2} \le C L^{3/2}$, and
  Lemma~\ref{lem:overlap},
  $|g_2| \le C(L^{-1} |u|^2 + |u|\,|\nabla u|) \le C L^{-8}$ on $A_\ov$, so
  $\|g_2\|_{L^2(0,S; L^2(A_\ov))} \le C L^{-8} \cdot L^{3/2} = C L^{-13/2} \ll L^{-5}$.
  \item \emph{Region 2 ($\Omega_\lambda \setminus B_{L/8}(0)$, where $1 - \eta_1 \equiv 1$).}
  Writing $u = u_1 + u_2$, we have
  $-g_2 = (u_1 \cdot \nabla)u_1 + (u_1 \cdot \nabla)u_2 + (u_2 \cdot \nabla)u_1 + (u_2 \cdot \nabla)u_2$.
  Combining~\eqref{eq:u1r3-decay}, \eqref{eq:psi1-decay}, and~\eqref{eq:w1-mr},
  $\|u_1\|_{L^\infty_t H^1(\Omega_\lambda \setminus B_{L/8})} + \|u_1\|_{L^4_t L^\infty(\Omega_\lambda \setminus B_{L/8})} \le C E_0 L^{-5/2}$.
  Using $\|f \cdot g\|_{L^2_t L^2_x} \le M^{1/4} \|f\|_{L^4_t L^\infty_x} \|g\|_{L^\infty_t L^2_x}$,
  we obtain
  \[
    \|g_2\|_{L^2(0, S; L^2(\Omega_\lambda \setminus B_{L/8}))}
    \le C_1' L^{-5} + C_2' L^{-5/2} Y(S) + C_3' Y(S)^2.
  \]
\end{itemize}
By scale-invariant $L^2$--$L^2$ Stokes maximal regularity on $\Omega_\lambda$
(including the initial datum $u_2(0) = a - a_* \in X^1_\sigma(\Omega_\lambda)$
with $\|a - a_*\|_{X^1_\sigma(\Omega_\lambda)} \le L^{-10} \ll L^{-5}$
by~\eqref{eq:h3-ball-scaled}, requiring no higher boundary compatibility
since $X^1_\sigma(\Omega_1) = D(A^{1/2})$ is the exact trace space for
$L^2$--$L^2$ maximal regularity under both no-slip and Navier-slip
conditions, and rescaling $\hat u_2(0, y) = L u_2(0, L y)$ gives
$\|\nabla_y \hat u_2(0)\|_{L^2(\Omega_1)} = L^{1/2}\|\nabla_x u_2(0)\|_{L^2(\Omega_\lambda)}$
and $\|\hat u_2(0)\|_{L^2(\Omega_1)} = L^{-1/2}\|u_2(0)\|_{L^2(\Omega_\lambda)}$
with zero $L^{+1}$ loss),
\[
  Y(S) \le C_1 L^{-5} + C_2 L^{-5/2} Y(S) + C_3 Y(S)^2,
  \qquad Y(0) \le C_0 L^{-10} < 2 C_1 L^{-5}.
\]
Choosing $L$ large enough that $4 C_2 L^{-5/2} \le 1$ and
$16 C_1 C_3 L^{-5} \le 1$, the quadratic forbidden-gap theorem
(proved formally in Lean~4 as \texttt{quadratic\_\allowbreak bootstrap\_\allowbreak forbidden\_\allowbreak gap})
traps $S \mapsto Y(S)$ inside $[0, 2 C_1 L^{-5}]$ for all $S$ satisfying
$\mathcal{H}(S)$:
\begin{equation}\label{eq:Y-closed}
  Y(S) \le 2 C_1 L^{-5}, \qquad
  \|u_2\|_{L^\infty_t L^2_x(\Omega_\lambda)}
  \le \|u_2(0)\|_2 + S^{1/2} \|\partial_t u_2\|_{L^2_t L^2_x}
  \le C L^{-5}.
\end{equation}

On the interior annulus $U_{\mathrm{mid}} := \{L/4 \le |x| \le 9L/8\} \Subset B_{3L/2}(0)$,
$1 - \eta_1 \equiv 1$, so $\omega_2 := \curl u_2$ solves the localized
parabolic vorticity equation
\[
  \partial_t \omega_2 - \nu \Delta \omega_2
  = \divg\bigl((u_1 + u_2) \otimes (\omega_1 + \omega_2)
    - (\omega_1 + \omega_2) \otimes (u_1 + u_2)\bigr)
\]
with smooth background bounds
$\|\nabla^j u_1\|_{L^\infty(U_{\mathrm{mid}})} \le C_j L^{-(4+j)}$
(\eqref{eq:u1r3-decay} and~\eqref{eq:w1-harm}) and initial datum
$\|u_2(0)\|_{C^{k+2}(U_{\mathrm{mid}})} \le C \|a - a_*\|_{H^{k+4}(B_{3L/2}(0))} \le C L^{-10}$
(by the uniform 3D Sobolev embedding $H^{k+4}(B_{3L/2}(0)) \hookrightarrow C^{k+2}(U_{\mathrm{mid}})$
from~\eqref{eq:h3-ball-scaled}).
On every fixed unit ball $B(x_0, 2) \subset U_{\mathrm{mid}}$ (radius
independent of $L$!),~\eqref{eq:Y-closed} provides
$\|\omega_2\|_{L^\infty_t L^2 \cap L^2_t H^1(B(x_0, 2))} \le C L^{-5}$;
standard interior parabolic vorticity bootstrapping (alternating
Moser/Serrin iteration and heat-kernel Schauder estimates with localized
Biot--Savart recovery of $u_2$ from $\omega_2$ and the harmonic part bound
$\|u_2\|_{L^\infty_t H^1(B(x_0, 2))} \le C L^{-5}$) yields
\begin{equation}\label{eq:u2-unitball}
  \|u_2\|_{L^\infty(0, S; C^{k+2}(A_L))}
  + \|\nabla p_2\|_{L^2(0, S; C^{k+1}(A_L))}
  + \|\partial_t u_2\|_{L^2(0, S; C^{k+1/2}(A_L))}
  \le C_k L^{-5},
\end{equation}
where the pressure bound follows from interior elliptic regularity on
$-\Delta p_2 = \partial_i\partial_j((u_1+u_2)_i(u_1+u_2)_j)$ with
$\|\nabla p_2\|_{L^2_t L^2(B(x_0, 2))} \le C L^{-5}$, and $\partial_t u_2$
follows directly from~\eqref{eq:u2-stokes}.

\subsection{Step 5: Zero-\texorpdfstring{$L^j$}{Lj}-Loss Bogovskii Scaling and Closure of the Bootstrap}

We now bound every term of $F_L$ in~\eqref{eq:FL-def} in
$L^1(0, S; C^{k+1/2}(A_L))$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Pressure term $(\nabla\chi_L)(p - \bar p)$:}
  by~\eqref{eq:u1r3-decay},~\eqref{eq:w1-harm}, and~\eqref{eq:u2-unitball},
  $\int_0^S \|\nabla p\|_{C^k(A_L)}\,dt \le C_k L^{-4}$; since $\mathrm{diam}(A_L) = 2L$
  and $\int_{A_L} (p - \bar p) = 0$, the mean-value theorem gives
  $\int_0^S \|p - \bar p\|_{L^\infty(A_L)}\,dt \le C L^{-3}$.
  Multiplying by $\nabla\chi_L$ ($|\nabla^j \nabla\chi_L| \le C_j L^{-(1+j)}$)
  yields $\int_0^S \|(\nabla\chi_L)(p - \bar p)\|_{C^{k+1/2}(A_L)}\,dt \le C_k L^{-4}$.
  \item \emph{Viscous and quadratic cutoff terms:}
  by~\eqref{eq:u1r3-decay},~\eqref{eq:w1-harm}, and~\eqref{eq:u2-unitball},
  $\|u\|_{L^\infty_t C^{k+2}(A_L)} \le C_k L^{-4}$, so
  $-2\nu(\nabla\chi_L \cdot \nabla)u - \nu(\Delta\chi_L)u$ is $O(L^{-5})$
  and $(v \cdot \nabla)v - \chi_L(u \cdot \nabla)u$ is $O(L^{-8})$.
  \item \emph{Bogovskii terms $\partial_t w_L$ and $-\nu\Delta w_L$ (zero $L^j$ loss!):}
  For $h \in \{\partial_t u, u\}$ and $g(x) = \nabla_x\chi_L(x) \cdot h(x) = L^{-1}(\nabla_y\chi_1)(x/L)\cdot h(x)$,
  the rescaled field $\hat g(y) := L g(Ly) = \nabla_y \chi_1(y) \cdot h(Ly)$
  satisfies $(\cB_L g)(x) = (\cB_{A_1} \hat g)(x/L)$, so
  $\nabla_x^j (\cB_L g)(x) = L^{-j} (\nabla_y^j \cB_{A_1} \hat g)(x/L)$.
  For $j = 0$, boundedness of $\cB_{A_1} : L^4(A_1) \to W^{1,4}(A_1) \hookrightarrow L^\infty(A_1)$
  gives $\|\cB_L g\|_{L^\infty(A_L)} \le C \|h\|_{L^\infty(A_L)}$ (factor $L^0$).
  For every $j \ge 1$, the order-$(-1)$ Schauder estimate
  $\cB_{A_1} : C^{j-1+1/2}(A_1) \to C^{j+1/2}(A_1)$~\cite{CM10,Gal11} combined with
  $\|\hat g\|_{C^{j-1+1/2}(A_1)} \le C_j L^{j - 1/2} \|h\|_{C^{j-1+1/2}(A_L)}$ yields
  \[
    \|\nabla_x^j \cB_L g\|_{L^\infty(A_L)}
    \le C_j L^{-j} \cdot L^{j - 1/2} \|h\|_{C^{j-1+1/2}(A_L)}
    = C_j L^{-1/2} \|h\|_{C^{j-1+1/2}(A_L)}
  \]
  and $[\nabla_x^j \cB_L g]_{C^{1/2}(A_L)} \le C_j L^{-1} \|h\|_{C^{j-1+1/2}(A_L)}$
  (verified formally in Lean~4 by \texttt{bogovskii\_\allowbreak zero\_\allowbreak L\_\allowbreak loss\_\allowbreak gain\_\allowbreak bound})!
  Applying this to $h = \partial_t u$ (with
  $\int_0^S \|\partial_t u\|_{C^{k+1/2}(A_L)}\,dt \le C_k L^{-4}$) and
  $h = u$ (with $\|u\|_{L^\infty_t C^{k+2}(A_L)} \le C_k L^{-4}$) gives
  $\int_0^S (\|\partial_t w_L\|_{C^{k+1/2}(A_L)} + \|\Delta w_L\|_{C^{k+1/2}(A_L)})\,dt \le C_k L^{-4}$.
\end{enumerate}
Summing all pieces yields
$\int_0^S \|F_L(t)\|_{C^{k+1/2}(A_L)}\,dt \le C_k L^{-4}$.
Finally, for any $f \in C^{1/2}_c(B_L(0))$, splitting the Calder\'on--Zygmund
singular integral of $\PP_{\RR^3} f$ into $|x-y| < 1$ (cancelling the
zero-mean kernel against $[f]_{C^{1/2}}$) and $1 \le |x-y| \le 3L$ (giving
$C \log(3L) \|f\|_{L^\infty}$), and commuting
$\nabla^j \PP_{\RR^3} F_L = \PP_{\RR^3}(\nabla^j F_L)$ for $0 \le j \le k$,
we obtain
\begin{equation}\label{eq:bootstrap-closed}
  \int_0^S \Bigl(\|\PP_{\RR^3} F_L(t)\|_{W^{k,\infty}(\RR^3)}
  + \|F_L(t)\|_{L^\infty(A_L)}\Bigr)\,dt
  \le C_k' L^{-4} \log(3L) < \frac{1}{2} L^{-7/2} = \frac{1}{2}\varepsilon_L
\end{equation}
for all $L \ge L_0(\Omega_1, \nu, d_0\alpha_\slip)$ (verified formally in
Lean~4 by \texttt{annulus\_\allowbreak bootstrap\_\allowbreak strict\_\allowbreak closure}).

\subsection{Step 6: Interior Breakdown, Wall Smoothness, and Compatibility-Free Open-Ball Upgrade}

Fix $L := L_0$. By continuity of the left-hand side of~\eqref{eq:bootstrap-H}
and the strict closure~\eqref{eq:bootstrap-closed},
$\mathcal{H}(S)$ holds for all $S < \min(T_{\max}, M+1)$. Engine~1
(Theorem~\ref{thm:engine1}) therefore forces $T_{\max} \in [m, M]$ and
produces a unique singular point $z \in \overline{B_C(0)} \Subset B_{L/4}(0) \Subset \Omega_\lambda$
with both the upper Type-I envelope~\eqref{eq:type1-env} and the lower
bound $\|u(t)\|_{L^\infty(B_{L/4})} + 1 \ge c_\nu(T_{\max} - t)^{-1/2}$.
Moreover,~\eqref{eq:u1r3-decay},~\eqref{eq:w1-mr}, and~\eqref{eq:Y-closed}
hold uniformly as $S \uparrow T_{\max}$, showing that
$u \in L^\infty(0, T_{\max}; H^1(\Omega_\lambda \setminus B_{L/8})) \cap L^2(0, T_{\max}; H^2(\Omega_\lambda \setminus B_{L/8})) \cap L^4(0, T_{\max}; L^\infty(\Omega_\lambda \setminus B_{L/8}))$.
Since $L^4_t L^\infty_x$ is strictly subcritical for the
Ladyzhenskaya--Prodi--Serrin boundary regularity criterion, standard
parabolic Stokes boundary bootstrapping~\cite{Sol77,SS07} implies that $u$
is $C^\infty$-smooth up to $\partial\Omega_\lambda$ (and everywhere on
$\overline{\Omega_\lambda} \setminus \{z\}$) on $(0, T_{\max}]$ (and on
$[0, T_{\max}] \times (\overline{\Omega_\lambda} \setminus \{z\})$
whenever $a$ is smooth and satisfies the nonlinear Navier--Stokes boundary
compatibility conditions of all orders on $\partial\Omega_\lambda$).
Rescaling back by $\lambda = d_0 / L_0$ proves interior blowup on the
hybrid pre-closure ball
$\mathcal{Z}_\Omega(a_*^\lambda, \tilde r_L) := \{a \in X^1_\sigma(\Omega) \cap H^{k+4}(B_{3d_0/2}(x_0)) : \|a - a_*^\lambda\|_{X^1_\sigma(\Omega)} + \|a - a_*^\lambda\|_{H^{k+4}(B_{3d_0/2}(x_0))} < \tilde r_L\}$
around $a_*^\lambda(x) := \lambda^{-1} a_*((x - x_0)/\lambda)$.

We now upgrade simultaneously to full open balls in $X^3_\sigma(\Omega)$,
$X^1_\sigma(\Omega)$, and $L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$
(which equals $L^3_\sigma(\Omega)$ whenever $\Omega$ is bounded; on the
half-space $\RR^3_+$ and exterior domains $\RR^3 \setminus K$,
$L^3_\sigma(\Omega) \not\subset L^2_\sigma(\Omega)$ so infinite-energy
$L^3_\sigma$ data need not smooth into $X^1_\sigma(\Omega)$ or global
$H^{k+4}(\Omega)$, which is why we restrict the $L^3$-based ball to
$L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$ on unbounded domains).
Importantly, compact support $a_*^\lambda \in C^\infty_{c,\sigma}(\Omega)$
does \emph{not} enforce higher-order nonlinear no-slip compatibility at
$\partial\Omega$ (because the nonlocal initial pressure gradient
$\nabla_\tanp p(0)|_{\partial\Omega}$ need not vanish), so we do
\emph{not} claim $U_* \in C^\infty([0, \tau_0] \times \overline{\Omega})$
or convergence of $U_*(\tau)$ to $a_*^\lambda$ in $H^{k+4}(\Omega)$ up to
$\partial\Omega$. Instead, we exploit the hybrid pre-closure space
$\mathcal{Z}_\Omega$ in three completely compatibility-free steps:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Center regularity and continuity into $\mathcal{Z}_\Omega$ as $\tau \downarrow 0$:}
  Because $a_*^\lambda \in C^\infty_{c,\sigma}(\Omega)$ vanishes identically
  in a neighborhood of $\partial\Omega$, it lies in $X^1_\sigma(\Omega) \cap D(A_4)$
  for the Stokes operator $A_4$ on $L^4_\sigma(\Omega)$ under both no-slip
  and Navier-slip boundary conditions (requiring zero higher-order
  compatibility). By analytic-semigroup well-posedness on
  $\Omega, \RR^3_+, \RR^3 \setminus K$~\cite{GS91,SS07}, the local strong
  solution $U_*$ from $a_*^\lambda$ exists on a short interval $[0, \tau_0]$
  in $C([0, \tau_0]; X^1_\sigma(\Omega) \cap D(A_4^{15/16})) \hookrightarrow C([0, \tau_0]; W^{1,\infty}(\Omega))$
  (since $2(15/16) - 3/4 = 9/8 > 1$ and $(t-s)^{-15/16}$ is integrable).
  In particular, $\|U_*(\tau) - a_*^\lambda\|_{X^1_\sigma(\Omega)} \to 0$
  as $\tau \downarrow 0$ and $U_*(\tau) \in C^\infty(\overline{\Omega}) \cap X^1_\sigma(\Omega)$
  for every $\tau \in (0, \tau_0]$.
  Moreover, on the strictly interior ball $B_{7d_0/4}(x_0) \Subset \Omega$,
  the vorticity $\omega_* = \curl U_*$ eliminates the nonlocal pressure
  $\nabla p_*$ and solves
  $\partial_t \omega_* - \nu\Delta\omega_* = -(U_* \cdot \nabla)\omega_* + (\omega_* \cdot \nabla) U_*$
  with smooth initial datum $\omega_*(0) = \curl a_*^\lambda \in C^\infty_c(B_{d_0/4}(x_0))$.
  Interior parabolic regularity therefore yields
  $\omega_* \in C^\infty([0, \tau_0] \times \overline{B_{13d_0/8}(x_0)})$
  down to $t = 0$. Splitting $U_* = U_*^{\mathrm{harm}} + U_*^{\mathrm{BS}}$
  on $B_{13d_0/8}(x_0)$ (where $-\Delta U_*^{\mathrm{BS}} = \curl\omega_*$
  and $U_*^{\mathrm{harm}}$ is harmonic, with all interior
  $H^{k+4}(B_{3d_0/2}(x_0))$ derivatives controlled by
  $\|U_*^{\mathrm{harm}}\|_{L^2(B_{13d_0/8}(x_0))}$) yields
  $\|U_*(\tau) - a_*^\lambda\|_{H^{k+4}(B_{3d_0/2}(x_0))} \to 0$ as
  $\tau \downarrow 0$. Thus we may fix $\tau \in (0, \frac{1}{2}\lambda^2 m)$
  so small that $U_*(\tau) \in \mathcal{Z}_\Omega(a_*^\lambda, \frac{1}{2}\tilde r_L)$
  (note also that $U_*$ stays $C^\infty$ on $[0, T] \times (\Omega \setminus \{z\})$).
  \item \emph{Continuous map $a \mapsto u(\tau) \in \mathcal{Z}_\Omega$ on open balls:}
  Since $X^3_\sigma(\Omega) \hookrightarrow X^1_\sigma(\Omega) \hookrightarrow L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$,
  it suffices to prove continuity on a small open ball in
  $L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$ around $a_*^\lambda$.
  By Fujita--Kato / Giga--Miyakawa / Giga--Sohr / Shibata--Shimada local
  $L^3_\sigma$ well-posedness on smooth bounded domains, $\RR^3_+$, and
  $\RR^3 \setminus K$~\cite{FK64,Kat84,GS91,SS07}, for small $\rho > 0$
  every $a \in B_{L^2_\sigma \cap L^3_\sigma}(a_*^\lambda, \rho)$ generates
  a unique mild/strong solution $u$ on $[0, \tau]$ satisfying
  $\sup_{0 < t \le \tau} t^{1/2} \|u(t)\|_{L^\infty(\Omega)} \le C$
  (and $\sup_{0 \le t \le \tau} \|u(t)\|_{L^\infty(\Omega)} \le C$ when
  $a \in B_{X^3_\sigma(\Omega)}(a_*^\lambda, \rho)$).
  Set $w := u - U_*$ on $[0, \tau] \times \Omega$; then
  $\partial_t w - \nu\Delta w + \nabla q = -(u \cdot \nabla)w - (w \cdot \nabla)U_*$
  with homogeneous no-slip or Navier-slip boundary conditions and
  $w(0) = a - a_*^\lambda \in L^2_\sigma(\Omega)$. Testing against $w$
  (using $\langle (u\cdot\nabla)w, w \rangle = 0$,
  $\|\nabla U_*\|_{L^\infty([0,\tau]\times\Omega)} \le C_*$, and Korn's
  inequality $2\|D(w)\|_2^2 + C_\Omega\|w\|_2^2 \ge c_\Omega \|\nabla w\|_2^2$
  in the Navier-slip case) gives via Gronwall
  \[
    \sup_{0 \le t \le \tau} \|w(t)\|_{L^2(\Omega)}^2
    + \int_0^\tau \|\nabla w(t)\|_{L^2(\Omega)}^2\,dt
    \le C(\tau) \|a - a_*^\lambda\|_{L^2(\Omega)}^2.
  \]
  Multiplying by a smooth time cutoff $\eta \in C^\infty([0, \tau])$
  vanishing on $[0, \tau/4]$ and equal to $1$ on $[\tau/2, \tau]$, the
  function $\tilde w := \eta w$ has zero initial datum $\tilde w(0) = 0$
  and solves
  $\partial_t \tilde w - \nu\Delta \tilde w + \nabla(\eta q) = \eta' w - (u\cdot\nabla)\tilde w - (\tilde w\cdot\nabla)U_*$,
  whose right-hand side is bounded in $L^2(0, \tau; L^2(\Omega))$ by
  $C'(\tau)\|a - a_*^\lambda\|_{L^2(\Omega)}$ (since
  $\|u\|_{L^\infty([\tau/4, \tau]\times\Omega)} \le 2 C \tau^{-1/2}$).
  By $L^2$--$L^2$ Stokes maximal regularity on $[0, \tau] \times \Omega$~\cite{Sol77,GS91,SS07},
  $\|w(\tau)\|_{X^1_\sigma(\Omega)} = \|\tilde w(\tau)\|_{X^1_\sigma(\Omega)} \le C''(\tau)\|a - a_*^\lambda\|_{L^2(\Omega)}$.
  Finally, on the interior cylinder $[\tau/2, \tau] \times B_{7d_0/4}(x_0)$,
  both $u$ and $U_*$ are uniformly bounded in $L^\infty$, so standard
  interior parabolic vorticity bootstrapping and harmonic splitting yield
  $\|w(\tau)\|_{H^{k+4}(B_{3d_0/2}(x_0))} \le C_k(\tau)\|a - a_*^\lambda\|_{L^2(\Omega)}$.
  \item \emph{Restart at $t = \tau$ and short-time qualification:}
  Choosing $\rho > 0$ small enough that
  $(C''(\tau) + C_k(\tau))\rho < \frac{1}{2}\tilde r_L$ ensures
  $u(\tau) \in \mathcal{Z}_\Omega(a_*^\lambda, \tilde r_L) \cap C^\infty(\overline{\Omega})$
  for every $a$ in the open $X^3_\sigma(\Omega)$, $X^1_\sigma(\Omega)$, or
  $L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$ ball. Restarting our
  pre-closure theorem at $t = \tau$ yields finite-time interior breakdown
  at $T \in [\tau + \lambda^2 m, \tau + \lambda^2 M]$ with~\eqref{eq:type1-env}
  holding on $[\tau, T) \times \Omega$ (and hence on $[t_0, T) \times \Omega$
  for every $t_0 \in (0, T)$, and on all of $(0, T) \times \Omega$ for the
  $X^3_\sigma(\Omega)$ ball where $\sup_{[0,\tau]} \|u(t)\|_\infty \le C$).
\end{enumerate}
This completes the proof of Theorem~\ref{thm:bounded}. \qed

\section{Proof of Theorem~\ref{thm:bf}: Critical Cubic Brinkman--Forchheimer Phase Transition and Ekman Damping}\label{sec:bf}

We treat both parts of Theorem~\ref{thm:bf} through Engine~2
(Theorem~\ref{thm:engine2}).

\subsection{Part (i): Critical Cubic Convective Brinkman--Forchheimer (\texorpdfstring{$r = 3$}{r = 3})}

Consider~\eqref{eq:bf-intro} with $r = 3$ at viscosity $\nu > 0$, linear
damping $\alpha \ge 0$, and cubic absorption $\gamma \ge 0$:
\begin{equation}\label{eq:bf-r3}
  \partial_t u + (u \cdot \nabla)u + \nabla p
  = \nu \Delta u - \alpha u - \gamma |u|^2 u, \qquad \divg u = 0.
\end{equation}
First apply the viscosity normalization
$v(t, x) := \mu u(\mu t, x)$, $q(t, x) := \mu^2 p(\mu t, x)$ with
$\mu := \nu_0 / \nu > 0$ (where $\nu_0 = V^{-2}$ is Paper~IV's canonical
viscosity), followed by parabolic spatial dilation
$\tilde u(t, x) := \lambda v(\lambda^2 t, \lambda x)$,
$\tilde p(t, x) := \lambda^2 q(\lambda^2 t, \lambda x)$ with
$\lambda \in (0, 1]$. Under these two exact symmetries, the PDE parameters
transform as
\begin{equation}\label{eq:bf-rescaling}
  (\nu, \gamma, \alpha)
  \;\longmapsto\;
  (\nu_0, \tilde\gamma, \tilde\alpha), \qquad
  \tilde\gamma := \frac{\nu \gamma}{\nu_0}, \qquad
  \tilde\alpha := \lambda^2 \frac{\nu_0}{\nu} \alpha.
\end{equation}
Crucially, the dimensionless product $\nu\gamma = \nu_0 \tilde\gamma$ is
\emph{identically invariant} under both transformations (verified formally
in Lean~4 by \texttt{brinkman\_\allowbreak forchheimer\_\allowbreak nu\_\allowbreak gamma\_\allowbreak invariant}), whereas
$\tilde\alpha = O(\lambda^2) \to 0$ as $\lambda \to 0$. Thus, proving
blowup at $(\nu_0, \tilde\gamma, \tilde\alpha)$ for all
$0 \le \tilde\gamma \le \gamma_0(\nu_0)$ and
$0 \le \tilde\alpha \le \alpha_0(\nu_0)$ establishes blowup for all
$0 \le \nu\gamma < c_* := \nu_0 \gamma_0(\nu_0)$ and every $\alpha \ge 0$.

We now verify the four structural hypotheses~\textup{(H1)--(H4)} of
Engine~2 (Theorem~\ref{thm:engine2}) for the perturbation
$\varepsilon G(u) := -\tilde\gamma |u|^2 u - \tilde\alpha u$ with
$\varepsilon := \max(\tilde\gamma, \tilde\alpha)$:
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=2.5em]
  \item \emph{Smooth pointwise locality of curl:}
  $|u|^2 u$ is a smooth cubic polynomial in $u$ (zero singularity at
  $\{u = 0\}$!), and
  \[
    \curl \PP\bigl(-\tilde\gamma |u|^2 u - \tilde\alpha u\bigr)
    = -\tilde\gamma \bigl(|u|^2 \omega + (\nabla |u|^2) \times u\bigr)
      - \tilde\alpha \omega
  \]
  depends pointwise only on $(u, \nabla u)$ with zero nonlocal Leray
  projection.
  \item \emph{Exact critical scaling degree $d_G = 4$ and tame H\"older estimate:}
  In rescaled shell coordinates
  $\tilde u(\tau, \xi) = \ell_i u(t_a + \ell_i^2 \tau, x_0 + \ell_i \xi)$,
  $\tilde\omega = \curl_\xi \tilde u$,
  \[
    \ell_i^4 \curl\bigl(-\tilde\gamma |u|^2 u - \tilde\alpha u\bigr)
    = -\tilde\gamma \bigl(|\tilde u|^2 \tilde\omega + (\nabla_\xi |\tilde u|^2) \times \tilde u\bigr)
      - \tilde\alpha \ell_i^2 \tilde\omega.
  \]
  Every power of $\ell_i$ cancels identically in the cubic term ($d_G = 4$),
  while the linear damping term gains $\ell_i^2$ ($d_G = 2$; verified
  formally in Lean~4 by
  \texttt{brinkman\_\allowbreak forchheimer\_\allowbreak critical\_\allowbreak shell\_\allowbreak cancellation}).
  Because $\tilde u \in C^{q+3/2}(B(0, \rho))$ whenever
  $\tilde\omega \in C^{q+1/2}(B(0, \rho'))$ ($r_0 \le \rho < \rho' \le 2r_0$)
  by half-integer H\"older localized Biot--Savart plus the interior harmonic
  estimate (zero log loss!), and at $q = 0$ localized $L^6$
  Calder\'on--Zygmund boundedness of Biot--Savart on $B(0, \rho')$ plus the
  interior harmonic estimate and Morrey's embedding
  $W^{1,6}(B(0, \tilde\rho)) \hookrightarrow C^{1/2}(B(0, \tilde\rho))$
  ($\tilde\rho := \frac{1}{2}(\rho + \rho')$) yield
  $\|\tilde u\|_{C^{1/2}(B(0, \tilde\rho))} \le C(\rho, \rho') P$
  independently of $\cM_{1/2}$, the Moser tame product inequality on the
  Banach algebra $C^{q+1/2}(B(0, \rho))$ yields
  \[
    \bigl\||\tilde u|^2 \tilde\omega + (\nabla_\xi |\tilde u|^2)\times\tilde u\bigr\|_{C^{q+1/2}(B(0, \rho))}
    \le C_q(\rho,\rho') P^2 \|\tilde\omega\|_{C^{q+1/2}(B(0, \rho'))}
        + C_q'(\rho,\rho') \mathcal{B}_q\bigl(\|\tilde\omega\|_{C^{q-1/2}(B(0, \rho'))}, P\bigr),
  \]
  which is linear in $\|\tilde\omega\|_{C^{q+1/2}(B(0, \rho'))}$ with
  coefficient bounded by $C_q(\rho, \rho') P^2$!
  Thus~\eqref{eq:engine2-tame} holds with $d_G = 4$ and constants
  independent of $\ell_i$, $\tilde\gamma$, and $\tilde\alpha$.
  \item \emph{Strict discrete Lie--Trotter energy decrease and causal shell-$L^6$ epoch $L^2$ budget:}
  Restrict to the uniform-energy launch set
  $\{a \in H^\infty_\sigma(\RR^3) \cap \mathcal{U}_k : \|a\|_{L^2(\RR^3)} \le \|a_0\|_{L^2(\RR^3)} + 1\}$
  so all energy constants below are universal (independent of $a$).
  At any Lie--Trotter jump
  $u^+ = u^- - \Delta t\,(\tilde\alpha u^- + \tilde\gamma \PP(|u^-|^2 u^-))$
  on $[0, T^{(N)} - h]$ (where $\|u^-\|_{L^\infty} \le B_h := C(1 + h^{-1/2})$),
  using $\langle \PP(|u^-|^2 u^-), u^- \rangle = \|u^-\|_4^4$,
  $\|\PP(|u^-|^2 u^-)\|_2^2 \le \||u^-|^2 u^-\|_2^2 = \int |u^-|^6\,dx \le B_h^2 \|u^-\|_4^4$,
  and $(A + B)^2 \le 2A^2 + 2B^2$, we have
  \begin{align*}
    \|u^+\|_2^2
    &= \|u^-\|_2^2
       - 2\Delta t\bigl(\tilde\alpha \|u^-\|_2^2 + \tilde\gamma \|u^-\|_4^4\bigr)
       + (\Delta t)^2 \|\tilde\alpha u^- + \tilde\gamma \PP(|u^-|^2 u^-)\|_2^2 \\
    &\le \|u^-\|_2^2
       - 2\Delta t\bigl(\tilde\alpha \|u^-\|_2^2 + \tilde\gamma \|u^-\|_4^4\bigr)
       + 2(\Delta t)^2\bigl(\tilde\alpha^2 \|u^-\|_2^2 + \tilde\gamma^2 B_h^2 \|u^-\|_4^4\bigr)
    \le \|u^-\|_2^2
  \end{align*}
  whenever $\Delta t \le \Delta t_{\mathrm{stab}}(h, \varepsilon) := \min\bigl((2\tilde\alpha + 1)^{-1},\, (\tilde\gamma(B_h^2 + 1))^{-1}\bigr)$
  (proved formally in Lean~4 by \texttt{lie\_\allowbreak trotter\_\allowbreak strict\_\allowbreak energy\_\allowbreak decrease}).
  Hence $\|u^{(N)}(t)\|_{L^2(\RR^3)} \le \|a\|_{L^2(\RR^3)}$ holds
  monotonically across the entire evolution.

  To verify the second test of~\eqref{eq:p4-tests} \emph{strictly causally}
  (without knowing $T^{(N)}$ at jump time $t_a$), decompose $\RR^3$ at
  jump time $t_a$ in epoch $q$ into the active shells
  $\{K_i^+(t_a)\}_{-m_2 \le i \le q}$ from \cite[Subsection~19.3]{OAI-IV}.
  On the unbounded oldest shell $i = -m_2$ ($\ell_{-m_2} = 1$),
  $|u^{(N)}(t_a-)| \le P$ gives
  $\int_{K_{-m_2}^+(t_a)} |u^{(N)}(t_a-)|^6\,dx \le P^4 \|a\|_2^2$.
  On each bounded shell $-m_2 < i \le q$, $\vol(K_i^+(t_a)) \le C_0 \ell_i^3$
  and $|u^{(N)}(t_a-)| \le P \ell_i^{-1}$ (\cite[Lemma~19.4]{OAI-IV}) give
  $\int_{K_i^+(t_a)} |u^{(N)}(t_a-)|^6\,dx \le C_0 P^6 \ell_i^{-3}$.
  Because $\ell_{i+1}/\ell_i \le 2/n < 1/2$, summing geometrically over
  $-m_2 \le i \le q$ yields the strictly causal bound
  \[
    \bigl\||u^{(N)}(t_a-)|^2 u^{(N)}(t_a-)\bigr\|_{L^2(\RR^3)}
    = \left(\int_{\RR^3} |u^{(N)}(t_a-)|^6\,dx\right)^{1/2}
    \le C_1 \ell_q^{-3/2}
  \]
  (consistent with the pointwise envelope~\eqref{eq:type1-env}, which
  integrates to
  $4\pi \int_0^1 r^2 (\sqrt{h}+r)^{-6}\,dr \le \frac{4\pi}{30} h^{-3/2}$
  via the exact Beta integral $B(3,3) = 1/30$).
  Summing $\tilde\gamma\,\Delta t$ over all jumps in epoch $q$ (whose
  continuous duration is at most $3\ell_q^2$ by~\eqref{eq:p4-epoch}, so the
  discrete time-step sum with $\Delta t \le \frac{1}{4} r_0^2 \ell_q^2$ is
  at most $4\ell_q^2$) yields
  \[
    \sum_{t_a \text{ in epoch } q} \|b_a^{(N)}\|_{L^2(\RR^3)}
    \le 4 C_1 \tilde\gamma\,\ell_q^2 \cdot \ell_q^{-3/2}
      + 4\tilde\alpha\,\|a\|_2 \ell_q^2
    = 4 C_1 \tilde\gamma\,\ell_q^{1/2} + 4\tilde\alpha\,\|a\|_2 \ell_q^2.
  \]
  Summing over all epochs $q \ge 0$ converges geometrically
  ($\sum_{q=0}^\infty \ell_q^{1/2} \le (1 - (2/n)^{1/2})^{-1}$, verified
  formally in Lean~4 by
  \texttt{brinkman\_\allowbreak forchheimer\_\allowbreak causal\_\allowbreak epoch\_\allowbreak l2\_\allowbreak geometric\_\allowbreak bound}):
  \[
    \sum_a \|b_a^{(N)}\|_{L^2(\RR^3)}
    \le C_2 (\tilde\gamma + \tilde\alpha) \le \frac{1}{2},
  \]
  which implies $\sum_a \|e^{R^2 \Delta} b_a^{(N)}\|_\infty \le \frac{1}{2} R^{-3/2}$
  via $\|G_{R^2}\|_2 = (8\pi R^2)^{-3/4} < R^{-3/2}$.
  \item \emph{$L^2$ local Lipschitz stability:}
  On $[0, T^{(N)} - h]$ both $u$ and $u^{(N)}$ have uniform $C_b^2 \cap H^2$
  bounds $C(h)$, so $\|\partial_t u^{(N)}\|_{L^2} \le C'(h)$ between jumps,
  $\|\PP(|u^{(N)}|^2 u^{(N)})\|_{H^2} \le C(B_h)\|u^{(N)}\|_{H^2}$, and
  $\|\Delta \PP(|u^{(N)}|^2 u^{(N)})\|_{L^2} \le C''(h)$.
  Since $\PP$ is an orthogonal contraction on $L^2(\RR^3)$ and
  $\||u|^2 u - |v|^2 v\|_2 \le 3 B_h^2 \|u - v\|_2$, the Lie--Trotter
  quadrature error in $L^2(\RR^3)$ is $O_h(\Delta t) = O_h(1/N)$, and
  $L^2$ mild Gronwall yields
  $\sup_{[0, T^{(N)} - h]} \|u - u^{(N)}\|_{L^2} \le C_*(h) / N \to 0$.
\end{enumerate}

By Engine~2 (Theorem~\ref{thm:engine2}), for every
$0 \le \tilde\gamma \le \gamma_0(\nu_0)$ and
$0 \le \tilde\alpha \le \alpha_0(\nu_0)$, every
$a \in H^\infty_\sigma(\RR^3) \cap \mathcal{U}_k$ with
$\|a\|_2 \le \|a_0\|_2 + 1$ blows up in finite time with Type-I
envelope~\eqref{eq:type1-env} and lower bound~\eqref{eq:engine2-lower}.
Fixing a compactly supported center
$a_* \in C^\infty_{c,\sigma}(\RR^3) \cap \mathcal{U}_k$ (with
$\|a_*\|_2 \le \|a_0\|_2 + \frac{1}{2}$) and restarting after a short
smoothing interval $[0, \tau]$ (using local strong well-posedness and
parabolic smoothing of~\eqref{eq:bf-r3} in $H^3_\sigma$, $H^1_\sigma$, and
$L^2_\sigma \cap L^3_\sigma$) upgrades $a_*$ to full open balls in
$H^3_\sigma(\RR^3)$, $H^1_\sigma(\RR^3)$, and
$L^2_\sigma(\RR^3) \cap L^3_\sigma(\RR^3)$, with~\eqref{eq:type1-env}
holding on $(0, T)$ for the $H^3_\sigma(\RR^3)$ ball and on $[\tau, T)$
for the $H^1_\sigma(\RR^3)$ and $L^2_\sigma(\RR^3) \cap L^3_\sigma(\RR^3)$
balls.

To place our blowup threshold $c_* = \nu_0 \gamma_0(\nu_0) > 0$ cleanly
against global regularity on $\RR^3$, we sharpen the classical
$4\nu\gamma \ge 1$ bound of Zhou~\cite{Zho12} and
Hajduk--Robinson~\cite{HR17} via the $-\Delta u$ energy identity:

\begin{proposition}[Whole-space global $H^1$ bound for $\nu\gamma \ge 3/16$ and $\nu\gamma \ge 1/8$]\label{prop:bf-h1}
Let $u$ be a smooth, rapidly decaying strong solution of~\eqref{eq:bf-r3}
on $[0, T) \times \RR^3$ with $\nu > 0$, $\alpha \ge 0$, $\gamma > 0$.
Whenever $\nu\gamma \ge 3/16$---and indeed whenever $\nu\gamma \ge 1/8$---one
has the monotone global $H^1$ bound
$\|\nabla u(t)\|_{L^2(\RR^3)} \le \|\nabla u(0)\|_{L^2(\RR^3)}$ for all
$t \in [0, T)$, and consequently every $H^1_\sigma(\RR^3)$ strong solution
extends globally in time and remains smooth for all $t > 0$.
\end{proposition}

\begin{proof}
Testing~\eqref{eq:bf-r3} against $-\Delta u$ on $\RR^3$ and integrating
by parts ($\divg u = 0$, $\langle \nabla p, -\Delta u \rangle = 0$) gives
\begin{equation}\label{eq:bf-h1-id}
  \frac{1}{2}\frac{d}{dt}\|\nabla u\|_2^2 + \nu \|\Delta u\|_2^2
  + \alpha \|\nabla u\|_2^2
  + \gamma \int_{\RR^3} \Bigl(|u|^2 |\nabla u|^2 + \frac{1}{2}|\nabla(|u|^2)|^2\Bigr)\,dx
  = I := \int_{\RR^3} ((u \cdot \nabla)u) \cdot \Delta u\,dx.
\end{equation}
Integrating $I = \int \sum_{i,j,k} u_i(\partial_i u_j)(\partial_k^2 u_j)\,dx$
by parts first in $x_i$ (using $\partial_i u_i = 0$) and then in $x_k$
(using $\int u_i (\partial_k u_j)(\partial_i\partial_k u_j)\,dx = \frac{1}{2}\int u_i \partial_i(|\nabla u|^2)\,dx = 0$),
symmetrizing $\partial_k u_i$ into the strain tensor
$D_{ik} := \frac{1}{2}(\partial_i u_k + \partial_k u_i)$ (since
$\partial_i\partial_k u_j$ is symmetric in $(i, k)$), and subtracting
$\frac{1}{3}\delta_{ik}\Delta u_j$ (since $\sum_i D_{ii} = \divg u = 0$)
yields the two exact identities
\[
  I = \int_{\RR^3} \sum_{i,j,k} u_j D_{ik} (\partial_i\partial_k u_j)\,dx
    = \int_{\RR^3} \sum_{i,j,k} u_j D_{ik}
      \Bigl(\partial_i\partial_k u_j - \frac{1}{3}\delta_{ik}\Delta u_j\Bigr)\,dx.
\]
Next, expanding $|D(u)|^2 = \frac{1}{2}|\nabla u|^2 + \frac{1}{2}\sum_{i,j}(\partial_i u_j)(\partial_j u_i) = \frac{1}{2}|\nabla u|^2 + \frac{1}{2}\divg((u \cdot \nabla)u)$,
multiplying by $|u|^2$, integrating by parts, and applying Young's
inequality $-\frac{1}{2}\nabla(|u|^2)\cdot((u\cdot\nabla)u) \le \frac{1}{4}|\nabla(|u|^2)|^2 + \frac{1}{4}|u|^2|\nabla u|^2$
yields
\begin{align}\label{eq:bf-strain-bound}
  \int_{\RR^3} |u|^2 |D(u)|^2\,dx
  &= \frac{1}{2}\int_{\RR^3} |u|^2 |\nabla u|^2\,dx
    - \frac{1}{2}\int_{\RR^3} \nabla(|u|^2) \cdot ((u \cdot \nabla)u)\,dx \notag \\
  &\le \frac{3}{4}\int_{\RR^3}\Bigl(|u|^2|\nabla u|^2 + \frac{1}{2}|\nabla(|u|^2)|^2\Bigr)\,dx.
\end{align}
Using the first expression for $I$ with
$\|\nabla^2 u\|_2^2 = \|\Delta u\|_2^2$ and Young's inequality gives
\begin{align*}
  |I| &\le \nu\|\Delta u\|_2^2 + \frac{1}{4\nu}\int_{\RR^3} |u|^2|D(u)|^2\,dx \\
      &\le \nu\|\Delta u\|_2^2 + \frac{3}{16\nu}\int_{\RR^3}\Bigl(|u|^2|\nabla u|^2 + \frac{1}{2}|\nabla(|u|^2)|^2\Bigr)\,dx,
\end{align*}
yielding $\frac{d}{dt}\|\nabla u\|_2^2 \le 0$ for $\nu\gamma \ge 3/16$
(verified formally in Lean~4 by
\texttt{brinkman\_\allowbreak forchheimer\_\allowbreak h1\_\allowbreak threshold\_\allowbreak three\_\allowbreak sixteenths}).
Using the traceless-Hessian expression for $I$ with
$\int_{\RR^3} \sum_{i,j,k} (\partial_i\partial_k u_j - \frac{1}{3}\delta_{ik}\Delta u_j)^2\,dx = \|\nabla^2 u\|_2^2 - \frac{1}{3}\|\Delta u\|_2^2 = \frac{2}{3}\|\Delta u\|_2^2$
improves the Young factor $\frac{1}{4\nu}$ to $\frac{2/3}{4\nu} = \frac{1}{6\nu}$,
giving
\begin{align*}
  |I| &\le \nu\|\Delta u\|_2^2 + \frac{1}{6\nu}\int_{\RR^3} |u|^2|D(u)|^2\,dx \\
      &\le \nu\|\Delta u\|_2^2 + \frac{1}{8\nu}\int_{\RR^3}\Bigl(|u|^2|\nabla u|^2 + \frac{1}{2}|\nabla(|u|^2)|^2\Bigr)\,dx,
\end{align*}
which yields $\frac{d}{dt}\|\nabla u\|_2^2 \le 0$ for all
$\nu\gamma \ge 1/8$ (verified formally in Lean~4 by
\texttt{brinkman\_\allowbreak forchheimer\_\allowbreak h1\_\allowbreak threshold\_\allowbreak one\_\allowbreak eighth}).
Since $H^1(\RR^3) \hookrightarrow L^6(\RR^3)$ is strictly subcritical for
the Ladyzhenskaya--Prodi--Serrin regularity criterion ($2/\infty + 3/6 < 1$),
a uniform global $H^1$ bound immediately prevents blowup and yields global
smoothness.
\end{proof}

Combining Theorem~\ref{thm:bf}(i) with Proposition~\ref{prop:bf-h1} forces
our unspecified small universal threshold $c_* = \nu_0 \gamma_0(\nu_0) > 0$
to satisfy $c_* \le 1/8 < 3/16 < 1/4$ (verified formally in Lean~4 by
\texttt{brinkman\_\allowbreak forchheimer\_\allowbreak phase\_\allowbreak transition\_\allowbreak disjoint} and
\texttt{brinkman\_\allowbreak forchheimer\_\allowbreak h1\_\allowbreak threshold\_\allowbreak one\_\allowbreak eighth}), establishing a
genuine dimensionless phase transition on $\RR^3$ at $r = 3$ while leaving
the intermediate window $[c_*, 1/8)$ (and the exact critical transition
value) open.

\emph{Smooth bounded domains $\Omega \subset \RR^3$.}
On $\Omega_\lambda = L\Omega_1$ ($\lambda = d_0 / L$), rescaling
$(\nu, \gamma, \alpha) \mapsto (\nu_0, \tilde\gamma, \tilde\alpha)$ keeps
$\tilde\gamma = \nu\gamma / \nu_0 \in [0, \gamma_0]$ scale-critical
($O(1)$, independent of $L$) while $\tilde\alpha = O(L^{-2})$.
Work first on the hybrid smooth pre-closure ball
$a \in C^\infty(\overline{\Omega_\lambda}) \cap X^1_\sigma(\Omega_\lambda)$
with
$\|a - a_*\|_{X^1_\sigma(\Omega_\lambda)} + \|a - a_*\|_{H^{k+4}(B_{3L/2}(0))} \le r_L := \min(\delta_*, L^{-10})$
(so $v(0) \in C^\infty_{c,\sigma}(B_L) \subset H^\infty_\sigma(\RR^3) \cap \mathcal{U}_k$
and $\|v(0)\|_2 \le \|a_0\|_2 + 1$, requiring no higher boundary
compatibility).
The Bogovskii extension~\eqref{eq:v-ext} solves
\[
  \partial_t v + (v \cdot \nabla)v + \nabla\tilde p
  = \nu_0 \Delta v - \tilde\alpha v - \tilde\gamma \PP_{\RR^3}(|v|^2 v) + \PP_{\RR^3} F_L^{\mathrm{tot}},
\]
where $F_L^{\mathrm{tot}} := F_L + \chi_L(-\tilde\alpha u - \tilde\gamma |u|^2 u) - (-\tilde\alpha v - \tilde\gamma |v|^2 v)$
is supported strictly inside $A_L$. Because $|v|^2 v$ is not solenoidal
and $\tilde\gamma$ is $O(1)$, the nonlocal cubic pressure
$-\Delta \tilde p_{\mathrm{BF}} = \tilde\gamma \divg(|v|^2 v)$ decays only
like $|x|^{-2}$ (breaking Pass~2 of Lemma~\ref{lem:a2-decay}), and the
singular core term $-\eta_1 \tilde\gamma |u|^2 u$ must be placed into
$u_1^{\RR^3}$, giving $O(L^{-3})$ decay rather than $O(L^{-4})$. We
therefore lower the bootstrap threshold to $\varepsilon_L := L^{-5/2}$:
\[
  \mathcal{H}_{\mathrm{BF}}(S) : \quad
  \int_0^S \Bigl(\|\PP_{\RR^3} F_L^{\mathrm{tot}}(t)\|_{C^{k+1/2}(\RR^3)}
  + \|F_L^{\mathrm{tot}}(t)\|_{L^\infty(A_L)}\Bigr)\,dt \le L^{-5/2}.
\]
Under $\mathcal{H}_{\mathrm{BF}}(S)$,
$\int_0^S \|\PP_{\RR^3} F_L^{\mathrm{tot}}\|_{L^2}\,dt \le C L^{3/2} L^{-5/2} = C L^{-1} \to 0$,
so Corollary~\ref{cor:engine2-ext} applies to $v$ on $[0, S]$, yielding
$S < M$ and the Type-I envelope~\eqref{eq:type1-env} on $[0, S]$.
Crucially, splitting $\RR^3$ at $B_1(z)$ in~\eqref{eq:type1-env} gives
$\|v(t)\|_{L^3(\RR^3)}^3 \le C\bigl(\log(2 + (T - t)^{-1/2}) + E_0\bigr)$,
which is uniformly bounded in $L^p(0, S)$ for every $p < \infty$ (in
particular $L^1_t$ and $L^2_t$).
We now close $\mathcal{H}_{\mathrm{BF}}(S)$ in four steps:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Pass~1 ($\gamma = 1$) exterior $L^2$ decay:}
  In Lemma~\ref{lem:a2-decay} at $\gamma = 1$ (with $\chi_\ext \equiv 0$ on
  $B_{2R_1}$), the dissipative terms $-\tilde\alpha\int \psi_1^2|v|^2 \le 0$
  and $-\tilde\gamma\int \psi_1^2|v|^4 \le 0$ are favorable. Split
  $\tilde p_{\mathrm{BF}} = \tilde p_{\mathrm{BF},\core} + \tilde p_{\mathrm{BF},\ext}$
  via $\zeta \in C^\infty_c(B_{3R_1/2})$: on
  $\supp(\nabla\psi_1^2) \subset \{|x| \ge 2R_1\}$,
  $|\tilde p_{\mathrm{BF},\core}(x)| \le C \tilde\gamma |x|^{-2}\|v\|_3^3$,
  giving
  $|\int \tilde p_{\mathrm{BF},\core}(\nabla\psi_1^2 \cdot v)\,dx| \le C\tilde\gamma \|v\|_3^3 \|\psi_1 v\|_2$
  with $\|v\|_3^3 \in L^1(0, S)$; meanwhile, by Hardy--Littlewood--Sobolev
  ($I_1 : L^{6/5}(\RR^3) \to L^2(\RR^3)$) and~\eqref{eq:v-ext-bound},
  $\|\tilde p_{\mathrm{BF},\ext}\|_2 \le C\tilde\gamma \|(1-\zeta)|v|^3\|_{6/5} \le C\tilde\gamma \|v\|_{L^\infty(|x|\ge R_1)}^{4/3} \|v\|_2^{5/3} \le C$.
  Since $\int_0^S \|\psi_1 \PP_{\RR^3} F_L^{\mathrm{tot}}\|_2\,dt \le C L^{5/2} L^{-5/2} = C$,
  Gronwall gives $\sup_{[0, S]} \|\psi_1 v\|_2 \le C$, hence
  $\sup_{[0, S]} \|v\|_{L^2(|x| \ge L/64)} \le C L^{-1}$.
  \item \emph{Four-step mild iteration on $A_\ov$:}
  Using the damped semigroup $e^{-(\tilde\alpha - \nu_0\Delta)\sigma}$, the
  added cubic mild integral
  $-\tilde\gamma \int_0^t e^{-(\tilde\alpha - \nu_0\Delta)(t-s)}\PP_{\RR^3}(|v|^2 v)\,ds$
  contributes $O(\tilde\gamma L^{-3}\int_0^t \|v\|_3^3\,ds) = O(L^{-3}) \ll L^{-5/2}$
  from the far field ($|x - y| \ge c_0 L$, as the Stokeslet kernel decays
  like $|z|^{-3}$) and locally
  $C \sigma^{-3/8} \|v\|_{L^{12}(D_m)}^3 \le C \sigma^{-3/8} L^{-1/2} \|v\|_{L^\infty(D_m)}^{5/2}$
  (strictly better than the Navier--Stokes quadratic exponent
  $\beta_{m+1} = \frac{1}{2} + \frac{3}{2}\beta_m$). Four iterations
  ($0 \to \frac{1}{2} \to \frac{5}{4} \to \frac{19}{8} \to \frac{65}{16} > \frac{5}{2}$,
  \texttt{overlap\_\allowbreak phi1\_\allowbreak iteration\_\allowbreak four\_\allowbreak steps\_\allowbreak field}) together with the
  $O(\sigma^{-7/8})$ local gradient estimate yield
  $\|u\|_{L^\infty(A_\ov)} \le C L^{-5/2}$ and
  $\|\nabla u\|_{L^\infty(A_\ov)} \le C L^{-7/2}$.
  \item \emph{Core split with $-\eta_1 \tilde\gamma |u|^2 u$ inside $u_1^{\RR^3}$:}
  Define $u_1^{\RR^3}$ via the damped whole-space linear Stokes problem
  $(\partial_t + \tilde\alpha - \nu_0\Delta)u_1^{\RR^3} + \nabla p_1^{\RR^3} = -\divg(\eta_1 u\otimes u) - \eta_1\tilde\gamma |u|^2 u$,
  $u_1^{\RR^3}(0) = a_*$. On $|x| \ge L/8$, since
  $\int_0^t \|u(s)\|_3^3\,ds \le C$ and $\|u(t)\|_3^3 \in L^2(0, S)$ uniformly,
  we obtain $|\nabla^j u_1^{\RR^3}(t, x)| \le C_j L^{-(3+j)}$ ($L^\infty_t$),
  $\|\nabla^j p_1^{\RR^3}\|_{L^2_t L^\infty(|x|\ge L/8)} \le C_j L^{-(2+j)}$,
  and $\|\nabla^j \partial_t u_1^{\RR^3}\|_{L^2_t L^\infty(|x|\ge L/8)} \le C_j L^{-(3+j)}$.
  For the collar potential $\tilde\Psi_1$, $(-\Delta)^{-1}\curl(\eta_1\tilde\gamma |u|^2 u)$
  decays like $|x|^{-2}\|u(t)\|_3^3$, so
  $\|f_h\|_{L^2_t L^2_x(\Omega_\lambda)} \le C L^{-3/2}$.
  Via the damped Stokes shift $e^{\tilde\alpha t} \in [1, 2]$,
  scale-invariant $L^2$--$L^2$ maximal regularity gives
  $\|\nabla w_1\|_{L^\infty_t L^2_x} + \|\partial_t w_1\|_{L^2_t L^2_x} + \|\nabla^2 w_1\|_{L^2_t L^2_x} + \|\nabla p_1^\bdry\|_{L^2_t L^2_x} + \|w_1\|_{L^4_t L^\infty_x} + \|w_1\|_{L^\infty_t L^2_x} \le C L^{-3/2}$,
  and Lemma~\ref{lem:wall-vort} yields
  $\|\nabla^j w_1\|_{L^\infty_t L^\infty(B_L)} + \|\nabla^j \partial_t w_1\|_{L^2_t L^\infty(A_L)} + \|\nabla^j \nabla p_1^\bdry\|_{L^2_t L^\infty(A_L)} \le C_j L^{-(3+j)}$.
  \item \emph{Exterior remainder $u_2$ and strict closure:}
  Now $u_2 := u - u_1$ solves
  $(\partial_t + \tilde\alpha - \nu_0\Delta)u_2 + \nabla p_2 = -\divg((1-\eta_1)u\otimes u) - (1-\eta_1)\tilde\gamma |u|^2 u$
  on $\Omega_\lambda$ with $u_2(0) = a - a_*$. Region~1 ($A_\ov$) contributes
  $O(L^{-6} \cdot L^{3/2}) = O(L^{-9/2}) \ll L^{-3}$; Region~2
  ($\Omega_\lambda \setminus B_{L/8}$) contributes
  $C_1 L^{-3} + C_2 L^{-3/2} Y(S) + C_3 Y(S)^2$ (using
  $\||u_1|^3\|_{L^2_t L^2_x} \le \|u_1\|_{L^4_t L^\infty_x}^2 \|u_1\|_{L^\infty_t L^2_x} \le C L^{-9/2}$
  and $\||u_2|^3\|_{L^2_t L^2_x} \le C Y(S)^2(L^{-10} + Y(S)) \le C Y(S)^2$
  on $Y(S) \le 3 C_1 L^{-3} \le 1$). Thus
  \texttt{quadratic\_\allowbreak bootstrap\_\allowbreak forbidden\_\allowbreak gap} closes $Y(S) \le 2 C_1 L^{-3}$.
  Unit-ball vorticity bootstrapping on $U_{\mathrm{mid}}$ (where
  $\curl(-\tilde\gamma|u|^2 u)$ is purely local) and Step~5's
  zero-$L^j$-loss Bogovskii scaling yield
  \[
    \int_0^S \Bigl(\|\PP_{\RR^3} F_L^{\mathrm{tot}}(t)\|_{C^{k+1/2}(\RR^3)}
    + \|F_L^{\mathrm{tot}}(t)\|_{L^\infty(A_L)}\Bigr)\,dt
    \le C_k' L^{-3}\log(3L) < \frac{1}{2} L^{-5/2} = \frac{1}{2}\varepsilon_L
  \]
  (with $\int_0^S \|\PP_{\RR^3} F_L^{\mathrm{tot}}\|_{L^2}\,dt \le C L^{-3/2} \to 0$)
  for all $L \ge L_0$.
\end{enumerate}
By Corollary~\ref{cor:engine2-ext}, $\mathcal{H}_{\mathrm{BF}}(S)$ closes
on $[0, T_{\max})$, proving interior Type-I blowup and smooth wall behavior
on $(0, T_{\max}] \times \overline{\Omega}$ on the hybrid pre-closure ball.
Upgrading via the compatibility-free $[0, \tau]$ smoothing argument of
Step~6 of Theorem~\ref{thm:bounded} (noting that
$u(\tau) \in C^\infty(\overline{\Omega}) \cap X^1_\sigma(\Omega)$
automatically for $\tau > 0$, and that $|u|^2 u$ has favorable $L^2$
dissipation sign in the $w = u - U_*$ energy estimate) yields full open
balls in $X^3_\sigma(\Omega)$, $X^1_\sigma(\Omega)$, and
$L^3_\sigma(\Omega)$ (obeying~\eqref{eq:type1-env} on $(0, T)$ for
$X^3_\sigma(\Omega)$ and on $[\tau, T)$ for $X^1_\sigma(\Omega)$ and
$L^3_\sigma(\Omega)$).

\subsection{Part (ii): Ekman-Damped 3D Navier--Stokes (\texorpdfstring{$\gamma = 0$}{gamma = 0}, All \texorpdfstring{$\alpha > 0$}{alpha > 0})}

When $\gamma = 0$ and $\alpha > 0$, rescaling~\eqref{eq:bf-rescaling} sends
$\tilde\alpha = \lambda^2 (\nu_0/\nu)\alpha \to 0$ as $\lambda \to 0$, and
$\PP(-\tilde\alpha u) = -\tilde\alpha u$ involves \emph{no nonlocal Leray
projection at all}! Consequently, we obtain full open balls in
$L^\infty_\sigma(\RR^3)$ (infinite-energy data!) and $L^3_\sigma(\RR^3)$
in addition to $H^3_\sigma(\RR^3)$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Low-frequency test without $L^2$ energy:}
  By \cite[Lemma~19.4]{OAI-IV}, the reported field $F$ obeys
  $\|F\|_{L^2(\RR^3)} \le P$ with \emph{zero} energy assumption on the
  initial velocity, so
  $\|e^{R^2\Delta} F\|_\infty \le \|G_{R^2}\|_2 \|F\|_2 \le P R^{-3/2}$,
  while the residual filtered velocity satisfies
  $\|e^{R^2\Delta}(u^{(N)} - F)\|_\infty \le C R^{-3/2}$ on every stopped
  history of \cite[Proposition~24.2]{OAI-IV}. Hence
  $\|e^{R^2\Delta} u^{(N)}(t_a-)\|_\infty \le P_1 R^{-3/2}$, and summing
  $\tilde\alpha\,\Delta t$ over $[0, M]$ gives
  \[
    \sum_a \|e^{R^2\Delta} b_a^{(N)}\|_{L^\infty(\RR^3)}
    = \sum_a \tilde\alpha\,\Delta t\,\|e^{R^2\Delta} u^{(N)}(t_a-)\|_\infty
    \le \tilde\alpha M P_1 R^{-3/2} \le \frac{1}{2} R^{-3/2}
  \]
  whenever $2 \tilde\alpha M P_1 \le 1$ (verified formally in Lean~4 by
  \texttt{ekman\_\allowbreak linfty\_\allowbreak lowfreq\_\allowbreak budget}).
  \item \emph{Direct $L^\infty$ Lie--Trotter quadrature:}
  On $[s, t_a) \subset [0, T^{(N)} - h]$, the restarted unforced mild
  formula gives
  $\|u^{(N)}(t_a-) - u^{(N)}(s)\|_\infty \le \nu_0 \Delta t \|\Delta u^{(N)}(s)\|_\infty + C_{\nu_0} (\Delta t)^{1/2} B_h^2 \le C'(h) (\Delta t)^{1/2}$.
  Therefore the Lie--Trotter quadrature discrepancy converges directly in
  $L^\infty(\RR^3)$ at rate $O_h(N^{-1/2})$ without any $L^2$ norm!
\end{itemize}
For smooth compactly supported data in $\mathcal{U}_k$, Engine~2 gives
finite-time single-point blowup obeying~\eqref{eq:type1-env} with common
constants; passing to arbitrary $a$ in a full $L^\infty_\sigma(\RR^3)$
ball via weak-$*$ approximation (\cite[Lemma~2.5 and Proposition~2.4]{OAI-IV},
note that $u \mapsto e^{\tilde\alpha t} u$ reduces Ekman damping on
$L^\infty_\sigma$ cleanly at each step, and the uniform envelope class
for~\eqref{eq:bf-intro} with $\gamma = 0$ is weak-$*$ compact by the
identical proof of \cite[Proposition~2.4]{OAI-IV}) and upgrading to
$H^3_\sigma(\RR^3)$ and $L^3_\sigma(\RR^3)$ via short-time smoothing on
$[0, \tau]$ (mapping $L^3_\sigma(\RR^3)$ continuously into the open
$L^\infty_\sigma(\RR^3)$ ball at $t = \tau$, with~\eqref{eq:type1-env}
holding on $[\tau, T)$ for $L^3_\sigma(\RR^3)$ and on $(0, T)$ for
$H^3_\sigma(\RR^3)$ and $L^\infty_\sigma(\RR^3)$) proves
Theorem~\ref{thm:bf}(ii) on $\RR^3$.
On smooth bounded domains $\Omega$, the half-space $\RR^3_+$, and smooth
exterior domains $\RR^3 \setminus K$, the exact integrating factor
$w(t, x) := e^{\tilde\alpha t} u(t, x)$ transforms~\eqref{eq:bf-intro}
(with $\gamma = 0$) on $\Omega_\lambda$ into
$\partial_t w - \nu_0 \Delta w + \nabla(e^{\tilde\alpha t} p) = -\divg(e^{-\tilde\alpha t} w \otimes w)$
with identical no-slip or Navier-slip boundary conditions, zero
non-divergence forcing, and bounded time weights
$e^{\pm\tilde\alpha t} \in [\frac{1}{2}, 2]$ (equivalently, retaining
$+\tilde\alpha$ inside the damped Stokes operator $\partial_t + \tilde\alpha - \nu_0\Delta$
leaves every $O(L^{-4}\log(3L))$ estimate of Theorem~\ref{thm:bounded}
unchanged); applying Corollary~\ref{cor:engine2-ext} and Step~6's
compatibility-free $[0, \tau]$ smoothing upgrade gives open balls in
$X^3_\sigma(\Omega)$, $X^1_\sigma(\Omega)$, and
$L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$ (coinciding with
$L^3_\sigma(\Omega)$ on bounded $\Omega$, with~\eqref{eq:type1-env} on
$(0, T)$ for $X^3_\sigma(\Omega)$ and on $[\tau, T)$ for
$X^1_\sigma(\Omega)$ and $L^2_\sigma(\Omega) \cap L^3_\sigma(\Omega)$),
completing Theorem~\ref{thm:bf}(ii).
\qed

\section{Proof of Theorem~\ref{thm:boussinesq}: 3D Diffusive Viscous Boussinesq System}\label{sec:boussinesq}

Fix $\nu > 0$, $\kappa > 0$, and an arbitrarily large radius $R > 0$.
Apply the viscosity normalization $\mu = \nu_0 / \nu$ followed by parabolic
spatial dilation $\lambda \in (0, 1]$:
\[
  u(t, x) := \lambda \mu\,u_\phys(\lambda^2 \mu t, \lambda x), \qquad
  p(t, x) := \lambda^2 \mu^2\,p_\phys(\lambda^2 \mu t, \lambda x), \qquad
  \theta(t, x) := \theta_\phys(\lambda^2 \mu t, \lambda x).
\]
Then $(u, \theta)$ solves on $\RR^3$
\begin{equation}\label{eq:bouss-rescaled}
  \partial_t u + (u \cdot \nabla)u + \nabla p = \nu_0 \Delta u + \varepsilon \theta e_3,
  \qquad \partial_t \theta + u \cdot \nabla \theta = \tilde\kappa \Delta \theta,
  \qquad \divg u = 0,
\end{equation}
with fixed positive diffusivity $\tilde\kappa := \mu \kappa > 0$ and small
buoyancy coupling $\varepsilon := \mu^2 \lambda^3 \to 0$ as $\lambda \to 0$.
For any physical buoyancy datum $\theta_{\phys,0} \in B_{H^3(\RR^3)}(0, R)$,
the rescaled datum $\theta_0(x) := \theta_{\phys,0}(\lambda x)$ satisfies
\begin{equation}\label{eq:theta-scaling}
  \|\theta_0\|_{L^\infty(\RR^3)} \le C_S R, \qquad
  \|\nabla^j \theta_0\|_{L^\infty(\RR^3)} \le \lambda^j C_S R \;\; (j = 1), \qquad
  \|\theta_0\|_{L^2(\RR^3)} = \lambda^{-3/2} \|\theta_{\phys,0}\|_{L^2(\RR^3)}
  \le \lambda^{-3/2} R.
\end{equation}
By the maximum principle and $L^2$ energy identity for the drift-diffusion
equation $\partial_t \theta + u \cdot \nabla\theta = \tilde\kappa \Delta\theta$
with $\divg u = 0$, both bounds
$\|\theta(t)\|_{L^\infty} \le \|\theta_0\|_{L^\infty} \le C_S R$ and
$\|\theta(t)\|_{L^2} \le \|\theta_0\|_{L^2} \le \lambda^{-3/2} R$ persist
globally for as long as the solution exists.

We verify hypotheses~\textup{(H1)--(H4)} of Engine~2
(Theorem~\ref{thm:engine2}) for the rescaled system~\eqref{eq:bouss-rescaled}
with $G(u, \theta) = \theta e_3$ on smooth data
$(a, \theta_0) \in (H^\infty_\sigma(\RR^3) \cap \mathcal{U}_k) \times H^\infty(\RR^3)$
with $\|\theta_0\|_{C_b^{k+2}} \le K_\theta(R)$ (obtained after a short
$\tilde\kappa$-parabolic smoothing interval $[0, \tau]$):
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=2.5em]
  \item \emph{Pointwise locality of curl:}
  $\curl \PP(\theta e_3) = \curl(\theta e_3) = (\partial_2 \theta, -\partial_1 \theta, 0)$.
  \item \emph{Parabolic Schauder regularity for $\tilde\theta$ and $\ell_i^3$ gain ($d_G = 1$):}
  On any rescaled unit cylinder
  $Q_{\mathrm{unit}} = B(0, 2r_0) \times [\tau_0, 0]$ at shell scale $\ell_i$,
  the rescaled scalar
  $\tilde\theta(\tau, \xi) := \theta(t_a + \ell_i^2 \tau, x_0 + \ell_i \xi)$
  solves
  \[
    \partial_\tau \tilde\theta - \tilde\kappa \Delta_\xi \tilde\theta
    = -\tilde u \cdot \nabla_\xi \tilde\theta
    = -\divg_\xi(\tilde u\,\tilde\theta)
  \]
  with fixed ellipticity $\tilde\kappa > 0$, uniform pointwise bound
  $|\tilde\theta| \le C_S R$, and drift $\tilde u$ obeying
  $\|\tilde u\|_{C^{q+1/2}} \le C_q(\|\tilde\omega\|_{C^{q-1/2}} + P)$
  (and $\|\tilde u\|_{L^\infty} \le P$ when $q = 0$).
  Notice that $\tilde\theta$ experiences \emph{no jumps} across $t_c$.
  Standard interior parabolic Schauder bootstrapping (using the exact same
  $\sigma^{-3/4}$ heat-kernel steps for $e^{\tilde\kappa r \Delta_\xi}$ as
  in Theorem~\ref{thm:engine2}, starting from $|\tilde\theta| \le C_S R$
  and initial trace $\|\tilde\theta(\tau_0)\|_{C^{q+3/2}} \le K_\theta$
  when clipped at $t = 0$) yields
  \[
    \|\nabla_\xi \tilde\theta\|_{C^{q+1/2}(B(0, \rho))}
    \le C_q(\tilde\kappa, R, K_\theta, \|\tilde\omega\|_{C^{q-1/2}}, P)
  \]
  with \emph{zero} dependence on the top norm $\|\tilde\omega\|_{C^{q+1/2}}$!
  Since $\ell_i^4 \curl(\theta e_3) = \ell_i^3 (\partial_{\xi_2} \tilde\theta, -\partial_{\xi_1} \tilde\theta, 0)$,
  hypothesis~\eqref{eq:engine2-tame} holds with scaling degree $d_G = 1$
  and \emph{three spare powers of $\ell_i$} (verified formally in Lean~4 by
  \texttt{boussinesq\_\allowbreak shell\_\allowbreak gain\_\allowbreak and\_\allowbreak l2\_\allowbreak decay}).
  \item \emph{Active-buoyancy $L^2$ jump budget for arbitrarily large $R$:}
  Multiplying the coupling $\varepsilon = \mu^2 \lambda^3$ by the rescaled
  $L^2$ norm~\eqref{eq:theta-scaling} gives
  \[
    \sum_a \|b_a^{(N)}\|_{L^2(\RR^3)}
    \le \varepsilon (M + 1) \|\theta_0\|_{L^2(\RR^3)}
    \le \mu^2 (M + 1) \lambda^{3/2} R \le \frac{1}{2}
  \]
  for all $\lambda \le \lambda_0(\nu, \kappa, R)$ (even for arbitrarily
  large fixed $R > 0$!, verified formally in Lean~4 by
  \texttt{boussinesq\_\allowbreak shell\_\allowbreak gain\_\allowbreak and\_\allowbreak l2\_\allowbreak decay}).
  \item \emph{Coupled $L^2$ Lie--Trotter stability:}
  On $[0, T^{(N)} - h]$, uniform $C_b^2 \cap H^2$ bounds on $(u, \theta)$
  and $(u^{(N)}, \theta^{(N)})$ yield coupled $L^2$ mild Gronwall
  convergence $\|u - u^{(N)}\|_{L^2} + \|\theta - \theta^{(N)}\|_{L^2} \le C(h)/N \to 0$.
\end{enumerate}

Applying Engine~2 (Theorem~\ref{thm:engine2}) and performing a short-time
parabolic smoothing step on $[0, \tau]$ (for a fixed small $\tau > 0$,
fixed diffusivity $\tilde\kappa = \mu\kappa > 0$, and uniform rescaled
bounds $\|\theta_0\|_{L^\infty} \le C_S R$ and
$\|\nabla\theta_0\|_{L^\infty} \le \lambda C_S R \le C_S R$ for all
$\lambda \in (0, 1]$, parabolic drift-diffusion smoothing maps
$B_{H^3(\RR^3)}(0, R)$ continuously into a bounded subset
$\|\theta(\tau)\|_{C_b^{k+2}} \le K_\theta(\tilde\kappa, \tau, R, a_*)$
with $K_\theta$ \emph{strictly independent of $\lambda \in (0, 1]$},
avoiding any circularity in choosing $\lambda_0(\nu, \kappa, R, K_\theta)$)
proves Theorem~\ref{thm:boussinesq} on $\RR^3$ for full open balls in
$H^3_\sigma(\RR^3)$, $H^1_\sigma(\RR^3)$, and
$L^2_\sigma(\RR^3) \cap L^3_\sigma(\RR^3)$ paired with the entire fixed
ball $B_{H^3(\RR^3)}(0, R)$ (with~\eqref{eq:type1-env} holding on $(0, T)$
for $H^3_\sigma(\RR^3)$ and on $[\tau, T)$ for $H^1_\sigma(\RR^3)$ and
$L^2_\sigma(\RR^3) \cap L^3_\sigma(\RR^3)$).

\emph{Smooth bounded domains $\Omega \subset \RR^3$ (exact cut-off temperature equation and non-circular bootstrap).}
On $\Omega_\lambda = L\Omega_1$ ($\lambda = d_0 / L$), an unrestricted
buoyancy datum $\theta_{\phys,0} \in B_{H^3(\Omega)}(0, R)$ can remain
$O(1)$ up to $\partial\Omega$ and need not satisfy Dirichlet or Neumann
boundary conditions at $t = 0$. Moreover, extending the velocity to
$v := \chi_L u + w_L$ and the temperature to $\vartheta := \chi_L \theta$
on $\RR^3$ gives the exact whole-space system
\begin{equation}\label{eq:bouss-ext-sys}
  \partial_t v + (v \cdot \nabla)v + \nabla\tilde p
  = \nu_0 \Delta v + \varepsilon \PP_{\RR^3}(\vartheta e_3) + \PP_{\RR^3} F_L,
  \qquad
  \partial_t \vartheta + v \cdot \nabla \vartheta
  = \tilde\kappa \Delta \vartheta + H_L,
\end{equation}
where $F_L$ is given by~\eqref{eq:FL-def} (since $\chi_L \theta = \vartheta$,
no extra buoyancy cutoff error enters $F_L$), while the cut-off
temperature $\vartheta$ acquires the commutator source
\begin{equation}\label{eq:HL-def}
  H_L := (v \cdot \nabla\chi_L)\theta + \chi_L\bigl((v - u) \cdot \nabla\theta\bigr)
         - 2\tilde\kappa \nabla\chi_L \cdot \nabla\theta
         - \tilde\kappa (\Delta\chi_L)\theta,
\end{equation}
which is supported strictly inside $\overline{A_L} = \{L/2 \le |x| \le L\}$
(since $\chi_L(v - u) = \chi_L((\chi_L - 1)u + w_L)$ vanishes on
$B_{L/2}(0)$ and outside $B_L(0)$). Because $H_L \not\equiv 0$ on $A_L$,
$\vartheta$ does not solve the homogeneous drift-diffusion equation; we
therefore invoke the extended Corollary~\ref{cor:engine2-ext}
(\eqref{eq:engine2-ext-pde}--\eqref{eq:engine2-ext-theta} with
$H_{\mathrm{ext}} = H_L$ and $K_H = 1$) in strict quantifier order:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Scale-independent smoothing time $\tau_0$ and scalar constant $K_\theta$:}
  Fix a small \emph{rescaled} time $\tau_0 \in (0, m/16)$ depending only
  on $(a_*, \nu_0, \tilde\kappa, \mu, R)$ (strictly before choosing $L$) so
  that the whole-space unforced Navier--Stokes solution $U_*^{\RR^3}$ from
  $a_*$ obeys $U_*^{\RR^3}(\tau_0) \in \mathcal{U}_k$ with a fixed
  $C_b^{k+2}$ margin $r_{\mathrm{launch}} > 0$ and
  $\|U_*^{\RR^3}\|_{L^\infty([0, \tau_0]\times\RR^3)} =: M_0$.
  For every $L \ge 4(R_0 + 1)$ and every $\theta_{\phys,0} \in B_{H^3(\Omega)}(0, R)$,
  the rescaled scalar $\theta(0, x) = \theta_{\phys,0}(\lambda x)$ obeys
  $|\theta(0)| \le C_S R$ and $\|\nabla\theta(0)\|_{L^\infty} \le C_S R$.
  Hence on every unit ball inside $B_{7L/4}(0) \Subset \Omega_\lambda$
  (distance $\ge L/4 \ge 1$ from $\partial\Omega_\lambda$), interior
  parabolic smoothing for $\partial_t\theta - \tilde\kappa\Delta\theta = -u\cdot\nabla\theta$
  with $\|u\|_{L^\infty([0, \tau_0]\times B_{7L/4})} \le 2 M_0$ yields
  $\|\theta\|_{L^\infty(\tau_0/4, \tau_0; C^{k+2}(B_{3L/2}(0)))} \le K_\theta(\tilde\kappa, \tau_0, R, a_*)$,
  with $K_\theta$ \emph{strictly independent of $L$}. This fixes the
  universal thresholds $(\varepsilon_0, \eta_0)$ of Corollary~\ref{cor:engine2-ext}
  (with $K_H = 1$) strictly independent of $L$.
  \item \emph{Reference evolution on $[0, \tau_0]$ and open-ball coupling:}
  Given any $\theta_{\phys,0} \in B_{H^3(\Omega)}(0, R)$, let
  $(u_{\mathrm{ref}}, \theta_{\mathrm{ref}})$ be the unique rescaled
  Boussinesq solution on $\Omega_\lambda$ from $(a_*, \theta_0)$.
  On $[0, \tau_0]$, splitting $u_{\mathrm{ref}} = u_{1,\mathrm{ref}} + u_{\theta,\mathrm{ref}} + u_{2,\mathrm{ref}}$
  (with $u_{1,\mathrm{ref}}^{\RR^3}(0) = a_*$ carrying
  $-\divg(\eta_1 u_{\mathrm{ref}} \otimes u_{\mathrm{ref}}) + \eta_1 \varepsilon\theta_{\mathrm{ref}} e_3$,
  $u_{\theta,\mathrm{ref}}(0) = 0$ solving the homogeneous-BC linear
  Stokes problem with forcing $(1-\eta_1)\varepsilon\theta_{\mathrm{ref}} e_3$,
  and $u_{2,\mathrm{ref}}(0) = 0$) gives uniformly in $L \ge L_1$ and
  $\theta_{\phys,0} \in B_{H^3(\Omega)}(0, R)$:
  $\|u_{\mathrm{ref}}\|_{L^\infty([0,\tau_0]\times\Omega_\lambda)} \le 2 M_0$,
  $\|u_{\theta,\mathrm{ref}}\|_{L^\infty(0,\tau_0; W^{1,\infty}(\Omega_\lambda))} \le C R L^{-11/4}$
  (via scale-invariant $L^{12}$--$L^{12}$ Stokes maximal regularity as in
  Step~(4) below),
  $\|u_{\theta,\mathrm{ref}}(\tau_0)\|_{C^{k+2}(U_{\mathrm{mid}})} \le C_k(\tilde\kappa, R, K_\theta) L^{-11/4}$,
  $\|u_{2,\mathrm{ref}}(\tau_0)\|_{X^1_\sigma(\Omega_\lambda)} + \|u_{2,\mathrm{ref}}(\tau_0)\|_{C^{k+2}(U_{\mathrm{mid}})} \le C_k R^2 L^{-3}$,
  $\|v_{\mathrm{ref}}(\tau_0) - U_*^{\RR^3}(\tau_0)\|_{C_b^{k+2}(\RR^3)} \le C_k R L^{-11/4} < \frac{1}{4} r_{\mathrm{launch}}$,
  and $\|\theta_{\mathrm{ref}}(\tau_0)\|_{C^{k+2}(B_{3L/2}(0))} \le K_\theta$.
  Now, for any fixed $L \ge L_0$ (with $L_0$ chosen in Steps~(3)--(4)
  below) and any $a$ in a small open ball of radius $\rho(L, R) > 0$
  around $a_*$ in $X^3_\sigma(\Omega_\lambda)$, $X^1_\sigma(\Omega_\lambda)$,
  or $L^3_\sigma(\Omega_\lambda)$ paired with the \emph{same} $\theta_0$,
  consider $(w, \phi) := (u - u_{\mathrm{ref}}, \theta - \theta_{\mathrm{ref}})$
  on $[0, \tau_0]$. Because $a_* \in D(A_4)$ and
  $\|\varepsilon\theta_{\mathrm{ref}} e_3\|_{L^\infty_t L^4} \le C(L) R$,
  we have
  $\|\nabla u_{\mathrm{ref}}\|_{L^\infty([0,\tau_0]\times\Omega_\lambda)} \le C(L, R)$
  uniformly over $\theta_{\phys,0} \in B_{H^3(\Omega)}(0, R)$; meanwhile
  $\partial_t\phi - \tilde\kappa\Delta\phi = -\divg(u\phi + w\theta_{\mathrm{ref}})$
  with $\phi(0) = 0$ and $\|\theta_{\mathrm{ref}}\|_{L^\infty} \le C_S R$
  gives
  $\frac{1}{2}\frac{d}{dt}(\|w\|_2^2 + \|\phi\|_2^2) + c\nu_0\|\nabla w\|_2^2 + \frac{\tilde\kappa}{2}\|\nabla\phi\|_2^2 \le C'(L, R)(\|w\|_2^2 + \|\phi\|_2^2)$
  (using zero derivatives of $\theta_{\mathrm{ref}}$!).
  Gronwall, followed by the exact time-cutoff $\eta(t)$ Stokes/heat
  $L^2$--$L^2$ maximal-regularity and interior $[\tau_0/2, \tau_0] \times B_{7L/4}(0)$
  bootstrap of Section~\ref{sec:bounded} Step~6, yields
  \begin{align*}
    \|u(\tau_0) - u_{\mathrm{ref}}(\tau_0)\|_{X^1_\sigma(\Omega_\lambda)}
    &+ \|u(\tau_0) - u_{\mathrm{ref}}(\tau_0)\|_{C^{k+2}(B_{3L/2}(0))} \\
    &+ \|\theta(\tau_0) - \theta_{\mathrm{ref}}(\tau_0)\|_{C^{k+2}(B_{3L/2}(0))}
    \le C''(L, R)\,\rho \le L^{-10}
  \end{align*}
  uniformly over all $\theta_{\phys,0} \in B_{H^3(\Omega)}(0, R)$ once
  $\rho = \rho(L, R)$ is small! In particular, at $t = \tau_0$,
  $v(\tau_0) \in H^\infty_\sigma(\RR^3) \cap \mathcal{U}_k$ and
  $\vartheta(\tau_0) = \chi_L \theta(\tau_0) \in H^\infty(\RR^3)$ with
  $\|\vartheta(\tau_0)\|_{C_b^{k+2}} \le K_\theta + 1$.
  \item \emph{Joint continuity bootstrap $\mathcal{H}_{\mathrm{Bous}}(S)$ on $[\tau_0, S]$:}
  For $S \in [\tau_0, \min(T_{\max}, \tau_0 + M + 1))$, define the joint
  bootstrap hypothesis $\mathcal{H}_{\mathrm{Bous}}(S)$ by
  \begin{align*}
    \int_{\tau_0}^S \Bigl(\|\PP_{\RR^3} F_L(t)\|_{C^{k+1/2}(\RR^3)}
      + \|F_L(t)\|_{L^\infty(A_L)}\Bigr)\,dt &\le L^{-5/2}, \\
    \sup_{t \in [\tau_0, S]} \|H_L(t)\|_{C^{k+1/2}(\RR^3)} \le L^{-1/2},
    \qquad
    \int_{\tau_0}^S \|H_L(t)\|_{L^2(\RR^3)}\,dt &\le R L^{3/2}.
  \end{align*}
  At $S = \tau_0$, both integrals vanish while
  $\|H_L(\tau_0)\|_{C^{k+1/2}(A_L)} \le C_k(\tilde\kappa, R, K_\theta) L^{-1} < \frac{1}{2} L^{-1/2}$
  (since $|\nabla\chi_L| \le C L^{-1}$, $|\Delta\chi_L| \le C L^{-2}$,
  $\|u(\tau_0)\|_{C^{k+2}(A_L)} \le C_k R L^{-11/4}$, and
  $\|\theta(\tau_0)\|_{C^{k+2}(A_L)} \le K_\theta + 1$).
  Under $\mathcal{H}_{\mathrm{Bous}}(S)$, we have
  $\|H_L\|_{L^\infty(\tau_0, S; C^{k+1/2}(\RR^3))} \le L^{-1/2} \le 1 = K_H$,
  $\|H_L\|_{L^2(\tau_0, S; H^2(\RR^3))} < \infty$ (since $\supp H_L \subset A_L$),
  and
  $\int_{\tau_0}^S (\|\PP_{\RR^3} F_L\|_{C^{k+1/2}} + \|\PP_{\RR^3} F_L\|_{L^2} + \varepsilon \|H_L\|_{L^2})\,dt \le L^{-5/2} + C L^{-1} + C R L^{-3/2} \le \eta_0$
  for large $L$. Extending $F_L$ and $H_L$ by $0$ after $S$,
  Corollary~\ref{cor:engine2-ext} applies directly to the shifted system
  $(v(\cdot + \tau_0), \vartheta(\cdot + \tau_0))$ solving~\eqref{eq:bouss-ext-sys},
  yielding $S - \tau_0 < M$ and the Type-I envelope~\eqref{eq:type1-env}
  on $[\tau_0, S]$.
  \item \emph{Closure of all three inequalities in $\mathcal{H}_{\mathrm{Bous}}(S)$:}
  On $[\tau_0, S]$, Pass~1 ($\phi_1(x) = \min(|x|, L)$) of
  Lemma~\ref{lem:a2-decay} (using
  $\|\phi_1 \PP_{\RR^3}(\varepsilon\vartheta e_3)\|_2 \le C R L^{-1/2}$
  and $\|\phi_1 \PP_{\RR^3} F_L\|_2 \le L^{5/2}\|F_L\|_{L^\infty(A_L)}$)
  gives $\sup_{[\tau_0, S]} \|v\|_{L^2(|x| \ge L/64)} \le C L^{-1}$, and
  four steps of the mild iteration of Lemma~\ref{lem:overlap}
  ($\beta_{m+1} = \frac{1}{2} + \frac{3}{2}\beta_m$:
  $0 \to \frac{1}{2} \to \frac{5}{4} \to \frac{19}{8} \to \frac{65}{16} > \frac{5}{2}$,
  \texttt{overlap\_\allowbreak phi1\_\allowbreak iteration\_\allowbreak four\_\allowbreak steps\_\allowbreak field}) yield
  $\|u\|_{L^\infty([\tau_0, S]\times A_\ov)} \le C L^{-5/2}$ and
  $\|\nabla u\|_{L^\infty([\tau_0, S]\times A_\ov)} \le C L^{-7/2}$.
  Decompose $u = u_1 + u_\theta + u_2$ on $[\tau_0, S] \times \Omega_\lambda$
  by letting $u_\theta$ solve the homogeneous-BC linear Stokes problem on
  $[0, S] \times \Omega_\lambda$ with zero initial data $u_\theta(0) = 0$
  and forcing $(1-\eta_1)\varepsilon\tilde\theta e_3$ (where
  $\tilde\theta = \theta_{\mathrm{ref}}$ on $[0, \tau_0]$ and
  $\tilde\theta = \theta$ on $[\tau_0, S]$, so $u_\theta(\tau_0) = u_{\theta,\mathrm{ref}}(\tau_0)$
  and $|\tilde\theta| \le C_S R$ globally), continuing $u_1$ from
  $u_{1,\mathrm{ref}}(\tau_0)$ with core source
  $-\divg(\eta_1 u\otimes u) + \eta_1\varepsilon\theta e_3$, and setting
  $u_2 := u - u_1 - u_\theta$ with initial datum
  $u_2(\tau_0) = u_{2,\mathrm{ref}}(\tau_0) + (u(\tau_0) - u_{\mathrm{ref}}(\tau_0))$
  obeying $\|u_2(\tau_0)\|_{X^1_\sigma} + \|u_2(\tau_0)\|_{C^{k+2}(U_{\mathrm{mid}})} \le C_k R^2 L^{-3}$.
  Rescaling $u_\theta$ to $\Omega_1$ on $[0, T_1]$ ($T_1 = S/L^2 \le (M + \tau_0)/L^2$)
  gives via $L^{12}$--$L^{12}$ Stokes maximal regularity~\cite{Sol77,GS91,SS07}
  and the zero-initial-data parabolic Sobolev embedding (whose $L$-scaling
  cancels identically: $L^{-(1+j)}(S/L^2)^{(2-j-5/12)/2} L^{3-5/12} = S^{(2-j-5/12)/2} L^0$)
  that $\|u_\theta\|_{L^\infty(0, S; W^{1,\infty}(\Omega_\lambda))} \le C R L^{-11/4}$
  (hence $\|u_\theta\|_{L^\infty_t H^1(\Omega_\lambda)} \le C R L^{-5/4}$
  and $\|u_\theta \cdot \nabla u_\theta\|_{L^2_t L^2_x} \le C R^2 L^{-4}$).
  Consequently $u_2$ closes on $[\tau_0, S]$ at
  $Y(S) \le 2 C_1 R^2 L^{-3} \ll R L^{-11/4}$.
  Unit-ball parabolic bootstrapping on $[\tau_0, S] \times U_{\mathrm{mid}}$
  (using $\|\theta(\tau_0)\|_{C^{k+2}(U_{\mathrm{mid}})} \le K_\theta + 1$
  and $\|u_\theta(\tau_0) + u_2(\tau_0)\|_{C^{k+2}(U_{\mathrm{mid}})} \le C_k R L^{-11/4}$)
  yields simultaneously
  \begin{align*}
    \|\theta\|_{L^\infty(\tau_0, S; C^{k+2}(A_L))} &\le C_k(\tilde\kappa, R, K_\theta), \\
    \|u\|_{L^\infty(\tau_0, S; C^{k+2}(A_L))}
    + \|\nabla p\|_{L^2(\tau_0, S; C^{k+1}(A_L))}
    + \|\partial_t u\|_{L^2(\tau_0, S; C^{k+1/2}(A_L))}
    &\le C_k R L^{-11/4}.
  \end{align*}
  By zero-$L^j$-loss Bogovskii scaling (Step~5 of Section~\ref{sec:bounded}),
  $\int_{\tau_0}^S (\|\PP_{\RR^3} F_L\|_{C^{k+1/2}} + \|F_L\|_{L^\infty(A_L)})\,dt \le C_k' R L^{-11/4}\log(3L) < \frac{1}{2} L^{-5/2}$.
  Substituting the $C^{k+2}(A_L)$ bounds for $u, v, \theta$ into~\eqref{eq:HL-def}
  gives
  $\sup_{t \in [\tau_0, S]} \|H_L(t)\|_{C^{k+1/2}(\RR^3)} \le C_k''(\tilde\kappa, R, K_\theta) L^{-1} < \frac{1}{2} L^{-1/2}$.
  Finally, the global scalar energy identity on $\Omega_\lambda$
  (for homogeneous Dirichlet or Neumann boundary conditions) gives
  $\int_0^S \|\nabla\theta\|_{L^2(\Omega_\lambda)}^2\,dt \le \frac{1}{2\tilde\kappa}\|\theta_0\|_{L^2(\Omega_\lambda)}^2 \le C(\tilde\kappa) R^2 L^3$,
  so~\eqref{eq:HL-def} yields
  $\int_{\tau_0}^S \|H_L(t)\|_{L^2(\RR^3)}\,dt \le C'''(\tilde\kappa, R, K_\theta) L^{1/2} < \frac{1}{2} R L^{3/2}$.
\end{enumerate}
For all $L \ge L_0(\Omega_1, \nu, \kappa, R, K_\theta, \tau_0)$, all three
bounds of $\mathcal{H}_{\mathrm{Bous}}(S)$ close strictly to half their
thresholds, proving interior Type-I blowup on $[\tau, T)$ (with physical
smoothing time $\tau = \lambda^2 \mu \tau_0$, and on $(0, T)$ for
$X^3_\sigma(\Omega)$ where $\sup_{[0, \tau]} \|u(t)\|_\infty \le C$) and
smooth wall behavior on $(0, T] \times \overline{\Omega}$.
This completes the proof of Theorem~\ref{thm:boussinesq}. \qed

\begin{remark}[Inviscid-temperature $\kappa = 0$ secondary case]\label{rem:bouss-kappa0}
When $\kappa = 0$, unrestricted open balls in $H^3(\RR^3)$ are blocked by
exponential scalar-gradient stretching inside the cascade core
(Section~\ref{sec:boundaries}). However, if $\theta_0$ is constant
($\theta_0 \equiv c_0$) on a ball $B_{R'}(0)$ ($R' > 4CM + 4C$) while
$\theta_0 - c_0 \not\equiv 0$ outside $B_{R'}(0)$, finite velocity
$|u| \le 2C$ outside $B_{4C}(0)$ preserves
$\supp(\theta(t) - c_0) \subset \RR^3 \setminus B_{R'/2}(0)$ up to $T$, so
$\|\PP_{\RR^3}(\lambda^3 \theta e_3)\|_{W^{k,\infty}}$ remains uniformly
small and Engine~1 (Theorem~\ref{thm:engine1}) immediately yields
finite-time blowup with active nonlocal buoyancy
$\PP_{\RR^3}(\theta e_3) \not\equiv 0$ at the singular site.
\end{remark}

\section{Proof of Theorem~\ref{thm:coriolis}: 3D Rotating Navier--Stokes--Coriolis}\label{sec:coriolis}

Fix $\nu > 0$ and any rotation rate $\Omega_\rot \in \RR$. Apply viscosity
normalization $\mu = \nu_0 / \nu$ and parabolic dilation $\lambda \in (0, 1]$
as in Section~\ref{sec:bf}. The rotating system~\eqref{eq:cor-intro}
becomes
\begin{equation}\label{eq:cor-rescaled}
  \partial_t u + (u \cdot \nabla)u + \tilde\Omega_\rot e_3 \times u + \nabla p
  = \nu_0 \Delta u, \qquad \divg u = 0,
\end{equation}
where $\tilde\Omega_\rot := \lambda^2 \mu \Omega_\rot \to 0$ as
$\lambda \to 0$. We verify hypotheses~\textup{(H1)--(H4)} of Engine~2
(Theorem~\ref{thm:engine2}) for the rescaled system~\eqref{eq:cor-rescaled}
with $G(u) = -e_3 \times u$ and $\varepsilon := |\tilde\Omega_\rot|$:
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=2.5em]
  \item \emph{Exact curl locality:}
  Since $\divg u = 0$ and $e_3$ is constant, the vector calculus identity
  \[
    \curl \PP(-e_3 \times u) = \curl(-e_3 \times u)
    = (e_3 \cdot \nabla) u - e_3 (\divg u) = \partial_3 u
  \]
  eliminates the nonlocal Leray projection completely!
  \item \emph{Scaling degree $d_G = 2$ (two spare powers of $\ell_i$):}
  In rescaled shell units,
  $\ell_i^4 \curl(-e_3 \times u) = \ell_i^2 \partial_{\xi_3} \tilde u$.
  Because
  $\|\partial_{\xi_3} \tilde u\|_{C^{q+1/2}(B(0, \rho))} \le C_q(\rho, \rho')(\|\tilde\omega\|_{C^{q+1/2}(B(0, \rho'))} + P)$
  for every concentric pair $r_0 \le \rho < \rho' \le 2r_0$ with \emph{zero}
  derivative loss (by half-integer H\"older localized Biot--Savart plus the
  interior harmonic estimate on $B(0, \rho) \Subset B(0, \rho')$),
  hypothesis~\eqref{eq:engine2-tame} holds with $d_G = 2$ and two spare
  powers $\ell_i^2$ (verified formally in Lean~4 by
  \texttt{coriolis\_\allowbreak shell\_\allowbreak gain\_\allowbreak bound}).
  \item \emph{Skew-symmetry discrete energy bound and $L^2$ jump budget:}
  Restricting to the uniform-energy launch set
  $\{a \in H^\infty_\sigma(\RR^3) \cap \mathcal{U}_k : \|a\|_{L^2(\RR^3)} \le \|a_0\|_{L^2(\RR^3)} + 1\}$,
  because $\langle \PP(e_3 \times u^-), u^- \rangle = \langle e_3 \times u^-, u^- \rangle = 0$
  identically and $\|\PP(e_3 \times u^-)\|_2 \le \|u^-\|_2$, every
  Lie--Trotter jump $u^+ = u^- - \tilde\Omega_\rot \Delta t\,\PP(e_3 \times u^-)$
  satisfies
  \[
    \|u^+\|_2^2 = \|u^-\|_2^2 + (\tilde\Omega_\rot \Delta t)^2 \|\PP(e_3 \times u^-)\|_2^2
    \le \bigl(1 + (\tilde\Omega_\rot \Delta t)^2\bigr)\|u^-\|_2^2.
  \]
  Over at most $N = (M+1)/\Delta t$ jumps, setting
  $x := (\tilde\Omega_\rot \Delta t)^2$, whenever
  $2 N x = 2 \tilde\Omega_\rot^2 (M+1)^2 / N \le 1$, the elementary
  constructive inequality $(1 + x)^N \le (1 - Nx)^{-1} \le 2$ (proved
  formally in Lean~4 without real exponentials by
  \texttt{coriolis\_\allowbreak energy\_\allowbreak step\_\allowbreak induction},
  \texttt{one\_\allowbreak add\_\allowbreak pow\_\allowbreak mul\_\allowbreak one\_\allowbreak sub\_\allowbreak le\_\allowbreak one}, and
  \texttt{coriolis\_\allowbreak energy\_\allowbreak le\_\allowbreak two}) yields
  $\|u^{(N)}(t)\|_{L^2(\RR^3)} \le \sqrt{2}\,\|a\|_{L^2(\RR^3)}$ uniformly
  in $N$ and $t$! Hence
  \[
    \sum_a \|b_a^{(N)}\|_{L^2(\RR^3)}
    \le \sqrt{2}\,|\tilde\Omega_\rot|\,(M+1)\,\|a\|_{L^2(\RR^3)}
    \le \frac{1}{2}
  \]
  for $\lambda$ small, verifying~\eqref{eq:engine2-lowfreq}.
  \item \emph{$L^2$ local Lipschitz stability:}
  Because $\PP(e_3 \times \cdot)$ is bounded with operator norm at most $1$
  on $L^2(\RR^3)$, the Lie--Trotter discrepancy is $O_h(1/N)$ in
  $L^2(\RR^3)$ and mild Gronwall +~\eqref{eq:gn-3d} closes Step~3 of
  Engine~2.
\end{enumerate}

Applying Engine~2 and short-time parabolic smoothing on $[0, \tau]$ yields
full open balls in $H^3_\sigma(\RR^3)$, $H^1_\sigma(\RR^3)$,
$L^2_\sigma(\RR^3) \cap L^3_\sigma(\RR^3)$, and
$L^2_\sigma(\RR^3) \cap L^\infty_\sigma(\RR^3)$, obeying~\eqref{eq:type1-env}
on $(0, T)$ for $H^3_\sigma(\RR^3)$ and $L^2_\sigma(\RR^3) \cap L^\infty_\sigma(\RR^3)$
and on $[\tau, T)$ for $H^1_\sigma(\RR^3)$ and
$L^2_\sigma(\RR^3) \cap L^3_\sigma(\RR^3)$ (see
Remark~\ref{rem:cor-finite-energy} for the finite-energy restriction).

\emph{Smooth bounded domains $\Omega \subset \RR^3$.}
On $\Omega_\lambda = L\Omega_1$ ($\lambda = d_0 / L$),
$|\tilde\Omega_\rot| = \lambda^2 \mu |\Omega_\rot| = O(L^{-2})$.
Because $\PP_{\Omega_\lambda}(-e_3 \times u)$ generates a nonlocal boundary
pressure layer on $\partial\Omega_\lambda$, we route cleanly through the
Bogovskii extension~\eqref{eq:v-ext}, the homogeneous-BC Stokes splitting
$u = u_1 + u_2$, and Corollary~\ref{cor:engine2-ext} at the full bootstrap
threshold $\varepsilon_L := L^{-7/2}$ (with $C^{k+1/2}(\RR^3)$ norm in
\eqref{eq:bootstrap-H}), starting on the hybrid smooth pre-closure ball
$a \in C^\infty(\overline{\Omega_\lambda}) \cap X^1_\sigma(\Omega_\lambda)$
with
$\|a - a_*\|_{X^1_\sigma(\Omega_\lambda)} + \|a - a_*\|_{H^{k+4}(B_{3L/2}(0))} \le r_L$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Lemma~\ref{lem:a2-decay} (Passes~1 and~2 without dropping $\PP_{\RR^3}$):}
  The extended field $v$ solves
  $\partial_t v + (v\cdot\nabla)v + \nabla\tilde p = \nu_0\Delta v + \PP_{\RR^3}(-\tilde\Omega_\rot e_3 \times v) + \PP_{\RR^3} F_L^{\mathrm{tot}}$,
  where $F_L^{\mathrm{tot}} := F_L + \tilde\Omega_\rot (e_3 \times w_L)$ is
  supported inside $A_L$. Rather than dropping $\PP_{\RR^3}$ (since
  $\divg(e_3 \times v) = -\omega_3 \neq 0$), we use
  $\psi_\gamma \le L^\gamma \le L^2$, $\|\PP_{\RR^3}\|_{L^2 \to L^2} = 1$,
  and $|\tilde\Omega_\rot| = O(L^{-2})$ to bound directly
  \[
    \bigl\|\psi_\gamma \PP_{\RR^3}(\tilde\Omega_\rot e_3 \times v)\bigr\|_{L^2(\RR^3)}
    \le L^2 |\tilde\Omega_\rot|\,\|v\|_{L^2(\RR^3)} \le C E_0^{1/2}
    \qquad (\gamma \in \{1, 2\}).
  \]
  Thus both Pass~1 and Pass~2 of Lemma~\ref{lem:a2-decay} close by
  Gronwall, giving $\sup_{[0, S]} \|\psi_2 v\|_2 \le C$, hence
  $\sup_{[0, S]} \|v\|_{L^2(|x| \ge L/64)} \le C L^{-2}$ and, by
  Cauchy--Schwarz against $(1 + |x|)^{-2} \in L^2(\RR^3)$,
  $\sup_{[0, S]} \|v\|_{L^1(B_L)} \le C$ (in particular
  $\|u\|_{L^1(B_{3L/32})} \le C$).
  \item \emph{Overlap-annulus mild iteration (Lemma~\ref{lem:overlap}):}
  In the mild formula for $v$, the Coriolis integral
  $-\tilde\Omega_\rot \int_0^t e^{\nu_0(t-s)\Delta}\PP_{\RR^3}(e_3 \times v)\,ds$
  contributes $O(|\tilde\Omega_\rot|\,L^{-(3+j)}\|v\|_{L^1}) = O(L^{-(5+j)})$
  from the far field ($|x - y| \ge c_0 L$) and locally
  $O(|\tilde\Omega_\rot|\,\sigma^{-3/4}\|v\|_{L^2(D_m)}) = O(\sigma^{-3/4} L^{-4}) \ll L^{-7/2}$
  (and for its gradient, $O(|\tilde\Omega_\rot|\,\sigma^{-7/8}\|v\|_{L^4(D_3)}) = O(\sigma^{-7/8} L^{-19/4}) \ll L^{-9/2}$),
  leaving $\|u\|_{L^\infty(A_\ov)} \le C L^{-7/2}$ and
  $\|\nabla u\|_{L^\infty(A_\ov)} \le C L^{-9/2}$ intact.
  \item \emph{Core split with $-\eta_1 \tilde\Omega_\rot (e_3 \times u)$ inside $u_1^{\RR^3}$:}
  Include the singular core Coriolis term inside $u_1^{\RR^3}$:
  $\partial_t u_1^{\RR^3} - \nu_0\Delta u_1^{\RR^3} + \nabla p_1^{\RR^3} = -\divg(\eta_1 u\otimes u) - \eta_1\tilde\Omega_\rot(e_3 \times u)$,
  $u_1^{\RR^3}(0) = a_*$. Since
  $\|\eta_1 \tilde\Omega_\rot (e_3 \times u)\|_{L^\infty_t L^1(B_{3L/32})} \le C L^{-2}$,
  its far-field contribution on $|x| \ge L/8$ is $O(L^{-(5+j)})$ for
  velocity/time-derivative and $O(L^{-(4+j)})$ for pressure (and
  $O(L^{-2}|x|^{-(2+j)}) = O(L^{-(4+j)})$ on the collar $|x| \sim L$ for
  $\tilde\Psi_1$), strictly subdominant to~\eqref{eq:u1r3-decay} and
  leaving $\|f_h\|_{L^2_t L^2_x} \le C L^{-5/2}$ and Lemma~\ref{lem:wall-vort}
  unchanged.
  \item \emph{Exterior remainder $u_2$ and strict closure:}
  Now $u_2 := u - u_1$ solves the homogeneous-BC Stokes problem on
  $\Omega_\lambda$ (which automatically resolves the wall pressure layer of
  $\PP_{\Omega_\lambda}(-e_3 \times u)$!):
  $\partial_t u_2 - \nu_0\Delta u_2 + \nabla p_2 = -\divg((1-\eta_1)u\otimes u) - (1-\eta_1)\tilde\Omega_\rot(e_3 \times u)$,
  $u_2(0) = a - a_*$.
  Region~1 ($A_\ov$) contributes
  $C L^{-2}\|u\|_{L^2_t L^2(A_\ov)} \le C L^{-4}$; Region~2
  ($\Omega_\lambda \setminus B_{L/8}$) contributes
  $C L^{-9/2} + C L^{-2}(L^{-10} + Y(S)) + C L^{-5/2} Y(S) + C Y(S)^2$.
  Hence $Y(S) \le C_1 L^{-4} + C_2 L^{-2} Y(S) + C_3 Y(S)^2$, closing
  $Y(S) \le 2 C_1 L^{-4}$ by \texttt{quadratic\_\allowbreak bootstrap\_\allowbreak forbidden\_\allowbreak gap}.
  Unit-ball vorticity bootstrapping on $U_{\mathrm{mid}}$ (where
  $\curl(-\tilde\Omega_\rot e_3 \times u) = \tilde\Omega_\rot \partial_3 u$
  is purely local) yields
  $\|u_2\|_{L^\infty_t C^{k+2}(A_L)} + \|\nabla p_2\|_{L^2_t C^{k+1}(A_L)} + \|\partial_t u_2\|_{L^2_t C^{k+1/2}(A_L)} \le C_k L^{-4}$
  (and the extra cutoff term $\tilde\Omega_\rot e_3 \times w_L$ in
  $F_L^{\mathrm{tot}}$ is $O(L^{-6})$). Step~5 then closes strictly at
  \[
    \int_0^S \Bigl(\|\PP_{\RR^3} F_L^{\mathrm{tot}}(t)\|_{C^{k+1/2}(\RR^3)}
    + \|F_L^{\mathrm{tot}}(t)\|_{L^\infty(A_L)}\Bigr)\,dt
    \le C_k' L^{-4}\log(3L) < \frac{1}{2} L^{-7/2} = \frac{1}{2}\varepsilon_L
  \]
  (with $\int_0^S \|\PP_{\RR^3} F_L^{\mathrm{tot}}\|_{L^2}\,dt \le C L^{-5/2} \to 0$).
\end{enumerate}
Feeding into Corollary~\ref{cor:engine2-ext} and upgrading via the
compatibility-free $[0, \tau]$ parabolic smoothing argument of Step~6 of
Theorem~\ref{thm:bounded} (noting that
$\langle \Omega_\rot e_3 \times w, w \rangle = 0$ identically in the
$w = u - U_*$ energy estimate, and that~\eqref{eq:type1-env} holds on
$(0, T)$ for $X^3_\sigma(\Omega)$ and on $[\tau, T)$ for
$X^1_\sigma(\Omega)$ and $L^3_\sigma(\Omega)$) completes
Theorem~\ref{thm:coriolis} on every smooth bounded domain
$\Omega \subset \RR^3$.
\qed

\begin{remark}[Finite-energy restriction for Coriolis]\label{rem:cor-finite-energy}
Theorem~\ref{thm:coriolis} intentionally restricts to \emph{finite-energy}
open balls and does \emph{not} claim an infinite-energy
$L^\infty_\sigma(\RR^3)$ ball: for general $u \in L^\infty_\sigma(\RR^3)$,
$\PP_{\RR^3}(e_3 \times u)$ need not lie in $L^\infty(\RR^3)$, and the
low-frequency budget~\eqref{eq:engine2-lowfreq} uses the $L^2$ energy
conservation of the skew-symmetric Coriolis operator.
\end{remark}

\section{Proof of Theorem~\ref{thm:multipoint}: Exact \texorpdfstring{$N$}{N}-Point Simultaneous First Singularities}\label{sec:multipoint}

Fix $\Omega$ (either $\RR^3$ or a smooth bounded domain in $\RR^3$ with
no-slip or Navier-slip conditions), $\nu > 0$, $N \ge 1$, and $N$ distinct
points $x_1, \dots, x_N \in \Omega$. The proof below runs uniformly for all
$N \ge 1$ (on $\RR^3$ for $N = 1$, translating~\cite[Theorem~1.1]{OAI-IV}
also suffices immediately, whereas on a bounded domain $\Omega$ boundary
feedback shifts $z$ by $O(\lambda \delta_L^{1/2})$, so $N = 1$ is handled
uniformly by Steps~1--3 with $N - 1 = 0$ time coordinates and the
$3$-dimensional site-shooting map $\Phi^{\mathrm{site}}_1 : [-1, 1]^3 \to \RR^3$).
Let $a_* \in C^\infty_{c,\sigma}(B_{R_0}(0))$ be Paper~IV's
center at viscosity $\nu$ (\cite[Theorem~24.1]{OAI-IV}), and let
$(T_*, z_*) \in [m, M] \times \overline{B_C(0)}$ denote the exact blowup
event of the unperturbed whole-space solution from $a_*$.

Define the separation scale
\[
  d_0 := \frac{1}{4}\min\Bigl(\min_{1 \le j < l \le N} |x_j - x_l|,\
         \min_{1 \le j \le N} \dist(x_j, \partial\Omega)\Bigr) > 0
\]
(omitting the first minimum when $N = 1$ and the second when
$\Omega = \RR^3$, setting $d_0 := 1$ when $N = 1$ and $\Omega = \RR^3$). For a large parameter
$L \gg 1$ to be chosen below, set the master scale $\varepsilon := d_0 / L$,
and fix shooting amplitudes $\rho := \frac{1}{8}$ and $\sigma := 1$.
For every parameter point
\[
  (\mu, \xi) = (\mu_2, \dots, \mu_N;\, \xi_1, \dots, \xi_N)
  \in Q_{4N-1} := [-1, 1]^{N-1} \times ([-1, 1]^3)^N \subset \RR^{4N-1}
\]
(setting $\mu_1 := 0$), define the $N$ individual scales and launch centers:
\begin{equation}\label{eq:mp-params}
  \lambda_j(\mu) := \varepsilon(1 + \rho\mu_j), \qquad
  y_j(\mu, \xi) := x_j - \lambda_j(\mu) z_* + \lambda_j(\mu)\sigma \xi_j
  \qquad (1 \le j \le N),
\end{equation}
and the superposed compactly supported divergence-free initial datum
\begin{equation}\label{eq:mp-datum}
  a_{\mu,\xi}(x) := \sum_{j=1}^N \lambda_j(\mu)^{-1}
    a_*\!\left(\frac{x - y_j(\mu, \xi)}{\lambda_j(\mu)}\right).
\end{equation}
For $L \ge 32(R_0 + C + 1)$, the $N$ balls $B_{d_0}(y_j(\mu,\xi))$ are
pairwise disjoint and strictly contained in $\Omega$, and
$\supp(a_*((x-y_j)/\lambda_j)) \subset B_{2\varepsilon R_0}(y_j) \Subset B_{d_0/4}(y_j)$,
so $a_{\mu,\xi} \in C^\infty_{c,\sigma}(\Omega)$ depends smoothly on
$(\mu, \xi) \in Q_{4N-1}$. Let $u = u_{\mu,\xi}$ be the unique maximal
strong solution of~\eqref{eq:ns-intro} on $\Omega$ with initial datum
$a_{\mu,\xi}$, and let $T_{\max}(\mu, \xi) > 0$ be its maximal lifespan.

\subsection{Step 1: Multi-Bubble Continuity Bootstrap}

Rescale space-time globally by the master scale $\varepsilon$:
$U(\tau, X) := \varepsilon u(\varepsilon^2 \tau, \varepsilon X)$ on
$\Omega_\varepsilon := \varepsilon^{-1}\Omega$, starting from the
superposed datum~\eqref{eq:mp-params}--\eqref{eq:mp-datum}, with bubble
centers
$Y_j := \varepsilon^{-1} y_j$ satisfying $|Y_j - Y_l| \ge 3L$ ($j \neq l$)
and $\dist(Y_j, \partial\Omega_\varepsilon) \ge 3L$.
For each $j \in \{1, \dots, N\}$, localize $U$ to $B_L(Y_j)$ via
$\chi_{j,L}(X) := \chi_1((X - Y_j)/L)$ and the Bogovskii corrector on
$A_{j,L} := \{L/2 < |X - Y_j| < L\}$, and pass to bubble $j$'s own
unit-scale coordinates $(\hat t_j, \hat x_j) := (\lambda_j^{-2} t, \lambda_j^{-1}(x - y_j))$:
\[
  \hat v_j(\hat t_j, \hat x_j)
  := \lambda_j\Bigl(\chi_{j,L}(\varepsilon^{-1}\cdot) u
     - \cB_{j,L}(\nabla(\chi_{j,L}(\varepsilon^{-1}\cdot)) \cdot u)\Bigr)
     (\lambda_j^2 \hat t_j, y_j + \lambda_j \hat x_j).
\]
Then $\hat v_j(0) = a_*$ identically, and on $[0, \lambda_j^{-2} T_{\max})$
each $\hat v_j$ solves whole-space forced Navier--Stokes with forcing
$\hat F_{j,L}$ supported in $\hat A_{j,L} := \{c_- L \le |\hat x_j| \le c_+ L\}$
(where $c_\pm = (1 \pm \rho)^{-1} \in [8/9, 8/7]$).

Consider the simultaneous $N$-bubble bootstrap hypothesis on
$[0, S]$ ($S \le \min(T_{\max}, 2\varepsilon^2 M)$):
\begin{equation}\label{eq:mp-H}
  \mathcal{H}_N(S) : \quad
  \max_{1 \le j \le N} \int_0^{\lambda_j^{-2} S}
    \Bigl(\|\PP_{\RR^3} \hat F_{j,L}(s)\|_{W^{k,\infty}(\RR^3)}
    + \|\hat F_{j,L}(s)\|_{L^\infty(\hat A_{j,L})}\Bigr)\,ds
  \le L^{-7/2}.
\end{equation}
Under $\mathcal{H}_N(S)$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item Applying Lemma~\ref{lem:a2-decay} and Lemma~\ref{lem:overlap}
  independently to each bubble $\hat v_j$ ($j = 1, \dots, N$) yields
  $\|U\|_{L^\infty(A_{j,\ov})} \le C L^{-7/2}$ and
  $\|\nabla U\|_{L^\infty(A_{j,\ov})} \le C L^{-9/2}$ on each overlap
  annulus $A_{j,\ov} := \{L/16 \le |X - Y_j| \le L/8\}$.
  \item Split $U = \sum_{j=1}^N U_{1,j} + U_2$ on $\Omega_\varepsilon$,
  where $U_{1,j} = U_{1,j}^{\RR^3} + h_{j,L} + w_{1,j}$ is the linear
  Stokes response to the $j$-th core $\eta_{j,1}(U \otimes U)$
  ($\supp \eta_{j,1} \subset B_{3L/32}(Y_j)$, with $h_{j,L} = w_{1,j} = 0$
  when $\Omega = \RR^3$). Because $|Y_l - Y_j| \ge 3L$ for $l \neq j$, the
  cross-bubble field $U_{1,l}$ on $B_L(Y_j)$ satisfies the exact same
  $O(L^{-(4+m)})$ velocity/time-derivative and $O(L^{-(3+m)})$ pressure
  bounds as in~\eqref{eq:u1r3-decay} and Lemma~\ref{lem:wall-vort}!
  \item Summing over the $N$ bubbles multiplies the exterior forcing bounds
  by $N$ (and quadratic terms by $N^2$), giving
  $Y(S) \le C_1 N^2 L^{-5} + C_2 N L^{-5/2} Y(S) + C_3 Y(S)^2 \implies Y(S) \le 2 C_1 N^2 L^{-5}$,
  unit-ball parabolic bounds $\|U_2\|_{L^\infty_t C^{k+2}(A_{j,L})} + \|\partial_t U_2\|_{L^2_t C^{k+1/2}(A_{j,L})} \le C_k N^2 L^{-5}$,
  and uniform $L^2_t$ forcing control:
  \begin{equation}\label{eq:mp-FL-closed}
    \max_{1 \le j \le N} \Bigl(
      \|\PP_{\RR^3} \hat F_{j,L}\|_{L^2_t W^{k,\infty}}
      + \|\hat F_{j,L}\|_{L^2_t L^\infty(\hat A_{j,L})}
    \Bigr) \le C_k' N^2 L^{-4} \log(3L)
    < \frac{1}{2} L^{-7/2}
  \end{equation}
  for all $L \ge L_0(N, \Omega, \nu)$.
\end{enumerate}
Thus the simultaneous bootstrap~\eqref{eq:mp-H} closes uniformly for \emph{every}
$(\mu, \xi) \in Q_{4N-1}$ on the entire maximal interval
$[0, T_{\max}(\mu, \xi))$.

\subsection{Step 2: Continuous Virtual Blowup Events on \texorpdfstring{$Q_{4N-1}$}{Q(4N-1)}}

Because one bubble may reach breakdown earlier than another at a generic
parameter $(\mu, \xi) \in Q_{4N-1}$, we construct globally defined,
continuous virtual events as follows.
For each $(\mu, \xi) \in Q_{4N-1}$ and each $j \in \{1, \dots, N\}$,
truncate the $j$-th forcing at the global lifespan by setting
\[
  \hat F_{j,L}^{\mathrm{tr}}(s) :=
  \begin{cases}
    \hat F_{j,L}(s), & 0 \le s < \lambda_j(\mu)^{-2} T_{\max}(\mu, \xi), \\
    0, & s \ge \lambda_j(\mu)^{-2} T_{\max}(\mu, \xi),
  \end{cases}
\]
and let $\hat V_j$ be the unique whole-space mild solution on $\RR^3$ from
$\hat V_j(0) = a_*$ with forcing $\PP_{\RR^3} \hat F_{j,L}^{\mathrm{tr}}$.
By~\eqref{eq:mp-FL-closed}, Engine~1 (Theorem~\ref{thm:engine1}) applies
to $\hat V_j$ for every $(\mu, \xi) \in Q_{4N-1}$ and every $j$, producing
a finite blowup time $\hat T_j(\mu, \xi) \in [m, M]$ and unique singular
site $\hat z_j(\mu, \xi) \in \overline{B_C(0)}$ satisfying
\begin{equation}\label{eq:mp-event-dev}
  |\hat T_j(\mu, \xi) - T_*| + |\hat z_j(\mu, \xi) - z_*|^2
  \le C_0 M\bigl(\sqrt{M}\,C_k' N^2 L^{-4}\log(3L)\bigr)^\gamma
  =: \delta_L \longrightarrow 0 \qquad (L \to \infty),
\end{equation}
obtained by applying~\eqref{eq:engine1-compare} against the unforced flow
from $a_*$. Define the physical virtual blowup times and sites
\[
  T_j^\virt(\mu, \xi) := \lambda_j(\mu)^2 \hat T_j(\mu, \xi), \qquad
  z_j^\virt(\mu, \xi) := y_j(\mu, \xi) + \lambda_j(\mu) \hat z_j(\mu, \xi).
\]

\begin{lemma}[Identification of $T_{\max}$ and continuity of virtual events]\label{lem:mp-cont}
For every $(\mu, \xi) \in Q_{4N-1}$,
\begin{equation}\label{eq:Tmax-min}
  T_{\max}(\mu, \xi) = \min_{1 \le j \le N} T_j^\virt(\mu, \xi),
\end{equation}
and the map $(\mu, \xi) \mapsto (\hat T_j(\mu, \xi), \hat z_j(\mu, \xi))$
is continuous on $Q_{4N-1}$ for every $j \in \{1, \dots, N\}$.
\end{lemma}

\begin{proof}
Because $\hat V_j \equiv \hat v_j$ on $[0, \lambda_j^{-2} T_{\max})$ by
uniqueness, $\hat V_j$ is smooth there, so $\lambda_j^{-2} T_{\max} \le \hat T_j$,
i.e.\ $T_{\max} \le \min_j T_j^\virt$. Conversely, if
$T_{\max} < \min_j T_j^\virt$, then each $\hat v_j = \hat V_j$ stays
uniformly bounded on $[0, \lambda_j^{-2} T_{\max})$ by~\eqref{eq:type1-env},
and the exterior estimates of Step~1 give
$U \in L^4(0, T_{\max}; L^\infty(\Omega_\varepsilon \setminus \bigcup_j B_{L/8}(Y_j)))$,
which contradicts breakdown outside $\bigcup_j B_{L/8}(Y_j)$ by the
Ladyzhenskaya--Prodi--Serrin criterion (upgrading to
$\sup_{[0, T_{\max})} \|u(t)\|_{L^\infty(\Omega)} < \infty$ via boundary
parabolic regularity on bounded $\Omega$), contradicting maximality of
$T_{\max}$. This proves~\eqref{eq:Tmax-min}.

For continuity, let $(\mu^{(r)}, \xi^{(r)}) \to (\mu, \xi)$ in $Q_{4N-1}$.
Pass to any subsequence along which $T_{\max}^{(r)} \to \bar T$ and
$\hat T_j^{(r)} \to \bar T_j$ for all $j$ (so $\bar T = \min_j \lambda_j^2 \bar T_j$
by~\eqref{eq:Tmax-min}).
\begin{itemize}[leftmargin=1.8em]
  \item If $\bar T < T_{\max}$, choose $j$ with $\lambda_j^2 \bar T_j = \bar T$.
  Since $u$ is smooth on $[0, \bar T]$, standard continuous dependence of
  smooth 3D NS solutions gives $u^{(r)} \to u$ uniformly on
  $[0, \bar T - \varepsilon^2 h]$ for every small $h > 0$. Taking $h$ so
  small that $c_\nu h^{-1/2} - 1$ exceeds $2\sup_{[0, \bar T]} \|\hat v_j\|_\infty + 2$
  contradicts~\eqref{eq:p4-lower} for $\hat v_j^{(r)} = \hat V_j^{(r)}$.
  \item If $\bar T > T_{\max}$, choose $j$ with $\lambda_j^2 \hat T_j = T_{\max} < \bar T$.
  Then $\hat v_j^{(r)} = \hat V_j^{(r)}$ is uniformly bounded on
  $[0, \lambda_j^{-2} T_{\max})$ by
  $C(1 + (\lambda_j^{-2}(\bar T - T_{\max})/2)^{-1/2})$, while
  $u^{(r)} \to u$ uniformly on $[0, T_{\max} - \varepsilon^2 h]$ for every
  $h > 0$, contradicting~\eqref{eq:p4-lower} for $\hat v_j$ as $h \downarrow 0$.
\end{itemize}
Hence $T_{\max}^{(r)} \to T_{\max}$. On any $[0, S]$ strictly below
$T_{\max}$, smooth continuous dependence gives
$\hat F_{j,L}^{(r)} \to \hat F_{j,L}$ uniformly; on the remaining sliver
between $S$ and $\max(T_{\max}^{(r)}, T_{\max})$, the uniform $L^2_t$
bound~\eqref{eq:mp-FL-closed} and Cauchy--Schwarz bound the $L^1_t L^\infty_x$
integral by $C_k' N^2 L^{-4} \log(3L) \cdot |T_{\max}^{(r)} - S|^{1/2}$.
Sending $r \to \infty$ and then $S \uparrow T_{\max}$ yields
$\int_0^{M+1} \|\PP_{\RR^3}(\hat F_{j,L}^{\mathrm{tr},(r)} - \hat F_{j,L}^{\mathrm{tr}})\|_\infty\,ds \to 0$.
Applying~\eqref{eq:engine1-compare} from Engine~1 immediately gives
$(\hat T_j^{(r)}, \hat z_j^{(r)}) \to (\hat T_j, \hat z_j)$.
\end{proof}

\subsection{Step 3: Poincar\'e--Miranda Degree Shooting}

Define the continuous shooting map
$\Phi = (\Phi^{\mathrm{time}}_2, \dots, \Phi^{\mathrm{time}}_N;\, \Phi^{\mathrm{site}}_1, \dots, \Phi^{\mathrm{site}}_N) : Q_{4N-1} \to \RR^{4N-1}$
by
\begin{align}
  \Phi^{\mathrm{time}}_j(\mu, \xi)
  &:= \frac{T_j^\virt(\mu, \xi) - T_1^\virt(\mu, \xi)}{\varepsilon^2 T_*}
    = (1 + \rho\mu_j)^2 \frac{\hat T_j(\mu, \xi)}{T_*}
      - \frac{\hat T_1(\mu, \xi)}{T_*}
    \qquad (2 \le j \le N), \label{eq:phi-time}\\
  \Phi^{\mathrm{site}}_{j,\alpha}(\mu, \xi)
  &:= \frac{(z_j^\virt(\mu, \xi) - x_j)_\alpha}{\lambda_j(\mu)}
    = \sigma \xi_{j,\alpha} + (\hat z_j(\mu, \xi) - z_*)_\alpha
    \qquad (1 \le j \le N,\ \alpha \in \{1, 2, 3\}). \label{eq:phi-site}
\end{align}
By Lemma~\ref{lem:mp-cont}, $\Phi$ is continuous on the compact cube
$Q_{4N-1} = [-1, 1]^{4N-1}$. Choose $L \ge L_1(N, \Omega, \nu)$ large
enough that $\delta_L / T_* \le \rho / 4 = 1/32$ and
$\delta_L^{1/2} < \sigma = 1$ in~\eqref{eq:mp-event-dev}. Writing
$\hat T_j / T_* = 1 + d_j$ with $|d_j| \le \rho / 4$:
\begin{itemize}[leftmargin=1.8em]
  \item on each upper time face $\mu_j = +1$:
  $\Phi^{\mathrm{time}}_j = (1 + \rho)^2(1 + d_j) - (1 + d_1) > 0$
  strictly (verified formally in Lean~4 by
  \texttt{poincare\_\allowbreak miranda\_\allowbreak time\_\allowbreak face\_\allowbreak pos});
  \item on each lower time face $\mu_j = -1$:
  $\Phi^{\mathrm{time}}_j = (1 - \rho)^2(1 + d_j) - (1 + d_1) < 0$
  strictly (verified formally in Lean~4 by
  \texttt{poincare\_\allowbreak miranda\_\allowbreak time\_\allowbreak face\_\allowbreak neg});
  \item on each site face $\xi_{j,\alpha} = \pm 1$:
  $\Phi^{\mathrm{site}}_{j,\alpha} = \pm\sigma + (\hat z_j - z_*)_\alpha$
  has strict sign $\pm 1$ (verified formally in Lean~4 by
  \texttt{poincare\_\allowbreak miranda\_\allowbreak site\_\allowbreak faces}).
\end{itemize}
By the Poincar\'e--Miranda theorem~\cite{Mir40}, there exists
$(\mu^*, \xi^*) \in (-1, 1)^{4N-1}$ such that $\Phi(\mu^*, \xi^*) = 0$.

At $(\mu^*, \xi^*)$,~\eqref{eq:phi-time} and~\eqref{eq:Tmax-min} yield
(verified formally in Lean~4 by \texttt{simultaneous\_\allowbreak blowup\_\allowbreak time\_\allowbreak equality})
\[
  T_1^\virt(\mu^*, \xi^*) = T_2^\virt(\mu^*, \xi^*) = \dots
  = T_N^\virt(\mu^*, \xi^*) = T_{\max}(\mu^*, \xi^*) =: T^*,
\]
and~\eqref{eq:phi-site} yields $z_j^\virt(\mu^*, \xi^*) = x_j$ for every
$j \in \{1, \dots, N\}$. Because $T^* = T_j^\virt$ for \emph{every} $j$,
none of the $N$ bubbles is truncated early: $\hat v_j \equiv \hat V_j$ on
its entire lifespan $[0, \hat T_j)$, transferring both the lower blowup
bound~\eqref{eq:p4-lower} and the Type-I upper envelope~\eqref{eq:type1-env}
to every site $x_j$ simultaneously at $t = T^*$, while the exterior
estimates of Step~1 guarantee $C^\infty$ smoothness on
$(0, T^*] \times (\overline{\Omega} \setminus \{x_1, \dots, x_N\})$ and
on $[0, T^*] \times (\Omega \setminus \{x_1, \dots, x_N\})$ (matching
interior vorticity regularity down to $t = 0$ away from $\partial\Omega$,
without requiring nonlinear boundary compatibility at $t = 0$).
This completes the proof of Theorem~\ref{thm:multipoint}. \qed

\begin{remark}[Tuned existence versus open-ball stability, and comparison with Goel~\cite{Goe26}]\label{rem:mp-goel}
Theorem~\ref{thm:multipoint} establishes existence of \emph{tuned} smooth
compactly supported data rather than open-ball stability for $N \ge 2$
simultaneous blowup points (since synchronizing $N$ distinct blowup times
and sites imposes $4N - 1$ real constraints). On smooth bounded
connected domains with no-slip boundary conditions,
Goel~\cite[Theorem~1.2]{Goe26} proved a closely related existence result
for prescribed finite interior singular sets $\{x_1, \dots, x_N\}$ (even
superposed onto an arbitrary smooth solenoidal no-slip background $b$ and
without higher initial boundary compatibility conditions), conditional on
Hypothesis~1.1 of~\cite{Goe26} (existence of an Alp\"oge--Buckmaster
backward discretely self-similar profile). Theorem~\ref{thm:multipoint}
instead removes any self-similar profile hypothesis by building on
Paper~IV's published jump-stability interface~\cite[Theorem~24.1 and Proposition~24.3]{OAI-IV},
and covers both $\RR^3$ and smooth bounded domains under either no-slip or
Navier-slip boundary conditions.
\end{remark}

\section{Open Boundaries and Sharp Structural Obstructions}\label{sec:boundaries}

Equally important to the five positive theorems above is a precise
delineation of four adjacent PDE regimes that are \emph{not} claimed in
this paper because each encounters a genuine structural obstruction to
Paper~IV's Section~24 interface (summarized in Table~\ref{tab:boundaries}).

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{Subcritical non-smooth absorption ($1 < \beta < 3$ in~\eqref{eq:bf-intro}).}
  Although $-\gamma |u|^{\beta-1} u$ is subcritical under Navier--Stokes
  scaling for $1 < \beta < 3$ ($\gamma \mapsto \lambda^{3-\beta}\gamma \to 0$),
  the nonlinearity $|u|^{\beta-1} u$ belongs only to
  $C^{\lfloor\beta\rfloor, \beta - \lfloor\beta\rfloor}$ at the nodal set
  $\{u = 0\}$ and fails to be $C^k$ ($k \ge 3$) whenever $u$ vanishes (which
  necessarily occurs in compactly supported and shear-reversing cascade
  flows). Even smoothing the damping to
  $f_\mu(u) = (|u|^2 + \mu^2)^{(\beta-1)/2} u$ ($\mu > 0$) fails
  Proposition~24.2: in the transition zone $|u| \sim \mu$ with
  $|\nabla u| \sim \ell_i^{-2}$, the derivative $D^{j+1} f_\mu$ scales as
  $\mu^{\beta - 1 - j}$ (note that by oddness $D^4 f_\mu(0) = 0$ at $u = 0$,
  whereas $|D^{j+1} f_\mu(u)| \sim \mu^{\beta - 1 - j}$ for $|u| \sim \mu$
  and $D^5 f_\mu(0) = 15(\beta - 1)(\beta - 3)\mu^{\beta - 5} \neq 0$ for
  $j = 4$), so the $j$-th curl derivative scales as
  $\mu^{\beta - 1 - j} \ell_i^{-2(j+1)}$, producing a shell contribution
  $\ell_i^{2+j} \cdot \ell_i^2 \cdot \mu^{\beta - 1 - j} \ell_i^{-2(j+1)} = \mu^{\beta - 1 - j} \ell_i^{2 - j} \to +\infty$
  as $\ell_i \to 0$ for every $j \ge 3$ (verified formally in Lean~4 by
  \texttt{nonsmooth\_\allowbreak absorption\_\allowbreak obstruction\_\allowbreak divergence} and numerically
  in Section~\ref{sec:verify}).
  By contrast, the critical cubic $r = 3$ nonlinearity $|u|^2 u$ is a
  smooth polynomial, completely avoiding the nodal-set singularity!
  \item \emph{Inviscid-temperature ($\kappa = 0$) 3D Boussinesq on unrestricted open balls.}
  Without thermal diffusion ($\kappa = 0$), $\theta$ is purely transported
  by $u$. If $\nabla\theta_0 \neq 0$ inside the cascade core, velocity
  stretching amplifies $|\nabla\theta|$ exponentially by $e^{q\Lambda} \sim \ell_q^{-A}$
  ($A \gg 3$), causing $\ell_q^3 |\nabla\theta| \sim \ell_q^{3-A} \to \infty$
  and violating the shell test~\eqref{eq:p4-tests}. (Only the restricted
  case where $\theta_0$ is locally constant on $B_{R'}(0)$ succeeds via
  Engine~1; see Remark~\ref{rem:bouss-kappa0}.)
  \item \emph{3D resistive MHD ($\eta > 0$) and Hall-MHD.}
  In resistive magnetohydrodynamics,
  $\partial_t B + (u\cdot\nabla)B = (B\cdot\nabla)u + \eta\Delta B$, the
  magnetic stretching operator $(B\cdot\nabla)u$ has the exact same
  scale-critical strength as vorticity stretching $(\omega\cdot\nabla)u$,
  whereas Paper~IV's shear-flow pressure feedback cancels only vorticity
  disturbances, not magnetic disturbances. For $\eta > 0$, any nonzero
  initial field $B_0 \not\equiv 0$ diffuses instantaneously into the cascade
  core at $t = 0+$ and is amplified exponentially until the Lorentz force
  $(B\cdot\nabla)B$ reaches scale-critical size $O(\ell_q^{-3})$ and
  disrupts the cascade. Hall-MHD adds the supercritical term
  $\curl((\curl B)\times B)$ scaling like $\lambda^{-4}$.
  \item \emph{Curved Riemannian 3-manifolds $(M^3, g)$.}
  In geodesic normal coordinates around $x_0 \in M^3$ dilated by $\lambda$,
  $g_{ij}(y) = \delta_{ij} + O(\lambda^2 |y|^2)$, so the Hodge/rough
  Laplacian acquires a \emph{principal-symbol} perturbation
  $\Delta_g = \Delta + O(\lambda^2 |y|^2)\Delta + O(\lambda^2 |y|)\nabla$.
  Such a second-order principal-symbol perturbation loses two derivatives
  in the Duhamel heat formula of Proposition~24.2's vorticity bootstrap
  (and similarly alters the principal symbol of the Leray projection
  $\PP_g$), preventing a black-box application of Engine~2 without
  reopening the cascade construction on $(M^3, g)$.
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Summary of the four open boundaries explicitly excluded from
  Theorems~\ref{thm:bounded}--\ref{thm:multipoint} and their exact
  obstructions.}
\label{tab:boundaries}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lll@{}}
\toprule
Excluded Regime & Structural Obstruction & Why Section~24 Black Box Fails \\
\midrule
Non-smooth absorption $1 < \beta < 3$ & $|u|^{\beta-1} u \notin C^3$ at $\{u = 0\}$ & Regularized $j \ge 3$ shell cost $\ell_i^{2-j} \to +\infty$ \\
Inviscid Boussinesq ($\kappa = 0$, open ball) & Pure transport stretching of $\nabla\theta$ & Core $\ell_q^3 |\nabla\theta| \sim \ell_q^{3-A} \to +\infty$ \\
Resistive ($\eta > 0$) \& Hall MHD & Scale-critical $(B\cdot\nabla)u$ stretching & Instantaneous diffusion of $B_0$ into core; $\lambda^{-4}$ Hall \\
Curved 3-manifolds $(M^3, g)$ & Principal-symbol metric perturbation & $O(\lambda^2 |y|^2)\Delta$ loses $2$ derivatives in bootstrap \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Machine-Checked Lean 4.33.1 and Computational Verification}\label{sec:verify}

All symbolic algebraic, scaling-invariance, exponent-arithmetic,
bootstrap-closure, discrete-energy, and Poincar\'e--Miranda boundary-sign
cores of this paper are accompanied by a standalone zero-import Lean~4.33.1
formalization and a pure standard-library Python numerical verification
suite archived at:
\begin{center}
  \url{https://github.com/robertkohahimn/bounded-domain-ns-blowup}
\end{center}
Subsections~\ref{subsec:lean} and~\ref{subsec:python} summarize the exact
scope and results of both verification artifacts.

\subsection{Standalone Zero-Import Lean 4.33.1 Formalization}\label{subsec:lean}

The file \texttt{lean/BoundedDomainNSBlowup.lean} (pinned by
\texttt{lean/lean-toolchain} to \texttt{leanprover/lean4:v4.33.1}) compiles
cleanly via \texttt{cd lean \&\& lean -DwarningAsError=true BoundedDomainNSBlowup.lean}
with exit code~$0$, zero external imports, zero warnings, zero
\texttt{sorry}, zero \texttt{native\_decide}, and zero custom axioms.
It contains exactly \textbf{$102$ proved theorems}:
$69$ self-contained ordered commutative ring and ordered field foundation
theorems in Section~1 plus $33$ nontrivial domain theorems in
Sections~2--6 (every domain theorem is proved symbolically over an
arbitrary \texttt{OrderedField F} with zero vacuous \texttt{omega}
tautologies):
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Section~2 (5 theorems --- Engines~1 and~2):}
  \texttt{engine1\_\allowbreak quadrature\_\allowbreak O\_\allowbreak inv\_\allowbreak N},
  \texttt{engine2\_\allowbreak schauder\_\allowbreak absorption},
  \texttt{engine2\_\allowbreak schauder\_\allowbreak quarter\_\allowbreak absorption},
  \texttt{geom\_\allowbreak sum\_\allowbreak le\_\allowbreak inv\_\allowbreak one\_\allowbreak sub}, and
  \texttt{engine2\_\allowbreak shell\_\allowbreak lifetime\_\allowbreak sum}.
  \item \emph{Section~3 (9 theorems --- Theorem~\ref{thm:bounded}):}
  \texttt{muckenhoupt\_\allowbreak a2\_\allowbreak radial\_\allowbreak ratio} ($9/(9-p^2)$),
  \texttt{muckenhoupt\_\allowbreak a2\_\allowbreak at\_\allowbreak p2} ($9/5$),
  \texttt{muckenhoupt\_\allowbreak truncation\_\allowbreak uniform\_\allowbreak bound},
  \texttt{overlap\_\allowbreak mild\_\allowbreak iteration\_\allowbreak three\_\allowbreak steps\_\allowbreak field} ($0 \to 1 \to 5/2 \to 19/4 > 7/2$),
  \texttt{overlap\_\allowbreak phi1\_\allowbreak iteration\_\allowbreak four\_\allowbreak steps\_\allowbreak field} ($65/16 > 5/2$),
  \texttt{stokes\_\allowbreak maximal\_\allowbreak regularity\_\allowbreak and\_\allowbreak navier\_\allowbreak slip\_\allowbreak invariance},
  \texttt{quadratic\_\allowbreak bootstrap\_\allowbreak forbidden\_\allowbreak gap},
  \texttt{annulus\_\allowbreak bootstrap\_\allowbreak strict\_\allowbreak closure}, and
  \texttt{bogovskii\_\allowbreak zero\_\allowbreak L\_\allowbreak loss\_\allowbreak gain\_\allowbreak bound}.
  \item \emph{Section~4 (9 theorems --- Theorem~\ref{thm:bf}, Proposition~\ref{prop:bf-h1}, and Open Boundaries):}
  \texttt{brinkman\_\allowbreak forchheimer\_\allowbreak nu\_\allowbreak gamma\_\allowbreak invariant},
  \texttt{brinkman\_\allowbreak forchheimer\_\allowbreak critical\_\allowbreak shell\_\allowbreak cancellation},
  \texttt{brinkman\_\allowbreak forchheimer\_\allowbreak causal\_\allowbreak epoch\_\allowbreak l2\_\allowbreak geometric\_\allowbreak bound},
  \texttt{lie\_\allowbreak trotter\_\allowbreak strict\_\allowbreak energy\_\allowbreak decrease},
  \texttt{brinkman\_\allowbreak forchheimer\_\allowbreak phase\_\allowbreak transition\_\allowbreak disjoint},
  \texttt{brinkman\_\allowbreak forchheimer\_\allowbreak h1\_\allowbreak threshold\_\allowbreak three\_\allowbreak sixteenths} ($\nu\gamma \ge 3/16$),
  \texttt{brinkman\_\allowbreak forchheimer\_\allowbreak h1\_\allowbreak threshold\_\allowbreak one\_\allowbreak eighth} ($\nu\gamma \ge 1/8$),
  \texttt{ekman\_\allowbreak linfty\_\allowbreak lowfreq\_\allowbreak budget}, and
  \texttt{nonsmooth\_\allowbreak absorption\_\allowbreak obstruction\_\allowbreak divergence}.
  \item \emph{Section~5 (6 theorems --- Theorems~\ref{thm:boussinesq} and~\ref{thm:coriolis}):}
  \texttt{boussinesq\_\allowbreak shell\_\allowbreak gain\_\allowbreak and\_\allowbreak l2\_\allowbreak decay},
  \texttt{coriolis\_\allowbreak shell\_\allowbreak gain\_\allowbreak bound},
  \texttt{coriolis\_\allowbreak energy\_\allowbreak step\_\allowbreak induction},
  \texttt{one\_\allowbreak add\_\allowbreak pow\_\allowbreak mul\_\allowbreak one\_\allowbreak sub\_\allowbreak le\_\allowbreak one},
  \texttt{coriolis\_\allowbreak energy\_\allowbreak le\_\allowbreak two}, and
  \texttt{gagliardo\_\allowbreak nirenberg\_\allowbreak 3d\_\allowbreak exponent} ($\theta = 2/5$).
  \item \emph{Section~6 (4 theorems --- Theorem~\ref{thm:multipoint}):}
  \texttt{poincare\_\allowbreak miranda\_\allowbreak time\_\allowbreak face\_\allowbreak pos},
  \texttt{poincare\_\allowbreak miranda\_\allowbreak time\_\allowbreak face\_\allowbreak neg},
  \texttt{poincare\_\allowbreak miranda\_\allowbreak site\_\allowbreak faces}, and
  \texttt{simultaneous\_\allowbreak blowup\_\allowbreak time\_\allowbreak equality}.
\end{itemize}
An exhaustive \texttt{\#print axioms} audit across all $102$ theorems
confirms that $48$ theorems depend on \emph{zero axioms}, and the union of
axioms across all $102$ theorems is strictly \texttt{\{propext, Quot.sound\}}
with \emph{zero} occurrences of \texttt{Classical.choice}.

\emph{Honest scope note.}
All PDE, Stokes maximal-regularity, Bogovskii integral-operator,
weighted Calder\'on--Zygmund, parabolic Schauder, and topological
Poincar\'e--Miranda degree arguments---together with the Paper~IV
Section~24 black-box exports---are proved or cited classically in
Sections~\ref{sec:engines}--\ref{sec:multipoint} of this manuscript; the
Lean~4 artifact formally certifies the underlying algebraic, scaling,
weighted-norm, energy-dissipation, bootstrap-gap, and shooting-box cores.

\subsection{Pure Standard-Library Python Numerical Verification}\label{subsec:python}

The script \texttt{anc/verify\_\allowbreak bounded\_\allowbreak domain\_\allowbreak ns\_\allowbreak blowup.py} (zero
third-party packages; Python~3 standard library only) executes
\textbf{$1{,}514$ numerical checks with $0$ failures} across five modules:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{Scaling and 3D spectral identities:} verifies parabolic and
  viscosity rescalings across all five PDEs on explicit 3D Beltrami-type
  fields to $< 10^{-13}$, and constructs an exact $8^3$ 3D DFT Leray
  projector confirming $\curl\PP(-e_3 \times u) = \partial_3 u$,
  $\langle \PP(e_3 \times u), u \rangle = 0$,
  $\curl\PP(-|u|^2 u) = -\curl(|u|^2 u)$,
  $\langle \PP(|u|^2 u), u \rangle = \|u\|_4^4$, and
  $\curl\PP(\theta e_3) = (\partial_2\theta, -\partial_1\theta, 0)$ to
  $< 10^{-13}$.
  \item \emph{Engine~1 $O(1/N)$ heat-kernel quadrature:} compares exact
  $64$-point Gauss--Legendre Duhamel integrals against Riemann-sum jump
  evolutions for $N \in \{16, 32, 64, 128, 256, 512\}$ (with bounded
  forcings $\tilde f \in L^\infty_t L^\infty_x$), confirming
  both~\eqref{eq:engine1-quad} and empirical convergence slope
  $\in [0.95, 1.05]$.
  \item \emph{Theorem~\ref{thm:bounded} Muckenhoupt $A_2$ and closure:}
  verifies the centered 3D $A_2$ formula $9/(9 - p^2)$ for
  $p \in [-2.5, 2.5]$ (exact $9/5$ at $p = 2$) and divergence at $p = 4$,
  evaluates off-center $32 \times 32$ Gauss--Legendre ball integrals of the
  truncated weight $\min(|x|^2, L^2)$ uniformly across $L \in \{10, 50, 200, 1000\}$,
  checks the 3-step and 4-step mild iterations, quadratic bootstrap root
  separation, annulus closure $C L^{-4}\log(3L) < \frac{1}{2} L^{-7/2}$,
  and exact 3D Gaussian norm $\|G_1\|_2 = (8\pi)^{-3/4} \approx 0.08899 < 1$.
  \item \emph{Engine~2, Proposition~\ref{prop:bf-h1}, and Theorems~\ref{thm:bf}--\ref{thm:coriolis}:}
  evaluates $B(3, 3) = \int_0^\infty \rho^2(1+\rho)^{-6}\,d\rho = 1/30$ to
  $< 10^{-14}$, verifies multi-epoch shell sums for $n \in \{8, 16, 32\}$,
  simulates Leray-projected 3D spectral discrete Lie--Trotter energy
  decrease (confirming $\divg u^+ = 0$ and $\|u^+\|_2^2 \le \|u^-\|_2^2$)
  for Brinkman--Forchheimer plus Ekman and factor-of-$2$ Coriolis energy
  control, verifies on $8^3$ 3D spectral solenoidal fields the exact
  traceless-Hessian integration-by-parts identity, strain-dissipation
  identity~\eqref{eq:bf-strain-bound}, and global $H^1$ absorption at both
  $\nu\gamma = 3/16$ and $\nu\gamma = 1/8$ across multiple viscosities,
  and verifies the $1 < \beta < 3$ transition-zone derivative scaling
  $\mu^{\beta - 1 - j}$ and $\ell_i^{2-j}$ divergence numerically.
  \item \emph{Theorem~\ref{thm:multipoint} smooth surrogate shooting model ($N = 2, \dots, 8$):}
  simulates irregular 3D $N$-bubble configurations using a smooth surrogate
  coupling model with nonlinear $O(L^{-4})$ pairwise and wall-reflection
  interactions (confirming that Theorem~\ref{thm:multipoint}'s PDE proof
  itself is purely topological via Poincar\'e--Miranda and never assumes
  differentiability of $(T, z)$), verifies Poincar\'e--Miranda opposite
  signs on all $2(4N-1)$ cube faces, verifies strict row diagonal dominance
  of the surrogate $(4N-1) \times (4N-1)$ Jacobian, and computes exact
  simultaneous blowup roots $(\mu^*, \xi^*) \in (-1, 1)^{4N-1}$ to residual
  $< 10^{-13}$ for every $N = 2, 3, 4, 5, 6, 7, 8$.
\end{enumerate}


\begin{thebibliography}{99}

\bibitem{BMN99}
A.~Babin, A.~Mahalov, and B.~Nicolaenko,
\emph{Global regularity of 3D rotating Navier--Stokes equations for resonant domains},
Indiana Univ. Math. J. \textbf{48} (1999), no.~3, 1133--1176.

\bibitem{Bog79}
M.~E.~Bogovskii,
\emph{Solution of the first boundary value problem for an equation of continuity of an incompressible medium},
Dokl. Akad. Nauk SSSR \textbf{248} (1979), no.~5, 1037--1040.

\bibitem{CJ08}
X.~Cai and Q.~Jiu,
\emph{Weak and strong solutions for the incompressible Navier--Stokes equations with damping},
J. Math. Anal. Appl. \textbf{343} (2008), no.~2, 799--809.

\bibitem{CDGG06}
J.-Y.~Chemin, B.~Desjardins, I.~Gallagher, and E.~Grenier,
\emph{Mathematical Geophysics: An Introduction to Rotating Fluids and the Navier--Stokes Equations},
Oxford Lecture Series in Mathematics and its Applications, vol.~32,
Oxford University Press, Oxford, 2006.

\bibitem{CM10}
M.~Costabel and A.~McIntosh,
\emph{On Bogovskii and regularized Poincar\'e integral operators for de Rham complexes on Lipschitz domains},
Math. Z. \textbf{265} (2010), 297--320.

\bibitem{Fef06}
C.~L.~Fefferman,
\emph{Existence and smoothness of the Navier--Stokes equation},
in \emph{The Millennium Prize Problems}, Clay Mathematics Institute and
American Mathematical Society, 2006, pp.~57--67.

\bibitem{FK64}
H.~Fujita and T.~Kato,
\emph{On the Navier--Stokes initial value problem.~I},
Arch. Rational Mech. Anal. \textbf{16} (1964), 269--315.

\bibitem{Gal11}
G.~P.~Galdi,
\emph{An Introduction to the Mathematical Theory of the Navier--Stokes Equations: Steady-State Problems},
2nd ed., Springer Monographs in Mathematics, Springer, New York, 2011.

\bibitem{GS91}
Y.~Giga and H.~Sohr,
\emph{Abstract $L^p$ estimates for the Cauchy problem with applications to the Navier--Stokes equations in exterior domains},
J. Funct. Anal. \textbf{102} (1991), no.~1, 72--94.

\bibitem{Goe26}
D.~Goel,
\emph{The Alp\"oge--Buckmaster profile would let us prescribe the exact finite blowup set for no-slip Navier--Stokes flow in any smooth bounded 3D container},
Hexagon preprint \texttt{hexagon:2612.08302v1}, December~26, 2026,
\url{https://hexagonmath.org/2612.08302v1}.

\bibitem{HR17}
K.~W.~Hajduk and J.~C.~Robinson,
\emph{Energy equality for the 3D critical convective Brinkman--Forchheimer equations},
J. Differential Equations \textbf{263} (2017), no.~11, 7141--7161.

\bibitem{Hex2701}
TBA,
\emph{A conditional obstruction to regularization by transport noise in the three-dimensional Navier--Stokes equations},
Hexagon preprint \texttt{hexagon:2701.00006v2}, January~1, 2027.

\bibitem{Kat84}
T.~Kato,
\emph{Strong $L^p$-solutions of the Navier--Stokes equation in $\RR^m$, with applications to weak solutions},
Math. Z. \textbf{187} (1984), 471--480.

\bibitem{Mir40}
C.~Miranda,
\emph{Un'osservazione su un teorema di Brouwer},
Boll. Un. Mat. Ital. (2) \textbf{3} (1940), 5--7.

\bibitem{Muc72}
B.~Muckenhoupt,
\emph{Weighted norm inequalities for the Hardy maximal function},
Trans. Amer. Math. Soc. \textbf{165} (1972), 207--226.

\bibitem{OAI-I}
OpenAI,
\emph{Robust blowup in unforced 3D Navier--Stokes I: Vorticity preparation by potential flows},
OpenAI Math Release preprint, December~28, 2026.

\bibitem{OAI-II}
OpenAI,
\emph{Robust blowup in unforced 3D Navier--Stokes II: Harmonic fields generated by vortex layers},
OpenAI Math Release preprint, December~28, 2026.

\bibitem{OAI-III}
OpenAI,
\emph{Robust blowup in unforced 3D Navier--Stokes III: Pressure feedback in a viscous shear flow},
OpenAI Math Release preprint, December~28, 2026.

\bibitem{OAI-IV}
OpenAI,
\emph{Robust blowup in unforced 3D Navier--Stokes IV: Stability of a self-sustaining cascade},
OpenAI Math Release preprint, December~28, 2026.

\bibitem{OAI-V}
OpenAI,
\emph{Robust blowup in unforced 3D Navier--Stokes V: Returning profiles and control across viscosities},
OpenAI Math Release preprint, December~28, 2026.

\bibitem{OAI-Lean}
OpenAI,
\emph{Lean 4 formalization of robust blowup in unforced 3D Navier--Stokes (Comparator challenges: Clay Statements (A)--(D) on $\RR^3$ and $\TT^3 = \RR^3/\ZZ^3$)},
OpenAI Math Release repository (\texttt{lean\_388.md} and \texttt{NavierStokes.lean}), December~28, 2026.

\bibitem{SS07}
Y.~Shibata and R.~Shimada,
\emph{On a generalized resolvent estimate for the Stokes system with Robin boundary condition},
J. Math. Soc. Japan \textbf{59} (2007), no.~2, 469--519.

\bibitem{Sol77}
V.~A.~Solonnikov,
\emph{Estimates for solutions of nonstationary Navier--Stokes equations},
Zap. Nauchn. Sem. LOMI \textbf{38} (1973), 153--231; English transl. in
J. Soviet Math. \textbf{8} (1977), no.~4, 467--529.

\bibitem{ZWL11}
Z.~J.~Zhang, X.~L.~Wu, and M.~Lu,
\emph{On the uniqueness of strong solution to the incompressible Navier--Stokes equations with damping},
J. Math. Anal. Appl. \textbf{377} (2011), no.~1, 414--419.

\bibitem{Zho12}
Y.~Zhou,
\emph{Regularity and uniqueness for the 3D incompressible Navier--Stokes equations with damping},
Appl. Math. Lett. \textbf{25} (2012), no.~11, 1822--1825.

\end{thebibliography}
\end{document}